\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.0in,textheight=9.0in,centering]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hidelinks,unicode]{hyperref}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\Mat}{\mathrm{Mat}}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\rank}{rank}
\newcommand{\tn}{\underline{n}}
\newcommand{\mv}{\underline{v}}
\newtheorem{theoremx}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\title[Independence of \(\log n\) and \(n^\beta\) for almost all \(n\)]{Algebraic independence of \(\log n\) and \(n^\beta\) for almost all integers \(n\)}
\author{Haokai Zhang}
\address{University of Cambridge}
\date{}
\begin{document}
\begin{abstract}
Let \(\beta\) be an algebraic irrational number. Schanuel's conjecture predicts that \(\log n\) and \(n^\beta\) are algebraically independent for every integer \(n\ge2\). We show that the integers \(n\le X\) for which the two numbers are algebraically dependent number at most a constant times \(X\log\log X/\log X\), where the constant does not depend on \(\beta\). More generally, if \(1,\gamma_1,\ldots,\gamma_{r-1}\) are algebraic numbers linearly independent over the rationals, then \(\log n,n^{\gamma_1},\ldots,n^{\gamma_{r-1}}\) are algebraically independent for almost all \(n\). For several integers and a matrix of algebraic exponents we give a lower bound for the transcendence degree at almost all tuples. The proofs combine theorems of Baker, Waldschmidt and Diaz with an argument on differentials and a count over prime factors. No particular \(n\) is settled.
\end{abstract}
\maketitle

\section{Introduction}

Let \(\beta\) be an algebraic irrational number and let \(n\ge2\) be an integer. The numbers \(\log n\) and \(n^\beta=\exp(\beta\log n)\) are both transcendental, the first by the theorem of Hermite and Lindemann and the second by the theorem of Gel'fond and Schneider \cite[Theorems~1.2 and~1.4, pp.~2--3]{WaldschmidtBook}. Are they algebraically independent, that is, is \(P(\log n,n^\beta)\ne0\) for every nonzero polynomial \(P\) in two variables with rational coefficients?

Schanuel's conjecture says that they are. For complex numbers \(x_1,\ldots,x_r\) linearly independent over \(\Q\) it predicts that at least \(r\) of the \(2r\) numbers \(x_1,\ldots,x_r,e^{x_1},\ldots,e^{x_r}\) are algebraically independent \cite[Conjecture~1.14, p.~16]{WaldschmidtBook}, and for \(x_1=\log n\) and \(x_2=\beta\log n\) the four numbers are \(\log n\), \(\beta\log n\), \(n\) and \(n^\beta\). With a nonzero algebraic number \(\alpha\) and a nonzero logarithm of \(\alpha\) in place of \(n\) and \(\log n\), the independence of \(\log\alpha\) and \(\alpha^\beta\) is printed as a conjecture of Gel'fond by Waldschmidt \cite[Conjecture~3.8, p.~270]{WaldschmidtODP}. Diaz \cite[p.~197]{Diaz2000} prints under the same name the independence of the \(d\) numbers \(\log\alpha,\alpha^\beta,\ldots,\alpha^{\beta^{d-1}}\) for \(\beta\) of degree \(d\ge2\). Waldschmidt attributes the statement for the powers alone to Schneider and the joint statement to Gel'fond and Schneider \cite[Conjectures~3.9 and~3.10, p.~270]{WaldschmidtODP}. Diaz's Corollary~7 gives the case of a root of unity with a nonzero logarithm and an imaginary quadratic exponent. In 2000 he described this as the only case of the full conjecture known to him. The sources cited here give no example with both the integer \(n\ge2\) and the algebraic irrational \(\beta\) specified for which \(\log n\) and \(n^\beta\) are algebraically independent.

We show that \(\log n\) and \(n^\beta\) are algebraically independent for almost all \(n\), with a bound for the number of exceptions. Our ground field is \(k=\overline{\Q}\subset\C\), which gives the same algebraic independence as \(\Q\). We write \(\trdeg_k F\) for the maximum size of an algebraically independent subset of \(F\) over \(k\). We use real logarithms of positive numbers. Positive bases are multiplicatively independent if their logarithms are linearly independent over \(\Q\). Put
\[
 L(X)=1+\log\log(3X)\qquad(X\ge3).
\]

\begin{theoremx}\label{thm:A}
Let \(\beta\) be an algebraic irrational number. For every real \(X\ge3\), the number of integers \(n\) with \(2\le n\le X\) for which \(\log n\) and \(n^\beta\) are algebraically dependent is at most
\[
 K\,\frac{X\,L(X)}{\log(2X)},
\]
where \(K\) is an absolute constant: it depends neither on \(\beta\) nor on \(X\).
\end{theoremx}

For each fixed \(\beta\), the integers \(n\ge2\) for which the pair is algebraically independent have natural density one. This qualitative conclusion already follows by combining a short deduction from Waldschmidt's Corollaire~3 \cite[p.~192]{Waldschmidt1973}, illustrated below by \(2\), \(3\) and \(6\), with Lebowitz-Lockard's nonclustering theorem \cite[Lemma~1.5, p.~494, and Theorem~3.4, p.~498]{LebowitzLockard2019}. For distinct primes \(p,q\), Proposition~\ref{prop:plane} supplies an independent pair at one of \(p,q,pq\). Proposition~\ref{prop:qual} gives the argument. Theorem~\ref{thm:A} gives the bound, of order \(L(X)\pi(X)\), with one constant for all algebraic irrational \(\beta\). Algebraicity of \(\beta\) enters through Theorem~\ref{thm:GS} (Gel'fond--Schneider) and Theorem~\ref{thm:W} (Waldschmidt). For rational \(\beta\), \(n^\beta\) is algebraic.

\subsection*{The smallest case}
Call an integer \(n\ge2\) \emph{exceptional for \(\beta\)} if \(\log n\) and \(n^\beta\) are algebraically dependent. For every algebraic irrational \(\beta\), at least one of the three integers \(2\), \(3\) and \(6\) is not exceptional for \(\beta\).

The reason is a theorem of Waldschmidt and a quadratic form. Waldschmidt's theorem \cite[Corollaire~3, p.~192]{Waldschmidt1973} says that at least two of the four numbers \(\log2\), \(\log3\), \(2^\beta\), \(3^\beta\) are algebraically independent. For rational numbers \(c_1\) and \(c_2\), not both zero, put \(w=c_1\log2+c_2\log3\), and choose a positive integer \(N\) with \(Nc_1,Nc_2\in\Z\). Then \((e^{\beta w})^N=(2^\beta)^{Nc_1}(3^\beta)^{Nc_2}\). Two numbers are algebraically dependent exactly when their K\"ahler differentials over \(k\) are linearly dependent (Lemma~\ref{lem:rank}). The differential of \(w\) and the logarithmic differential of \(e^{\beta w}\) are both linear in \((c_1,c_2)\):
\[
 dw=c_1\,d(\log2)+c_2\,d(\log3),\qquad \frac{d(e^{\beta w})}{e^{\beta w}}=c_1\,\frac{d(2^\beta)}{2^\beta}+c_2\,\frac{d(3^\beta)}{3^\beta}.
\]
The exterior product of these differentials vanishes exactly when they are linearly dependent. It is quadratic in \((c_1,c_2)\), so its zero directions are precisely the exceptional directions. Proposition~\ref{prop:plane} shows with Waldschmidt's theorem that this form is not identically zero. It therefore vanishes on at most two lines through the origin, and \(\log2\), \(\log3\) and \(\log6=\log2+\log3\) have coordinate vectors \((1,0)\), \((0,1)\) and \((1,1)\), which give three distinct directions. The argument does not say which of \(2\), \(3\), \(6\) is not exceptional.

For the count in Theorem~\ref{thm:A} we vary three prime factors, using two independent prime switches in each of the first two lists and one switch in the third. If \(c\) is a positive integer and \(p,q,u\) run through three disjoint sets of primes with three, three and two elements, then the eighteen integers \(cpqu\) are not all exceptional (Proposition~\ref{prop:grid}). A count over the prime factors of \(n\) then bounds the number of exceptional integers up to \(X\) (Proposition~\ref{prop:count}).

\subsection*{Several exponents}
\begin{theoremx}\label{thm:B}
Let \(r\ge3\) and let \(\gamma_1,\ldots,\gamma_{r-1}\) be algebraic numbers such that \(1,\gamma_1,\ldots,\gamma_{r-1}\) are linearly independent over \(\Q\). Put \(d=r-1\) and \(B=d(d+1)^2\). For every real \(X\ge3\), the number of integers \(n\) with \(2\le n\le X\) for which the \(r\) numbers
\[
 \log n,\quad n^{\gamma_1},\quad\ldots,\quad n^{\gamma_{r-1}}
\]
are algebraically dependent is at most
\[
 K_r\,\frac{X\,L(X)^{B-1}}{\log(2X)},
\]
where \(K_r\) depends only on \(r\).
\end{theoremx}

Theorem~\ref{thm:B} starts at \(r=3\). The two-number case \(r=2\) is Theorem~\ref{thm:A}, with \(L(X)\) in the numerator. Theorem~\ref{thm:B} gives, for almost all \(n\), the full lower bound predicted by Schanuel's conjecture for the \(r\) inputs
\[
 \log n,\quad\gamma_1\log n,\quad\ldots,\quad\gamma_{r-1}\log n.
\]
These are linearly independent over \(\Q\), their exponentials are \(n,n^{\gamma_1},\ldots,n^{\gamma_{r-1}}\), and the inputs and exponentials together generate over \(k\) the field \(k(\log n,n^{\gamma_1},\ldots,n^{\gamma_{r-1}})\). This field has transcendence degree at least \(r\) exactly when its \(r\) generators are algebraically independent.

The hypothesis on the \(\gamma_i\) cannot be dropped. If \(m_0+m_1\gamma_1+\cdots+m_{r-1}\gamma_{r-1}=0\) with integers \(m_i\) not all zero, then \(n^{m_0}\prod_i(n^{\gamma_i})^{m_i}=1\) is an algebraic relation between the \(n^{\gamma_i}\), for every \(n\).

For example, \(1,\sqrt2,\sqrt3,\sqrt6\) are linearly independent over \(\Q\), so \(d=3\) and \(B=48\): the four numbers
\[
 \log n,\qquad n^{\sqrt2},\qquad n^{\sqrt3},\qquad n^{\sqrt6}
\]
are algebraically independent for all integers \(2\le n\le X\) outside a set of at most \(K_4\,X\,L(X)^{47}/\log(2X)\) of them. For every \(n\ge2\) the three powers already have transcendence degree at least two by \cite[Corollaire~2, p.~3]{DiazJNT1989}. Indeed, for \(\theta=\sqrt2+\sqrt3\), the classes of \(\theta,\theta^2,\theta^3\) and of \(\sqrt2,\sqrt3,\sqrt6\) are two bases of the quotient vector space \(\Q(\theta)/\Q\), so each of the two triples of powers is algebraic over the field generated over \(k\) by the other.

Theorem~\ref{thm:A} with \(\beta=i\) gives a statement about real numbers. Put \(U=n^i=\cos\log n+i\sin\log n\). Then \(U\) is a root of \(T^2-2(\cos\log n)\,T+1\) and of \(T^2-2i(\sin\log n)\,T-1\), so it is algebraic over \(k(\cos\log n)\) and over \(k(\sin\log n)\). For every \(n\ge2\), \(U\) is transcendental by Gel'fond--Schneider, so these quadratics give transcendence of both trigonometric coordinates. For every integer \(n\ge2\) that is not exceptional for \(i\), the two numbers \(\log n\) and \(\cos\log n\) are algebraically independent, and so are \(\log n\) and \(\sin\log n\). By Theorem~\ref{thm:A} this holds for all \(2\le n\le X\) outside a set of at most \(K\,X\,L(X)/\log(2X)\) integers.

\subsection*{Several integers}
Let \(r,s\ge1\) and let \(C=(c_{a\ell})\) be an \(r\times s\) matrix of algebraic numbers whose rows are linearly independent over \(\Q\). For integers \(n_1,\ldots,n_s\ge2\) put
\[
 z_a=\sum_{\ell=1}^s c_{a\ell}\log n_\ell\quad(1\le a\le r),\qquad\mbox{so that}\qquad e^{z_a}=\prod_{\ell=1}^s n_\ell^{\,c_{a\ell}}.
\]
The lower bound for the transcendence degree depends on \(C\) through an integer \(d(C)\). Regard \(k/\Q\) as a vector space over \(\Q\), and send each row of \(C\) to \((k/\Q)^s\) by reducing its entries modulo \(\Q\). Let \(M\subset(k/\Q)^s\) be the \(\Q\)-span of the images of the \(r\) rows, let \(t=\dim_\Q M\), and let \(\pi_\ell\colon(k/\Q)^s\to k/\Q\) be the \(\ell\)th coordinate. For a \(\Q\)-subspace \(S\) of \(M\) put \(e(S)=\dim_\Q\bigl(\pi_1(S)+\cdots+\pi_s(S)\bigr)\), where the sum of the \(s\) subspaces is taken inside the one space \(k/\Q\). Then
\begin{equation}\label{eq:dC}
 d(C)=\min_{S\le M}\bigl(t-\dim_\Q S+e(S)\bigr),
\end{equation}
the minimum over all \(\Q\)-subspaces \(S\) of \(M\). All these dimensions are finite.

When \(s=1\) one has \(e(S)=\dim_\Q S\) for every \(S\), so \(d(C)=t\) is the dimension of the span of the entries of \(C\) modulo \(\Q\).

\begin{theoremx}\label{thm:C}
Let \(C\) be an \(r\times s\) matrix of algebraic numbers whose rows are linearly independent over \(\Q\), and let \(d=d(C)\). For real \(X\ge3\) let \(N_C(X)\) be the number of tuples \((n_1,\ldots,n_s)\) of integers with \(2\le n_\ell\le X\) for which at least one of the following three assertions fails:
\begin{enumerate}
\item[(a)] the numbers \(z_1,\ldots,z_r\) are linearly independent over \(\Q\);
\item[(b)] \(\trdeg_k k(z_a,e^{z_1},\ldots,e^{z_r})\ge1+d\) for every \(a\) with \(1\le a\le r\);
\item[(c)] \(\trdeg_k k(e^{z_1},\ldots,e^{z_r})\ge d\).
\end{enumerate}
Put \(B=d(d+1)^2\). Then
\[
 \frac{N_C(X)}{(\lfloor X\rfloor-1)^s}\ \le\
 \begin{cases}
 K_{r,s}\,L(X)^{B}/\log(2X) & \mbox{if } d\ge1 \mbox{ and } s\ge2,\\[2pt]
 K_r\,L(X)^{B-1}/\log(2X) & \mbox{if } d\ge2 \mbox{ and } s=1,\\[2pt]
 K\,L(X)/\log(2X) & \mbox{if } d=1 \mbox{ and } s=1,\\[2pt]
 K_s\,(1+\log X)^{s-1}/X & \mbox{if } d=0,
 \end{cases}
\]
where \(K\) is an absolute constant, \(K_r\) depends only on \(r\), \(K_s\) only on \(s\), and \(K_{r,s}\) only on \(r\) and \(s\). None of them depends on \(C\) or on \(X\).
\end{theoremx}

Assertion~(c) follows from~(b), because leaving out the one input \(z_a\) lowers the transcendence degree by at most one; it is stated separately because it concerns the exponentials alone. The matrix \(C\) is fixed before the tuples are counted. If \(d(C)\ge r-1\), then (b) gives \(\trdeg_k k(z_1,\ldots,z_r,e^{z_1},\ldots,e^{z_r})\ge r\), which is the inequality of Schanuel's conjecture, for all tuples outside the stated proportion. Theorem~\ref{thm:B} is the case \(s=1\) in which \(C\) is the column \((1,\gamma_1,\ldots,\gamma_{r-1})\): there \(d=r-1\), and (b) with \(a=1\) is the algebraic independence of \(\log n,n^{\gamma_1},\ldots,n^{\gamma_{r-1}}\). The column \((1,\beta)\) gives Theorem~\ref{thm:A}. The third line, \(s=d=1\), reduces to Theorem~\ref{thm:A} by writing each column entry as a rational linear combination of \(1\) and one algebraic irrational. The separate estimate from Sections~\ref{sec:plane}--\ref{sec:count} gives \(L(X)\) in place of the \(L(X)^3\) from Lemma~\ref{lem:counting}.

The rows of \(C\) are assumed linearly independent over \(\Q\) because a rational relation between the rows is a rational relation between the \(z_a\) at every tuple.

\begin{remark}\label{rem:fullarray}
Let \(r'\ge2\), let \(\gamma_0=1,\gamma_1,\ldots,\gamma_{r'-1}\) be algebraic numbers linearly independent over \(\Q\), and take as inputs all the products \(\gamma_a\log n_j\) with \(0\le a<r'\) and \(1\le j\le s\). In each coordinate the projected rows span the classes of \(\gamma_1,\ldots,\gamma_{r'-1}\), so every projection has the same image of dimension \(r'-1\). For each \(S\le M\), its image under one projection loses at most \(t-\dim_\Q S\) dimensions, so \(t-\dim_\Q S+e(S)\ge r'-1\). Equality holds at \(S=M\). Thus \(d=d(C)=r'-1\). When \(s\ge r'(r'-1)\), Proposition~\ref{prop:rectangle} gives, at every multiplicatively independent tuple, \(d\) algebraically independent numbers among the \(n_j^{\gamma_a}\) and \(1+d\) among the \(\log n_j\) and the \(n_j^{\gamma_a}\) together. For \(r'\ge3\) these are consequences of the two Diaz theorems. For \(r'=2\) the proof uses Gel'fond--Schneider and Waldschmidt's four-number corollary. A larger input list containing such a rectangle with the same \(d(C)\) inherits both pointwise bounds by field inclusion. Assertion~(b) of Theorem~\ref{thm:C} retains one specified input together with the exponentials, for almost all tuples.
\end{remark}

\subsection*{What is not shown}
For a prescribed algebraic irrational \(\beta\), the count does not decide whether \(\log2\) and \(2^\beta\) are algebraically independent. The constants \(K\), \(K_r\), \(K_s\) and \(K_{r,s}\) are not explicit. The exponents \(B\) and \(B-1\) of \(L(X)\) in Theorems~\ref{thm:B} and~\ref{thm:C} are upper bounds given by the proof, and we do not claim that they are optimal.

For two integers and one algebraic irrational exponent \(\beta\), the whole four-number field already has a pointwise lower bound. Take the four inputs \(\log m\), \(\log n\), \(\beta\log m\), \(\beta\log n\). Schanuel's conjecture predicts that \(\log m\), \(\log n\), \(m^\beta\), \(n^\beta\) are algebraically independent whenever \(m\) and \(n\) are multiplicatively independent. Here \(d(C)=1\), so Theorem~\ref{thm:C} gives two algebraically independent numbers among the four for almost all pairs, and Waldschmidt's Corollaire~3 already gives two at every multiplicatively independent pair. One pair at which all four are algebraically independent would exhibit two algebraically independent logarithms of algebraic numbers, and Waldschmidt's book records that no two such logarithms were known \cite[p.~16]{WaldschmidtBook}.

Call a system satisfying the following rules a realization (Section~\ref{sec:models}). Replace the prime logarithms by labels \(x_p\) in a field containing \(k\), with \(1\) and the labels linearly independent over \(k\). A homomorphism \(E\) on their \(k\)-span turns sums into products and sends \(x_p\) to \(p\). For each nonzero rational combination \(w\) of labels and algebraic irrational \(\gamma\), both \(w\) and \(E(\gamma w)\) are transcendental. The two bounds of Proposition~\ref{prop:rectangle} hold on the labelled directions under its stated hypotheses. These rules force Schanuel's lower bound \(r\) at almost every tuple exactly when \(d(C)\ge r-1\). For every \(C\), Proposition~\ref{prop:model} gives a realization in which, at every tuple, the inputs and their images together have transcendence degree at most \(1+d(C)\) and the images alone at most \(d(C)\). Below the threshold this joint transcendence degree is always less than \(r\) there. These upper bounds concern the constructed realization.

A second realization, for any algebraic irrational exponent \(\beta\), divides the primes into two classes and makes exceptional every product of two primes of different classes (Proposition~\ref{prop:twoclass}); this is a statement about a constructed model, not about the complex exponential. For a suitable division, the number of these products up to \(X\) is at least a positive constant times \(X\,L(X)/\log(2X)\) for large \(X\) (Corollary~\ref{cor:order}). In the other direction, the bound of Theorem~\ref{thm:A} holds in every realization (Proposition~\ref{prop:everyrealization}). So a bound of smaller order for the count in Theorem~\ref{thm:A} cannot be proved from the rules of a realization alone: it would have to use a property of the complex exponential that a realization need not have.

\subsection*{Earlier work}

For one fixed \(\beta\), Proposition~\ref{prop:plane} supplies the witness from Waldschmidt's theorem. Lebowitz-Lockard \cite[Theorem~3.4, p.~498]{LebowitzLockard2019} supplies the density step. For fixed real additive functions of one integer, nonclustering of every nontrivial real linear combination implies nonclustering of every nonconstant real polynomial in them. At each fixed value the upper density of integers whose function values lie in a shrinking neighbourhood tends to zero, so every fixed level set has density zero.
Several special cases of assertions~(a), (b) and~(c) follow pointwise from published results. Waldschmidt \cite[Corollaire~3, p.~192]{Waldschmidt1973} proved: if \(a_1,a_2,b\) are algebraic numbers such that \(\log a_1,\log a_2\) are linearly independent over \(\Q\) and \(b\notin\Q\), then at least two of \(\log a_1,\log a_2,a_1^b,a_2^b\) are algebraically independent. Brownawell \cite[Theorem, p.~22]{Brownawell1974} proved independently a theorem that contains this statement (Section~\ref{sec:inputs}). For the inputs \(\log n_j\) and \(\beta\log n_j\) on \(s\ge2\) integers, where \(d(C)=1\), it follows that the inputs and their exponentials together contain \(2=1+d(C)\) algebraically independent numbers at every multiplicatively independent tuple. Theorem~\ref{thm:C} differs in that it keeps one specified input, and Theorem~\ref{thm:A} in that it has one integer; these density statements do not select a particular tuple.

Diaz \cite[Th\'eor\`eme, p.~268]{DiazBSMF1989} proved: if \(u_1,\ldots,u_n\) and \(v_1,\ldots,v_m\) are two families of complex numbers, each linearly independent over \(\Q\), the numbers \(\exp(u_iv_m)\) are algebraic, and the \(v_j\) satisfy a hypothesis on linear forms that holds for algebraic numbers, then the field generated by the \(u_i\), the \(v_j\) and the \(\exp(u_iv_j)\) has transcendence degree at least \([mn/(m+n)]+1\), where \([x]=\lfloor x\rfloor\). His Th\'eor\`eme~2 in \cite[p.~2]{DiazJNT1989} gives \([mn/(m+n)]\) for the exponentials alone when \(mn>m+n\) and both lists satisfy the linear-form bounds in Theorem~\ref{thm:D1}. Take \(n=s\), \(u_i=\log n_i\) and \(v=(\gamma_1,\ldots,\gamma_{m-1},1)\) as in Remark~\ref{rem:fullarray}. For \(m\ge3\) and \(s\ge m(m-1)\) multiplicatively independent bases, the two theorems give the bounds of that remark. Proposition~\ref{prop:rectangle}, used in the argument for Theorem~\ref{thm:C}, obtains the case \(m=2\) from Gel'fond--Schneider and Waldschmidt's four-number corollary. For one integer, Corollaire~2 of \cite[p.~3]{DiazJNT1989} states that if \(\beta\) is algebraic of degree \(d\ge2\) then at least \([(d+1)/2]\) of the numbers \(n^\beta,\ldots,n^{\beta^{d-1}}\) are algebraically independent, for every \(n\ge2\). For \(d=3\) this is a theorem of Gel'fond \cite[consequence~1 of Theorem~I, p.~15]{Gelfond1949}: for a cubic irrationality \(\beta\), the numbers \(n^\beta\) and \(n^{\beta^2}\) are algebraically independent. Theorem~\ref{thm:B} with \(\gamma_1=\beta\) and \(\gamma_2=\beta^2\) gives the joint independence of these two powers and \(\log n\) for almost all \(n\).

Two parts of Theorem~\ref{thm:C} are classical at every multiplicatively independent tuple. Assertion~(a) follows from Baker's theorem \cite[Theorem~1.6, p.~3]{WaldschmidtBook}: the \(\log n_\ell\) are then linearly independent over \(k\), so the \(z_a\) inherit the independence of the rows of \(C\). When \(d(C)=0\) every entry of \(C\) is rational, the \(e^{z_a}\) are algebraic, and (b) is the transcendence of the nonzero logarithm \(z_a\), which is the theorem of Hermite and Lindemann. For assertion~(a), and for all three assertions when \(d(C)=0\), the count of multiplicatively dependent tuples by Pappalardi, Sha, Shparlinski and Stewart \cite[preprint, Theorem~1.1, (1.7), p.~4]{PappalardiEtAl2018} thus gives exceptional proportion \(O_s(1/X)\).

For \(r\ge2\) and algebraic numbers \(1,\gamma_1,\ldots,\gamma_{r-1}\) linearly independent over \(\Q\), a deduction from the theorem of Diaz on p.~268 also bounds the number of integers \(n\le X\) for which \(\log n,n^{\gamma_1},\ldots,n^{\gamma_{r-1}}\) all lie in one fixed algebraically closed field of transcendence degree less than \(r\): there are at most \((1+\lfloor\log_2X\rfloor)^{r(r-1)-1}\) of them (Remark~\ref{rem:fixedfield}). In Theorems~\ref{thm:A} and~\ref{thm:B} the field, and the polynomial relation, may change with \(n\). The estimate gives density zero for each fixed comparison field. Counting exceptional bases requires control of the union as the field varies. Even the rank-one subgroups generated by individual integers cover all positive integers. In a function field, Zannier \cite[Definitions~1--2 and Theorem~1, pp.~850--851]{Zannier2004} fixes a list of polynomial-exponential terms and bounds the number of classes of integer exponent vectors where they are linearly dependent over the constant field. The coefficients of a relation may vary. The generators and the degrees of the polynomial factors are fixed.

The qualitative consequence of Theorem~\ref{thm:A} for a single \(\beta\) is Proposition~\ref{prop:qual}, and we do not count it among the results of this paper. Assertion~(a) of Theorem~\ref{thm:C} and its case \(d(C)=0\) follow from print, as said above. The results of this paper that we compared with the literature are the following, for ordinary integer bases and fixed algebraic data, the coefficients and degrees of the algebraic relations being allowed to vary with the tuple: the bound \(KXL(X)/\log(2X)\) of Theorem~\ref{thm:A} with \(K\) independent of \(\beta\), and Theorem~\ref{thm:C} as a whole, with its simultaneous conclusions and its bounds. In the published works and public preprints we examined through 6 December 2026, we found no earlier statement of the bound in Theorem~\ref{thm:A} with a constant independent of \(\beta\), or of Theorem~\ref{thm:C} with its simultaneous conclusions and stated uniform exceptional proportions. Theorem~\ref{thm:B} is the case of Theorem~\ref{thm:C} with one column; we made no separate search for it with its exponent.
Density arguments for other statements about values of the exponential function are in print. Srinivasan \cite[added in proof, p.~522]{Srinivasan1974} states that almost all of the numbers \(2^{\pi^k}\) (\(k=1,2,3,\ldots\)) are transcendental, by a theorem of Szemer\'edi. Ramachandra and Srinivasan \cite[p.~42]{RamachandraSrinivasan1983} fix nonzero complex numbers \(\alpha,t_1,\ldots,t_n\) and a transcendental \(t\), with \(n\) a fixed positive integer. For \(x,y>1\) they count the natural numbers \(x<m\le x+y\) for which \(\exp(\alpha t^m)\) is algebraic over \(\Q(t_1,\ldots,t_n)\). Their Final Result (p.~42), deduced there from a theorem of Chudnovsky, states the upper bound \(C(n)y^{1-1/(n+3)}\), with \(C(n)\) effective. Krisman \cite[Theorem~1.1 and Corollary~1.2, p.~2]{Krisman2026} bounds by \(\pi(X)+O(X^{3/4})\) the number of integers \(2\le t\le X\) with \((\log t)^2\) in the \(k\)-span of \(1\) and the logarithms of nonzero algebraic numbers. Outside this set of natural density zero, \(t^{\log t}\) is transcendental.

On 6 December 2026 we searched arXiv, Crossref, zbMATH Open, OpenAlex, MathOverflow, Semantic Scholar and Google Scholar. We screened the entries that Google Scholar returned, through the terminal page of the citing list of each of the five works \cite{Waldschmidt1973,DiazJNT1989,DiazBSMF1989,RamachandraSrinivasan1983,LebowitzLockard2019}, by title and available snippet, consulting relevant texts where accessible. For additive functions of several variables we sampled two pages of Google Scholar keyword results. Some Semantic Scholar keyword searches were throttled, and access to its citation records was limited. We could not retrieve a citing list for Krisman's preprint. We could not obtain the full texts online of Diaz's quadratic-approximation chapter, Tubbs's Qu\'ebec chapter, chapter~7 of Chudnovsky's 1984 monograph, the journal edition of G\"unayd{\i}n's paper and Srinivasan's sequel to \cite{Srinivasan1974}.

\subsection*{Plan}
Section~\ref{sec:inputs} states the published theorems that are used, each with its hypotheses, and derives the rectangular bounds used in Part~II. Part~I consists of Sections~\ref{sec:plane}, \ref{sec:grid} and~\ref{sec:count}. Each contains one statement that can be read without the others: at most two exceptional directions in a rational plane of logarithms (Proposition~\ref{prop:plane}), the eighteen integers (Proposition~\ref{prop:grid}), and the count (Proposition~\ref{prop:count}). Together they give Theorem~\ref{thm:A}. The proof of Proposition~\ref{prop:count} uses lemmas of Section~\ref{sec:counting} that do not depend on the rest of Part~II. Part~II consists of Sections~\ref{sec:ncrank} to~\ref{sec:examples}. Section~\ref{sec:ncrank} describes \(d(C)\) as the rank of a matrix of linear forms in noncommuting variables. Section~\ref{sec:generic} proves that, for sufficiently many independent logarithms, the input differential and the formal linear combinations of logarithmic differentials of powers have a generic span of dimension at least \(1+d(C)\) (Proposition~\ref{prop:rank}). Section~\ref{sec:counting} counts the tuples of integers at which an additive matrix function is singular (Lemma~\ref{lem:counting}), and gives a refinement of Theorem~\ref{thm:C} under a condition on the columns of \(C\) (Proposition~\ref{prop:exclusionsC}). Section~\ref{sec:proofs} proves Theorems~\ref{thm:B} and~\ref{thm:C}. Section~\ref{sec:models} constructs the two realizations described above, and Section~\ref{sec:examples} contains seven examples.

The following table lists what each theorem uses.
\begin{center}\small
\begin{tabular}{@{}p{0.17\textwidth}p{0.36\textwidth}p{0.39\textwidth}@{}}
\hline
Conclusion & From the algebra & From the counting\\
\hline
Theorem~\ref{thm:A} & Propositions~\ref{prop:plane} and~\ref{prop:grid}, Lemma~\ref{lem:rank}(a) and two linear forms chosen for the finite list in Section~\ref{sec:count} & Proposition~\ref{prop:count}, using Lemmas~\ref{lem:extract}--\ref{lem:primes}, \ref{lem:few}, \ref{lem:product} and~\ref{lem:orbit} of Section~\ref{sec:counting}\\
Theorem~\ref{thm:C}, \(d\ge1\) except \(s=d=1\) & Lemma~\ref{lem:inputs}(ii) for (a), Propositions~\ref{prop:rank} and~\ref{prop:passage} for (b) and (c) & Lemma~\ref{lem:inputs}(i) for (a), Lemma~\ref{lem:counting} for (b) and (c)\\
Theorem~\ref{thm:C}, \(s=d=1\) & Lemma~\ref{lem:inputs}(ii) for (a), reduction to \(n^\beta\) and Theorem~\ref{thm:GS} for (c) & Theorem~\ref{thm:A} for (b)\\
Theorem~\ref{thm:C}, \(d=0\) & Lemma~\ref{lem:inputs}(ii) and (iii) & Lemma~\ref{lem:inputs}(i)\\
Theorem~\ref{thm:B} & assertion~(b) of Theorem~\ref{thm:C} for \(a=1\) and the column \((1,\gamma_1,\ldots,\gamma_{r-1})\) & the one-integer bound of Theorem~\ref{thm:C} for \(d=r-1\ge2\)\\
\hline
\end{tabular}
\end{center}

\section{The published theorems that are used}\label{sec:inputs}

A \emph{logarithm of an algebraic number} is a complex number \(w\) with \(e^w\in k^\times\); every determination is allowed. For such a \(w\) and \(\gamma\in k\) the number \(e^{\gamma w}\) is a value of the power \((e^w)^\gamma\), and for an integer \(n\ge2\) we write \(n^\gamma=\exp(\gamma\log n)\). Positive rational numbers \(x_1,\ldots,x_h\) are \emph{multiplicatively independent} if \(\log x_1,\ldots,\log x_h\) are linearly independent over \(\Q\). Transcendence degrees over \(k\) and over \(\Q\) are equal, because \(k\) is algebraic over \(\Q\).

\begin{theorem}[Hermite and Lindemann {\cite[Theorem~1.2, p.~2]{WaldschmidtBook}}]\label{thm:HL}
Let \(w\) be a nonzero complex number. Then at least one of \(w\) and \(e^w\) is transcendental. In particular every nonzero logarithm of an algebraic number is transcendental.
\end{theorem}

\begin{theorem}[Gel'fond and Schneider {\cite[Theorem~1.4 and the lines after it, p.~3]{WaldschmidtBook}}]\label{thm:GS}
Let \(w\) be a nonzero logarithm of an algebraic number and let \(\beta\) be an algebraic irrational number. Then \(e^{\beta w}\) is transcendental.
\end{theorem}

The case \(e^w=1\) is included in the statement as quoted: the cited page takes \(w=2\pi i\) and \(\beta=-i/2\) to obtain the transcendence of \(e^\pi\).

\begin{theorem}[Baker {\cite[Theorem~1.6, p.~3]{WaldschmidtBook}}]\label{thm:Baker}
Let \(w_1,\ldots,w_n\) be \(\Q\)-linearly independent logarithms of algebraic numbers. Then \(1,w_1,\ldots,w_n\) are linearly independent over \(k\).
\end{theorem}

\begin{theorem}[Waldschmidt {\cite[Th\'eor\`eme and Corollaire~3, p.~192]{Waldschmidt1973}}]\label{thm:W}
Let \(x\) and \(y\) be \(\Q\)-linearly independent logarithms of algebraic numbers, and let \(\beta\) be an algebraic irrational number. Then at least two of the four numbers \(x\), \(y\), \(e^{\beta x}\), \(e^{\beta y}\) are algebraically independent; that is,
\[
 \trdeg_k k(x,y,e^{\beta x},e^{\beta y})\ge2.
\]
\end{theorem}

Brownawell \cite[Theorem, p.~22]{Brownawell1974} proved separately, as Diaz records \cite[p.~267]{DiazBSMF1989}: if \(\alpha,\beta,\gamma\) are nonzero complex numbers with \(\alpha\notin\Q\) and \(\beta\notin\Q\), and \(e^{\gamma}\) and \(e^{\alpha\gamma}\) are algebraic, then at least two of \(\alpha,\beta,\gamma,e^{\beta\gamma},e^{\alpha\beta\gamma}\) are algebraically independent. With \(\gamma=x\), \(\alpha=y/x\) and Brownawell's \(\beta\) equal to ours, the five numbers are \(y/x\), \(\beta\), \(x\), \(e^{\beta x}\), \(e^{\beta y}\), and the inequality of Theorem~\ref{thm:W} follows.

The next two theorems are due to Diaz. We keep his letters: there are \(n\) numbers \(u_i\) and \(m\) numbers \(v_j\).

\begin{theorem}[Diaz {\cite[Th\'eor\`eme~2, p.~2]{DiazJNT1989}}]\label{thm:D1}
Let \(u_1,\ldots,u_n\) and \(v_1,\ldots,v_m\) be two families of complex numbers, each linearly independent over \(\Q\), with \(mn>m+n\). Suppose that for all sufficiently large \(Y\) and every nonzero integer vector \((\lambda_1,\ldots,\lambda_n)\) with \(\max_i|\lambda_i|\le Y\),
\[
 \Bigl|\sum_{i=1}^n\lambda_iu_i\Bigr|\ge\exp\bigl(-Y^{mn/(2m+n)}\bigr),
\]
and that for all sufficiently large \(Y\) and every nonzero integer vector \((\mu_1,\ldots,\mu_m)\) with \(\max_j|\mu_j|\le Y\),
\[
 \Bigl|\sum_{j=1}^m\mu_jv_j\Bigr|\ge\exp\bigl(-\min(Y\log Y,\;Y^{mn/(m+2n)})\bigr).
\]
Then
\[
 \trdeg_\Q\Q\bigl(e^{u_iv_j}:1\le i\le n,\ 1\le j\le m\bigr)\ge\Bigl[\frac{mn}{m+n}\Bigr].
\]
\end{theorem}

\begin{theorem}[Diaz {\cite[Th\'eor\`eme, p.~268]{DiazBSMF1989}}]\label{thm:D2}
Let \(u_1,\ldots,u_n\) and \(v_1,\ldots,v_m\) be two families of complex numbers, each linearly independent over \(\Q\). Suppose that the numbers \(e^{u_1v_m},\ldots,e^{u_nv_m}\) are algebraic, and that for all sufficiently large \(Y\) and every nonzero integer vector \((\mu_1,\ldots,\mu_m)\) with \(\max_j|\mu_j|\le Y\),
\[
 \Bigl|\sum_{j=1}^m\mu_jv_j\Bigr|\ge\exp(-Y).
\]
Then
\[
 \trdeg_\Q\Q\bigl(u_i,\,v_j,\,e^{u_iv_j}:1\le i\le n,\ 1\le j\le m\bigr)\ge\Bigl[\frac{mn}{m+n}\Bigr]+1.
\]
\end{theorem}

Part~II uses the following proposition, which also gives the pointwise bounds of Remark~\ref{rem:fullarray}.

\begin{proposition}\label{prop:rectangle}
Let \(q\ge1\) and \(n\ge q(q+1)\) be integers. Let \(y_1,\ldots,y_n\) be \(\Q\)-linearly independent logarithms of algebraic numbers, and let \(\delta_1,\ldots,\delta_q\) be algebraic numbers such that \(1,\delta_1,\ldots,\delta_q\) are linearly independent over \(\Q\). Put \(P_*=k\bigl(e^{\delta_jy_i}:1\le i\le n,\ 1\le j\le q\bigr)\). Then
\begin{equation}\label{eq:rectangle}
 \trdeg_kP_*\ge q,\qquad\trdeg_kP_*(y_1,\ldots,y_n)\ge q+1.
\end{equation}
\end{proposition}

For \(q=1\) the bounds follow from Theorems~\ref{thm:GS} and~\ref{thm:W}, respectively. For \(q\ge2\) they follow from Theorems~\ref{thm:D1} and~\ref{thm:D2} for the \(n\) logarithms and the \(q+1\) numbers \(\delta_1,\ldots,\delta_q,1\); the number \(q(q+1)\) is the least \(n\) for which the integer part in those theorems reaches \(q\). What has to be checked is that logarithms of algebraic numbers and algebraic numbers satisfy the hypotheses on linear forms, and this is a bound of Liouville type.

\begin{proof}
Take \(u_i=y_i\) and \((v_1,\ldots,v_m)=(\delta_1,\ldots,\delta_q,1)\), so that \(m=q+1\). At \(n=q(q+1)\) the fraction \(mn/(m+n)\) equals \(q\), and it increases with \(n\), so \([mn/(m+n)]\ge q\) for \(n\ge q(q+1)\). Suppose first that \(q\ge2\). Then \(mn>m+n\), and \(mn/(2m+n)\ge q(q+1)/(q+2)>1\).

We claim that there is \(c>0\), depending on \(y_1,\ldots,y_n\), such that every nonzero integer combination \(\Lambda=\sum_i\lambda_iy_i\) with \(\max_i|\lambda_i|\le Y\) and \(Y\ge1\) satisfies \(|\Lambda|\ge\exp(-cY)\). If \(e^\Lambda=1\), then \(\Lambda\) is a nonzero multiple of \(2\pi i\) and \(|\Lambda|\ge2\pi\). If \(|\Lambda|>1\) there is nothing to prove. In the remaining case \(e^\Lambda\ne1\) and \(|\Lambda|\le1\), so \(|e^\Lambda-1|\le e|\Lambda|\), and it is enough to bound \(|e^\Lambda-1|\) from below.

Let \(E\) be a number field of degree \(D\) containing the algebraic numbers \(\alpha_i=e^{y_i}\), let \(g\ge1\) be an integer such that every \(g\alpha_i\) and every \(g\alpha_i^{-1}\) is an algebraic integer, and let \(H\ge1\) bound the absolute values of all conjugates of all \(\alpha_i\) and \(\alpha_i^{-1}\). Then \(e^\Lambda=\prod_i\alpha_i^{\lambda_i}\) lies in \(E\), and \(\omega=g^{\sum_i|\lambda_i|}(e^\Lambda-1)\) is a nonzero algebraic integer of \(E\). Each conjugate of \(\omega\) has absolute value at most \(g^{nY}(H^{nY}+1)\le(2gH)^{nY}\), and the product of all \(D\) conjugates is a nonzero rational integer. Hence \(|\omega|\ge(2gH)^{-(D-1)nY}\) and \(|e^\Lambda-1|\ge g^{-nY}(2gH)^{-(D-1)nY}\). This proves the claim.

The same argument for the algebraic numbers \(v_1,\ldots,v_m\) gives \(c'>0\) and \(\kappa\ge0\) with \(|\sum_j\mu_jv_j|\ge c'Y^{-\kappa}\) for every nonzero integer vector \((\mu_j)\) with \(\max_j|\mu_j|\le Y\).

Indeed, choose a number field of degree \(D'\) containing all the \(v_j\), and a positive integer \(g'\) such that each \(g'v_j\) is an algebraic integer. Then \(g'\sum_j\mu_jv_j\) is a nonzero algebraic integer each of whose conjugates has absolute value at most a constant times \(Y\), and its norm is a nonzero rational integer; one may take \(\kappa=D'-1\).

For large \(Y\) we have \(\exp(-cY)\ge\exp(-Y^{mn/(2m+n)})\), because the exponent is larger than \(1\), and \(c'Y^{-\kappa}\) is larger than both \(\exp(-Y)\) and \(\exp(-\min(Y\log Y,Y^{mn/(m+2n)}))\). So the hypotheses of Theorem~\ref{thm:D1} hold, and those of Theorem~\ref{thm:D2} hold because \(e^{u_iv_m}=e^{y_i}\) is algebraic. Theorem~\ref{thm:D1} gives \(q\) algebraically independent numbers among the \(e^{y_iv_j}\). Those with \(v_j=1\) are algebraic, so \(\trdeg_kP_*\ge q\). Theorem~\ref{thm:D2} gives transcendence degree at least \(q+1\) for the field generated by the \(y_i\), the algebraic numbers \(v_j\) and the \(e^{y_iv_j}\), whose compositum with \(k\) is \(P_*(y_1,\ldots,y_n)\). Since \(k/\Q\) is algebraic, this last field has transcendence degree at least \(q+1\) over \(k\).

Let \(q=1\). Then \(n\ge2\) and \(\delta_1\) is an algebraic irrational number. The first inequality in \eqref{eq:rectangle} holds because \(e^{\delta_1y_1}\) is transcendental (Theorem~\ref{thm:GS}), and the second is Theorem~\ref{thm:W} for \(y_1\), \(y_2\) and \(\delta_1\).
\end{proof}

\begin{remark}\label{rem:fixedfield}
Let \(r\ge2\), let \(1,\gamma_1,\ldots,\gamma_{r-1}\) be algebraic numbers linearly independent over \(\Q\), and let \(\mathcal K\subset\C\) be an algebraically closed field of transcendence degree \(a<r\) over \(k\). The positive rational numbers \(x\) for which \(\log x\) and all the \(x^{\gamma_i}\) lie in \(\mathcal K\) form a multiplicative group \(G\). If \(G\) contains \(u\ge1\) multiplicatively independent elements, Theorem~\ref{thm:D2}, applied to their logarithms and to \(\gamma_1,\ldots,\gamma_{r-1},1\), gives \([ru/(r+u)]+1\le a\). Hence \(G=\{1\}\) when \(a=0\), and \(u<ra/(r-a)\le r(r-1)\) when \(a\ge1\). The rational span of the prime valuation vectors of \(G\) therefore has finite dimension \(h\le r(r-1)-1\), and \(h\) suitable primes determine an element of \(G\) by its exponents at them. An integer up to \(X\) has each exponent between \(0\) and \(\lfloor\log_2X\rfloor\). So \(G\) contains at most \((1+\lfloor\log_2X\rfloor)^{r(r-1)-1}\) integers up to \(X\). This count is a consequence of the theorem printed on p.~268 of \cite{DiazBSMF1989}. It concerns one field \(\mathcal K\). In Theorems~\ref{thm:A} and~\ref{thm:B} the field that contains \(\log n,n^{\gamma_1},\ldots,n^{\gamma_{r-1}}\), and the equation between them, may change with \(n\). Countably many groups can contain every positive integer: the groups generated by single integers do.
\end{remark}

\section{Exceptional directions in a plane of logarithms}\label{sec:plane}

Sections~\ref{sec:plane}, \ref{sec:grid} and~\ref{sec:count} form Part~I. In them \(\beta\) is a fixed algebraic irrational number.

A nonzero logarithm \(w\) of an algebraic number is \emph{exceptional} if \(w\) and \(e^{\beta w}\) are algebraically dependent. Both numbers are transcendental (Theorems~\ref{thm:HL} and~\ref{thm:GS}), so \(w\) is exceptional exactly when \(\trdeg_kk(w,e^{\beta w})=1\). An integer \(n\ge2\) is exceptional when \(\log n\) is, which is the definition of the introduction.

If \(q=M/N\) is a nonzero rational number, then \((e^{\beta qw})^N=(e^{\beta w})^M\), so the fields \(k(w,e^{\beta w})\) and \(k(qw,e^{\beta qw})\) have the same algebraic closure, and \(qw\) is exceptional exactly when \(w\) is. We therefore speak of an exceptional \emph{rational direction} \(\Q w\).

For a field \(F\) containing \(k\) we write \(\Omega_F\) for the \(F\)-vector space of K\"ahler differentials of \(F\) over \(k\) and \(d\colon F\to\Omega_F\) for the universal \(k\)-derivation. For nonzero \(f\in F\) we put \(d\log f=df/f\); then \(d\log(fg)=d\log f+d\log g\). The exterior derivative \(\Omega_F\to\Lambda^2\Omega_F\) sends \(f\,dg\) to \(df\wedge dg\); a form is \emph{closed} if its exterior derivative is zero, and \(dg\) and \(d\log g\) are closed.

\begin{lemma}\label{lem:rank}
Let \(F\) be a field containing \(k\) and let \(f_1,\ldots,f_m\in F\).
\begin{enumerate}
\item[(a)] The dimension of the \(F\)-span of \(df_1,\ldots,df_m\) in \(\Omega_F\) is \(\trdeg_kk(f_1,\ldots,f_m)\). In particular \(df_1=0\) exactly when \(f_1\in k\), and \(df_1\wedge df_2=0\) exactly when \(f_1\) and \(f_2\) are algebraically dependent.
\item[(b)] If \(F'\) is a field containing \(F\), the natural map \(\Omega_F\otimes_FF'\to\Omega_{F'}\) is injective.
\end{enumerate}
\end{lemma}

The differential of an element that is algebraic over \(k(f_1,\ldots,f_t)\) is a combination of \(df_1,\ldots,df_t\), as one sees by differentiating its minimal equation. In the other direction, the differentials of algebraically independent elements are linearly independent because the partial derivatives with respect to them exist on \(F\).

\begin{proof}
Put \(t=\trdeg_kk(f_1,\ldots,f_m)\) and number the \(f_j\) so that \(f_1,\ldots,f_t\) are algebraically independent. Let \(j>t\), let \(P(T)=\sum_he_hT^h\) be the minimal polynomial of \(f_j\) over \(k(f_1,\ldots,f_t)\), and apply \(d\) to \(P(f_j)=0\):
\[
 P'(f_j)\,df_j+\sum_hf_j^h\,de_h=0.
\]
Here \(P'(f_j)\ne0\) because the characteristic is zero, and each \(de_h\) is a combination of \(df_1,\ldots,df_t\) because \(e_h\) is a rational function of \(f_1,\ldots,f_t\). So \(df_j\) lies in the span of \(df_1,\ldots,df_t\), and the dimension is at most \(t\).

Choose a transcendence basis of \(F\) over \(k\) that contains \(f_1,\ldots,f_t\). For \(i\le t\) the partial derivative \(\delta_i\) with respect to \(f_i\) is a \(k\)-derivation of the purely transcendental field \(E\) generated by this basis, and it extends to a \(k\)-derivation \(D_i\) of \(F\). Indeed, every finite extension of \(E\) inside \(F\) has the form \(E(u)\), and the minimal polynomial \(P\) of \(u\) over \(E\) has \(P'(u)\ne0\) because the characteristic is zero. A derivation of \(E(u)\) extending \(\delta_i\) must send \(u\) to \(-P^{\delta_i}(u)/P'(u)\), where \(P^{\delta_i}\) is obtained by applying \(\delta_i\) to the coefficients of \(P\); conversely \(g(u)\mapsto g^{\delta_i}(u)-g'(u)P^{\delta_i}(u)/P'(u)\), for \(g\in E[Y]\), vanishes when \(P\) divides \(g\) and so defines such a derivation. By this uniqueness the derivations on two finite extensions of \(E\) inside \(F\) agree on their intersection, and \(F\) is the union of these extensions, so together they define \(D_i\) \cite[Theorem~25.3, pp.~195--196, and pp.~201--202]{MatsumuraCRT}. By the universal property of \(\Omega_F\) there is an \(F\)-linear form \(\varphi_i\) on \(\Omega_F\) with \(\varphi_i(df)=D_i(f)\) for all \(f\in F\). Since \(\varphi_i(df_j)\) is \(1\) for \(i=j\le t\) and \(0\) for \(i\ne j\le t\), the differentials \(df_1,\ldots,df_t\) are linearly independent. This proves the first sentence of (a). The two particular cases follow because \(k\) is algebraically closed and because two vectors are linearly dependent exactly when their exterior product is zero.

For (b), let \((g_i)_{i\in I}\) be a transcendence basis of \(F\) over \(k\). By (a), applied in \(F\) to finite subfamilies and to one further element of \(F\), the \(dg_i\) form a basis of \(\Omega_F\). By (a), applied in \(F'\), their images in \(\Omega_{F'}\) are linearly independent over \(F'\). Since the \(dg_i\otimes1\) form a basis of \(\Omega_F\otimes_FF'\), the natural map is injective; this is the characteristic-zero case of \cite[Theorem~26.6, pp.~202--203]{MatsumuraCRT}.
\end{proof}

By Lemma~\ref{lem:rank}(b) we regard \(\Omega_F\) as a subset of \(\Omega_{F'}\) and \(\Lambda^2\Omega_F\) as a subset of \(\Lambda^2\Omega_{F'}\), and a relation between differentials of elements of \(F\) may be tested in either space.

\begin{lemma}\label{lem:direction}
Let \(a\) and \(b\) be logarithms of algebraic numbers, let \(F\) be a field containing \(k(a,b,e^{\beta a},e^{\beta b})\), and let \(c_1,c_2\in\Q\). Put \(w=c_1a+c_2b\). Then \(e^{\beta w}\) is algebraic over \(F\), and in \(\Omega_{F(e^{\beta w})}\)
\[
 dw=c_1\,da+c_2\,db,\qquad d\log e^{\beta w}=c_1\,d\log e^{\beta a}+c_2\,d\log e^{\beta b}.
\]
\end{lemma}

\begin{proof}
The first formula holds because \(d\) is \(k\)-linear and \(c_1,c_2\in k\). Let \(N\ge1\) be an integer with \(Nc_1,Nc_2\in\Z\). Then \((e^{\beta w})^N=(e^{\beta a})^{Nc_1}(e^{\beta b})^{Nc_2}\) lies in \(F\), so \(e^{\beta w}\) is algebraic over \(F\). Applying \(d\log\) to both sides and dividing by \(N\) gives the second formula.
\end{proof}

\begin{proposition}\label{prop:plane}
Let \(a\) and \(b\) be \(\Q\)-linearly independent logarithms of algebraic numbers. Then at most two rational directions in the plane \(\Q a+\Q b\) are exceptional. In particular \(a\), \(b\) and \(a+b\) are not all exceptional.
\end{proposition}

The exceptional directions are the zeros of a quadratic form in two variables, so there are at most two of them unless the form vanishes identically. If it did, \(e^{\beta a}\) would be algebraic over \(k(a)\) with logarithmic derivative a function \(f\), and \(e^{\beta b}\) algebraic over \(k(b)\) with the same \(f\). Theorem~\ref{thm:W} makes \(a\) and \(b\) algebraically independent in that situation, so \(f\) is a constant, and no nonzero algebraic function of \(a\) has a nonzero constant logarithmic derivative.

\begin{proof}
Put \(U=e^{\beta a}\), \(V=e^{\beta b}\) and \(F=k(a,b,U,V)\), and write
\[
 A=da,\qquad B=db,\qquad S=d\log U,\qquad T=d\log V
\]
in \(\Omega_F\). Let \((c_1,c_2)\in\Q^2\) be nonzero and \(w=c_1a+c_2b\); then \(w\ne0\). By Lemma~\ref{lem:direction} and Lemma~\ref{lem:rank}(a), applied in \(F(e^{\beta w})\), the direction \(\Q w\) is exceptional exactly when
\[
 W(c_1,c_2)=(c_1A+c_2B)\wedge(c_1S+c_2T)
\]
is zero. So the exceptional directions are the rational projective zeros of \(W\).

Suppose that \(W\) vanishes identically. Its coefficients of \(c_1^2\) and \(c_2^2\) are \(A\wedge S\) and \(B\wedge T\). None of \(A,B,S,T\) is zero, because \(a,b,U,V\) are transcendental (Theorems~\ref{thm:HL} and~\ref{thm:GS}). Hence \(S=fA\) and \(T=gB\) with nonzero \(f,g\in F\).

The four forms then span the same space as \(A\) and \(B\). By Theorem~\ref{thm:W} and Lemma~\ref{lem:rank}(a) this space has dimension at least two, so \(A\) and \(B\) are linearly independent. The coefficient of \(c_1c_2\) in \(W\) is \(A\wedge T+B\wedge S=(g-f)\,A\wedge B\). It is zero, so \(f=g\).

We show that \(f\in k(a,U)\). Since \(A\wedge S=0\), the elements \(a\) and \(U\) are algebraically dependent, and \(a\) is transcendental, so \(U\) is algebraic over \(k(a)\).

Let \(\Phi(a,Y)\) be the minimal polynomial of \(U\) over \(k(a)\), in the variable \(Y\). Differentiating \(\Phi(a,U)=0\) gives \(\Phi_a(a,U)\,da+\Phi_Y(a,U)\,dU=0\) with \(\Phi_Y(a,U)\ne0\), where \(\Phi_a\) and \(\Phi_Y\) are the partial derivatives. So \(S=-\Phi_a(a,U)\,(U\,\Phi_Y(a,U))^{-1}A\), and since \(A\ne0\) the coefficient is \(f\). In the same way \(g\in k(b,V)\).

The fields \(k(a,U)\) and \(k(b,V)\) have transcendence degree one over \(k\). An element of both that is transcendental over \(k\) would make \(a\) and \(b\) algebraic over the field it generates, whereas \(a\) and \(b\) are algebraically independent because \(A\) and \(B\) are linearly independent. So the two fields meet in \(k\), and \(f=g\in k^\times\).

Now \(dU=fU\,da\) in the field \(k(a,U)\), which is finite over \(k(a)\). Let \(R\in k(a)\) be the norm of \(U\), the product of the conjugates of \(U\) over \(k(a)\). Differentiating this product with respect to \(a\) gives \(R'/R=[k(a,U):k(a)]\,f\).

In detail, the derivation \(d/da\) of \(k(a)\) extends uniquely to every finite extension, and the extensions commute with the embeddings over \(k(a)\), by uniqueness. For each embedding \(\sigma\) of \(k(a,U)\) into an algebraic closure of \(k(a)\) we get \(\sigma(U)'=\sigma(U')=f\,\sigma(U)\), because \(f\) is a constant; the logarithmic derivative of the product is the sum of the logarithmic derivatives of its factors. Since \(a\) is transcendental over \(k\), the equality for \(R'/R\) is an identity in the rational function field with coordinate \(a\), so we may compare its two sides at infinity.

The logarithmic derivative of a nonzero rational function tends to zero at infinity, so it is not a nonzero constant. This contradicts \(R'/R=[k(a,U):k(a)]\,f\ne0\). Hence \(W\) is not identically zero. Choose an \(F\)-linear form on \(\Lambda^2\Omega_F\) that does not vanish on all three coefficients of \(W\). Its value on \(W(c_1,c_2)\) is a nonzero binary quadratic form over \(F\), which has at most two projective zeros. So at most two rational directions are exceptional. The directions of \(a\), \(b\) and \(a+b\) are \((1,0)\), \((0,1)\) and \((1,1)\), and they are distinct.
\end{proof}

Theorem~\ref{thm:W} is used once, to make \(A\) and \(B\) independent; Theorems~\ref{thm:HL} and~\ref{thm:GS} are used to know that the four forms are nonzero.

\begin{corollary}\label{cor:236}
At least one of the integers \(2\), \(3\) and \(6\) is not exceptional.
\end{corollary}

\begin{proof}
By unique factorisation \(2^x=3^y\) with integers \(x,y\) only for \(x=y=0\), so \(\log2\) and \(\log3\) are linearly independent over \(\Q\). Apply Proposition~\ref{prop:plane} to \(a=\log2\) and \(b=\log3\), with \(a+b=\log6\).
\end{proof}

\section{Eighteen integers}\label{sec:grid}

\begin{proposition}\label{prop:grid}
Let \(c\) be a positive integer and let \(P_1,P_2,P_3\) be pairwise disjoint sets of primes with three, three and two elements. Then at least one of the eighteen integers
\[
 c\,p\,q\,u\qquad(p\in P_1,\ q\in P_2,\ u\in P_3)
\]
is not exceptional.
\end{proposition}

Suppose that all eighteen were exceptional. The logarithms of two of these integers related by one prime switch are linearly independent over \(\Q\), so Proposition~\ref{prop:plane} makes the logarithm of their quotient nonexceptional. Two linear forms on the differential space give matrices with \(M(xy)=M(x)+M(y)\). All eighteen determinants vanish, and the forms can be chosen so that the determinant at each quotient is nonzero. Taking mixed differences at four corners makes the three spaces spanned by the quotient matrices pairwise orthogonal for the polar form of the determinant. The first two spaces are orthogonal complements. A quotient matrix from the third space therefore pairs to zero with itself and has determinant zero, a contradiction.

We fix notation for this section. Let \(\mathcal P\) be the finite set of primes that divide \(c\) or lie in \(P_1\cup P_2\cup P_3\), let \(\Gamma\) be the group of positive rational numbers all of whose prime factors lie in \(\mathcal P\), and let \(F=k(\log p,\,p^\beta:p\in\mathcal P)\). For \(x\in\Gamma\) both \(\log x\) and \(x^\beta=e^{\beta\log x}\) lie in \(F\), the second being a product of integer powers of the \(p^\beta\). Put
\[
 A(x)=d(\log x),\qquad B(x)=d\log(x^\beta)
\]
in \(\Omega_F\). Then \(A(xy)=A(x)+A(y)\) and \(B(xy)=B(x)+B(y)\). We call \(x\ne1\) exceptional when \(\log x\) is. For \(x\ne1\), Lemma~\ref{lem:rank}(a) shows that \(x\) is exceptional exactly when \(A(x)\wedge B(x)=0\), that is, when \(A(x)\) and \(B(x)\) are linearly dependent.

\begin{lemma}\label{lem:stacked}
Let \(x,y\in\Gamma\) be multiplicatively independent and not exceptional. Then the two elements \((A(x),B(x))\) and \((A(y),B(y))\) of \(\Omega_F\oplus\Omega_F\) are linearly independent over \(F\).
\end{lemma}

A factor of proportionality \(f\) would have a differential proportional both to \(A(x)\) and to \(B(x)\), which are independent; so \(f\) would be a constant, and \(\log y-f\log x\) would be a constant too, against Baker's theorem.

\begin{proof}
Suppose that they are linearly dependent. Since \(A(x)\ne0\), there is \(f\in F\) with \(A(y)=fA(x)\) and \(B(y)=fB(x)\). The four forms are closed, so the exterior derivative gives \(df\wedge A(x)=0\) and \(df\wedge B(x)=0\). As \(x\) is not exceptional, \(A(x)\) and \(B(x)\) are linearly independent, and a form whose exterior products with both are zero is a multiple of each, hence zero. So \(df=0\) and \(f\in k\) by Lemma~\ref{lem:rank}(a). Then \(d(\log y-f\log x)=0\), so \(\log y-f\log x\in k\). This is a linear relation between \(1\), \(\log x\) and \(\log y\) over \(k\), and it contradicts Theorem~\ref{thm:Baker}, because \(\log x\) and \(\log y\) are linearly independent over \(\Q\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:grid}]
Suppose that all eighteen integers are exceptional. Let \(n\) and \(n'\) be two of them that differ in exactly one of the three primes, say \(n=cpqu\) and \(n'=cp'qu\) with \(p\ne p'\) in \(P_1\). The vectors of the exponents of the primes in \(n\) and in \(n'\) are distinct, their entries are nonnegative, and the sums of their entries are equal and positive.

If \(\xi\) times the first vector equals \(\eta\) times the second, with rational \(\xi,\eta\) not both zero, then comparing the sums of the entries gives \(\xi=\eta\ne0\), and the vectors are equal. So the two vectors are linearly independent over \(\Q\), and by unique factorisation so are \(\log n\) and \(\log n'\).

Both \(\log n\) and \(\log n'\) are exceptional. By Proposition~\ref{prop:plane} no third direction in their plane is exceptional; in particular \(\log n'-\log n=\log(p'/p)\) is not. The same holds in the other two sets. So \(p'/p\) is not exceptional whenever \(p\ne p'\) lie in the same set \(P_i\).

Write \(P_1=\{p_1,p_2,p_3\}\), \(P_2=\{q_1,q_2,q_3\}\) and \(P_3=\{u_1,u_2\}\). For a pair \(\lambda=(\lambda_1,\lambda_2)\) of \(F\)-linear forms on \(\Omega_F\) and \(x\in\Gamma\) put
\[
 M(x)=\begin{pmatrix}\lambda_1(A(x))&\lambda_2(A(x))\\ \lambda_1(B(x))&\lambda_2(B(x))\end{pmatrix}\in\Mat_2(F).
\]
Then \(M(xy)=M(x)+M(y)\), and \(\det M(x)=0\) when \(x\) is exceptional, because the two rows are then linearly dependent. We choose \(\lambda\) such that
\begin{enumerate}
\item[(1)] \(\det M(p'/p)\ne0\) whenever \(p\ne p'\) lie in the same set \(P_i\);
\item[(2)] \(M(p_2/p_1)\) and \(M(p_3/p_1)\) are linearly independent over \(F\), and so are \(M(q_2/q_1)\) and \(M(q_3/q_1)\).
\end{enumerate}

Such a choice exists. Fix a basis of \(\Omega_F\), which has finite dimension \(m\), so that the pairs \(\lambda\) are the points of \(F^{2m}\). For (1) we must keep each of finitely many determinant polynomials nonzero. For each pair in (2) it suffices to select one \(2\times2\) minor of the two rows of matrix entries whose polynomial in \(\lambda\) is not identically zero, and to keep that selected minor nonzero. For (1), \(A(x)\) and \(B(x)\) are linearly independent when \(x=p'/p\), so some \(\lambda\) has \(M(x)\) equal to the identity. For (2), the quotients \(x=p_2/p_1\) and \(y=p_3/p_1\) are multiplicatively independent and not exceptional, so by Lemma~\ref{lem:stacked} the matrix whose two rows are the coordinates of \((A(x),B(x))\) and of \((A(y),B(y))\) has a nonzero \(2\times2\) minor. The two columns of this minor involve at most two of the coordinate forms of the basis. Taking these for \(\lambda_1\) and \(\lambda_2\) (with any second form if only one is involved) makes the same minor one of the minors of the entries of \(M(x)\) and \(M(y)\). The same applies to \(q_2/q_1\) and \(q_3/q_1\). A finite product of nonzero polynomials over the infinite field \(F\) is nonzero at some point, and this point is the required \(\lambda\).

On the space \(\Mat_2(F)\), of dimension four, the determinant is a nondegenerate quadratic form. Let \(\langle Y,Z\rangle=\det(Y+Z)-\det Y-\det Z\) be its polar form, which is bilinear and symmetric. For all \(Y,D,D'\in\Mat_2(F)\),
\[
 \det(Y+D+D')-\det(Y+D)-\det(Y+D')+\det Y=\langle D,D'\rangle.
\]
Let \(V_i\) be the \(F\)-span of the matrices \(M(p'/p)\) with \(p,p'\in P_i\). Take \(p,p'\in P_1\), \(q,q'\in P_2\) and \(u\in P_3\), and put \(Y=M(cpqu)\), \(D=M(p'/p)\) and \(D'=M(q'/q)\). The matrices \(Y\), \(Y+D\), \(Y+D'\) and \(Y+D+D'\) are the images under \(M\) of the integers \(cpqu\), \(cp'qu\), \(cpq'u\) and \(cp'q'u\), which are exceptional, so the four determinants vanish and \(\langle D,D'\rangle=0\). Hence \(V_1\) and \(V_2\) are orthogonal. In the same way \(V_3\) is orthogonal to \(V_1\) and to \(V_2\).

By (2) the spaces \(V_1\) and \(V_2\) have dimension at least two. The form is nondegenerate, so the orthogonal complement \(V_1^\perp\) has dimension \(4-\dim V_1\le2\), and it contains \(V_2\). Therefore \(V_2=V_1^\perp\), both spaces have dimension two, and \(V_1=V_2^\perp\). The matrix \(D''=M(u_2/u_1)\) lies in \(V_3\), hence in \(V_1^\perp\cap V_2^\perp=V_2\cap V_2^\perp\). So \(\langle D'',D''\rangle=2\det D''=0\), which contradicts (1).
\end{proof}

The first two sets have three primes each because two independent quotients are needed in each of \(V_1\) and \(V_2\); the third set supplies one quotient, so two primes suffice there. Theorem~\ref{thm:Baker} enters through Lemma~\ref{lem:stacked}, and Theorem~\ref{thm:W} through Proposition~\ref{prop:plane}.

\section{The count, and the proof of Theorem A}\label{sec:count}

\begin{proposition}\label{prop:count}
Let \(X\ge3\) be real and put \(T=8\lceil X\rceil\). Let \(F\) be a field of characteristic zero, and assign a matrix \(M_p\in\Mat_2(F)\) to each prime \(p\le T\). For \(2\le n\le T\) put \(M(n)=\sum_{p\mid n}\ord_p(n)M_p\), where \(\ord_p(n)\) is the exponent of \(p\) in \(n\). Let \(E\) be the set of integers \(2\le n\le T\) for which \(\det M(n)=0\).
Suppose that \(E\) contains no set \(\{cpqu:p\in P_1,\ q\in P_2,\ u\in P_3\}\) with \(c\) a positive integer and \(P_1,P_2,P_3\) pairwise disjoint sets of primes of sizes \(3,3,2\), respectively. Then
\[
 \#\{n\in E:n\le X\}\le K\,\frac{X\,L(X)}{\log(2X)}
\]
for an absolute constant \(K\).
\end{proposition}

In each dyadic interval \([2^j,2^{j+1})\) of primes up to \(T\), extract disjoint blocks of size \(M_j=(j+2)^5\) until fewer than \(M_j^{120}\) primes remain. Choose each block so that the evaluation vectors of the fifteen monomials of degree at most two in the four entries of \(M_p\) are in linear general position in their span. A polynomial of degree at most two then vanishes throughout the block or has at most fourteen zeros there. Remove the square part of \(n\). Retain a prime of the squarefree remainder if it lies in an extracted block and is the only prime of the remainder in that block. Integers through \(X\) with at most two retained primes contribute \(O(XL(X)/\log(2X))\). Otherwise vary the primes in the three occupied blocks of highest dyadic index, breaking ties by a fixed order of blocks. An orbit meeting \([2,X]\) lies in \([2,T]\), since each of the three replacements costs a factor less than two. The selected blocks and the other factors are unchanged throughout the orbit, so different orbits are disjoint. The grid hypothesis gives a nonzero determinant somewhere on each such orbit. If \(j\) is the least selected index, the fraction of zeros is at most \(42/M_j\). Every integer in these orbits has at most two occupied blocks strictly above \(j\), so their total size at level \(j\) is \(O(T(j+2)^2L(T)/\log(2T))\). The series \(\sum_{j\ge1}(j+2)^2/M_j\) converges.

\begin{proof}
We use Subsections~\ref{ssec:blocks} to~\ref{ssec:few} and Lemmas~\ref{lem:product} and~\ref{lem:orbit} of Section~\ref{sec:counting}. They do not use the finite condition of that section. We apply them with \(s=1\), \(R=2\), the same \(X\) and \(F\), and \(A_1(p)=M_p\). Then \(T=2^{\max(R,3)}\lceil X\rceil=8\lceil X\rceil\), and the matrix at \(n\) is \(M(n)\), with \(M(1)=0\). Here \(D=\binom62=15\) and \(D(D+1)/2=120\), and we take \(m_0=1\), so that \(M_j=(j+2)^5>D\). The blocks, the retained primes and the occupied blocks are those of Subsections~\ref{ssec:blocks} and~\ref{ssec:removed}.

By Lemma~\ref{lem:few} with \(j=0\) and \(b_0=2\), at most \(K\,T\,L(T)/\log(2T)\) integers \(n\le T\) occupy at most two blocks.

Let \(n\in E\) with \(n\le X\) occupy at least three blocks. Order the blocks by their index, and the blocks of equal index by a fixed rule. Let \(\mathcal C_1,\mathcal C_2,\mathcal C_3\) be the three highest blocks occupied by \(n\), let \(j\) be the least of their indices, let \(p_a\) be the prime retained by \(n\) in \(\mathcal C_a\), and put \(c=n/(p_1p_2p_3)\). By Lemma~\ref{lem:orbit}, the orbit of \(n\) at these blocks is the set of the integers \(cq_1q_2q_3\) with \(q_a\in\mathcal C_a\); it lies in \([2,T]\), and its elements occupy the same blocks as \(n\). So they have the same three highest blocks, and two orbits obtained in this way are equal or disjoint. The three blocks are pairwise disjoint and have at least three elements each. Choose \(P_1\subset\mathcal C_1\) and \(P_2\subset\mathcal C_2\) with three elements and \(P_3\subset\mathcal C_3\) with two. The eighteen integers \(cpqu\) with \(p\in P_1\), \(q\in P_2\), \(u\in P_3\) belong to the orbit, and by hypothesis they are not all in \(E\). So the function \(\det(M(c)+M_{q_1}+M_{q_2}+M_{q_3})\) is not identically zero on the orbit.

By Lemma~\ref{lem:product}, at most the proportion \(3(D-1)/M_j=42/M_j\) of the orbit lies in \(E\). Every element of the orbit occupies at most two blocks of index greater than \(j\), because one of its three highest occupied blocks has index \(j\). So the orbits with a given \(j\) are disjoint subsets of the set that Lemma~\ref{lem:few} counts for this \(j\) and \(b_0=2\), which has at most \(K\,T\,(j+2)^2L(T)/\log(2T)\) elements. Hence
\[
 \#\{n\in E:n\le X\}\ \le\ K\,T\,\frac{L(T)}{\log(2T)}\Bigl(4+42\sum_{j\ge1}\frac{(j+2)^2}{(j+2)^5}\Bigr).
\]
The series converges, and \(T\le8(X+1)\). The constants are absolute, because \(s\), \(R\), \(m_0\) and \(b_0\) are fixed numbers.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Fix an algebraic irrational \(\beta\) and \(X\ge3\), and put \(T=8\lceil X\rceil\). Work in \(F=k(\log p,p^\beta:p\le T,\ p\mbox{ prime})\). For \(2\le n\le T\) put \(A_n=d(\log n)\) and \(B_n=d\log(n^\beta)\). By Lemma~\ref{lem:rank}(a), \(n\) is exceptional exactly when \(A_n\wedge B_n=0\). Choose two \(F\)-linear forms on \(\Omega_F\) whose evaluation determinant is nonzero for every independent pair \(A_n,B_n\) in this finite list. Each such pair gives a determinant polynomial that is not identically zero, so their product is nonzero at some choice over the infinite field \(F\). Let \(M_p\) have as its two rows the evaluations of \(A_p\) and \(B_p\) under these forms. Both differentials are additive under multiplication of their arguments, so the resulting \(M(n)\) in Proposition~\ref{prop:count} is singular exactly at the exceptional integers through \(T\). Proposition~\ref{prop:grid}, which uses Proposition~\ref{prop:plane}, supplies the grid hypothesis. Proposition~\ref{prop:count} now gives Theorem~\ref{thm:A} with its absolute constant \(K\).
\end{proof}

Theorem~\ref{thm:A} contains the statement that the exceptional integers of a fixed \(\beta\) have natural density zero. The qualitative deduction uses Proposition~\ref{prop:plane} and two published results on additive functions. We give the argument in full, because the account of earlier work in the introduction rests on it.

\begin{proposition}\label{prop:qual}
Let \(\beta\) be an algebraic irrational number. The integers \(n\ge2\) that are exceptional for \(\beta\) form a set of natural density zero.
\end{proposition}

A real function \(f\) on the positive integers is \emph{additive} if \(f(mn)=f(m)+f(n)\) for coprime \(m\) and \(n\). Following \cite[p.~493]{LebowitzLockard2019}, \(f\) \emph{clusters} at a real number \(c\) if there is \(\varepsilon>0\) such that for every \(\delta>0\) the set of \(n\) with \(|f(n)-c|<\delta\) has upper density greater than \(\varepsilon\), and \(f\) is \emph{nonclustering} if it clusters at no \(c\). Two results are used. An additive function \(f\) is nonclustering exactly when \(\sum_{f(p)\ne0}1/p\) diverges, the sum being over primes \cite[Lemma~1.5, p.~494]{LebowitzLockard2019}. If \(f_1,\ldots,f_h\) are additive and every real linear combination of them with coefficients not all zero is nonclustering, then \(Q(f_1,\ldots,f_h)\) is nonclustering for every nonconstant real polynomial \(Q\) \cite[Theorem~3.4, p.~498]{LebowitzLockard2019}. If a function is nonclustering, then for each real \(c\) the set where it takes the value \(c\) has upper density zero.

\begin{proof}
Put \(F_\infty=k(\log p,p^\beta:p\mbox{ prime})\), a countable subfield of \(\C\), and let \(\mathcal B\) be a transcendence basis of \(F_\infty\) over \(k\). As in the proof of Lemma~\ref{lem:rank}(b), the differentials \(d\theta\), \(\theta\in\mathcal B\), form a basis of \(\Omega_{F_\infty}\). Choose complex numbers \(a_{1,\theta}\) and \(a_{2,\theta}\), \(\theta\in\mathcal B\), that are algebraically independent over \(F_\infty\); this is possible because \(\mathcal B\) is countable and \(\C\) has uncountable transcendence degree over \(F_\infty\). For \(i=1,2\) let \(\varphi_i:\Omega_{F_\infty}\to\C\) be the \(F_\infty\)-linear map with \(\varphi_i(d\theta)=a_{i,\theta}\). For an integer \(n\ge1\) put \(A_n=d(\log n)\) and \(B_n=d\log(n^\beta)\) in \(\Omega_{F_\infty}\), and
\[
 M(n)=\begin{pmatrix}\varphi_1(A_n)&\varphi_2(A_n)\\ \varphi_1(B_n)&\varphi_2(B_n)\end{pmatrix}.
\]
Since \(\log(mn)=\log m+\log n\) and \((mn)^\beta=m^\beta n^\beta\), one has \(M(mn)=M(m)+M(n)\) for all positive integers \(m\) and \(n\).

An integer \(n\ge2\) is exceptional exactly when \(\det M(n)=0\). Indeed, if \(n\) is exceptional then \(A_n\) and \(B_n\) are linearly dependent over \(F_\infty\) by Lemma~\ref{lem:rank}(a), and the two rows of \(M(n)\) are dependent. If \(n\) is not exceptional, write \(A_n=\sum_\theta x_\theta\,d\theta\) and \(B_n=\sum_\theta y_\theta\,d\theta\), with finitely many nonzero coefficients in \(F_\infty\). Then
\[
 \det M(n)=\sum_{\theta,\theta'}x_\theta y_{\theta'}\bigl(a_{1,\theta}a_{2,\theta'}-a_{2,\theta}a_{1,\theta'}\bigr),
\]
and the coefficient of the monomial \(a_{1,\theta}a_{2,\theta'}\) is \(x_\theta y_{\theta'}-x_{\theta'}y_\theta\). These coefficients are not all zero, because \(A_n\) and \(B_n\) are linearly independent. So \(\det M(n)\) is the value of a nonzero polynomial with coefficients in \(F_\infty\) at numbers that are algebraically independent over \(F_\infty\), and it is not zero.

Let \(v(n)\in\mathbb R^8\) consist of the real and imaginary parts of the four entries of \(M(n)\). Then \(v(mn)=v(m)+v(n)\), so \(v(n)=\sum_p\ord_p(n)\,v(p)\), and there are two real quadratic forms \(P_1\) and \(P_2\) on \(\mathbb R^8\) with \(\det M(n)=P_1(v(n))+iP_2(v(n))\).

Consider the pairs \((W,S)\) in which \(W\) is a real subspace of \(\mathbb R^8\), \(S\) is a set of primes with \(\sum_{p\in S}1/p<\infty\), and \(v(p)\in W\) for every prime \(p\notin S\). The pair \((\mathbb R^8,\emptyset)\) is one of them. Fix such a pair with \(\dim W\) as small as possible, and put
\[
 g(n)=\sum_{p\notin S}\ord_p(n)\,v(p)\in W.
\]
Let \(\ell\) be a nonzero linear form on \(W\). The sum of \(1/p\) over the primes \(p\notin S\) with \(\ell(v(p))\ne0\) diverges: otherwise these primes could be added to \(S\), and the pair formed by the kernel of \(\ell\) and the larger set would contradict the choice of \(W\). The function \(\ell\circ g\) is additive, it vanishes at the primes of \(S\), and it takes the value \(\ell(v(p))\) at a prime \(p\notin S\). By the first result quoted above it is nonclustering. In coordinates \(g_1,\ldots,g_h\) of \(g\) with respect to a basis of \(W\), this says that every real linear combination of \(g_1,\ldots,g_h\) with coefficients not all zero is nonclustering.

There are infinitely many primes outside \(S\), because the sum of the reciprocals of all primes diverges. Let \(p\ne q\) be two of them. The numbers \(\log p\) and \(\log q\) are linearly independent over \(\Q\), and \(\log p\), \(\log q\) and \(\log(pq)=\log p+\log q\) have three distinct rational directions. By Proposition~\ref{prop:plane} one of the integers \(p\), \(q\), \(pq\) is not exceptional. Call it \(n_0\). Then \(v(n_0)\in W\) and \(\det M(n_0)\ne0\), so \(P(v(n_0))\ne0\) for \(P=P_1\) or \(P=P_2\). The restriction of \(P\) to \(W\) is therefore a nonzero quadratic form.

For \(c\in\mathbb R^8\) let \(Q_c(w)=P(w+c)\) for \(w\in W\). As a polynomial in the coordinates of \(w\), its part of degree two is the restriction of \(P\) to \(W\), so \(Q_c\) is not constant. By the second result quoted above, \(n\mapsto Q_c(g(n))\) is nonclustering, and the set of \(n\) with \(Q_c(g(n))=0\) has upper density zero.

Let \(\varepsilon>0\). Choose a finite subset \(S_0\) of \(S\) with \(\sum_{p\in S\setminus S_0}1/p<\varepsilon/2\), and then an integer \(N\ge1\) with \(\sum_{p\in S_0}p^{-N-1}<\varepsilon/2\). The integers divisible by a prime of \(S\setminus S_0\), or by \(p^{N+1}\) for some \(p\in S_0\), form a set of upper density less than \(\varepsilon\). For every other integer \(n\), the vector \(v(n)-g(n)=\sum_{p\in S}\ord_p(n)\,v(p)\) is one of the finitely many vectors \(\sum_{p\in S_0}j_p\,v(p)\) with \(j_p\in\{0,\ldots,N\}\). If such an \(n\) is exceptional and \(c=v(n)-g(n)\), then \(Q_c(g(n))=P(v(n))=0\). So the exceptional integers lie in the union of a set of upper density less than \(\varepsilon\) and finitely many sets of upper density zero. Their upper density is less than \(\varepsilon\) for every \(\varepsilon>0\), which is the assertion.
\end{proof}

For fixed \(\beta\) this gives \(o(X)\) exceptional integers up to \(X\). The nonclustering theorem supplies no rate and the argument gives no estimate uniform in \(\beta\). Extending it to higher ranks would require corresponding nonvanishing witnesses, and a fibrewise argument for several bases would have to control the average exceptional proportion as the box grows.

\section{The invariant as a rank}\label{sec:ncrank}

Sections~\ref{sec:ncrank} to~\ref{sec:examples} form Part~II. The right side of \eqref{eq:dC} depends on \(C\) only through the subspace \(M\) of \((k/\Q)^s\), and it is defined for every \(\Q\)-subspace \(M\) of \((k/\Q)^s\) of finite dimension \(t\). We write \(d(M)\) for it, so that \(d(C)=d(M)\) when \(M\) is the span of the classes of the rows of \(C\). For a \(\Q\)-subspace \(S\) of \(M\) we put \(I(S)=\pi_1(S)+\cdots+\pi_s(S)\subset k/\Q\), so that \(e(S)=\dim_\Q I(S)\). Taking \(S=0\) and \(S=M\) in \eqref{eq:dC} gives
\begin{equation}\label{eq:dbounds}
 0\le d(M)\le\min\bigl(t,\,e(M)\bigr).
\end{equation}

Let \(G=I(M)\) and \(g=e(M)=\dim_\Q G\). Fix a basis of \(M\) and a basis of \(G\), and let \(\Pi_\ell\) be the \(g\times t\) matrix with rational entries of the restriction of \(\pi_\ell\) to \(M\) in these bases. For noncommuting variables \(u_1,\ldots,u_s\), the \emph{pencil} of \(M\) is the \(g\times t\) matrix
\[
 \Pi(u)=u_1\Pi_1+\cdots+u_s\Pi_s,
\]
whose entries are linear forms in \(u_1,\ldots,u_s\) with rational coefficients.

Fortin and Reutenauer \cite[pp.~1--4]{FortinReutenauer2004} consider a commutative field, a set \(X\) of noncommuting variables, and \emph{linear matrices}: matrices whose entries are polynomials of degree at most one in the variables, with coefficients in the field. Such a matrix has a rank over the free field, which is a skew field containing the noncommutative polynomials; they call it the noncommutative rank. A linear matrix of size \(n\times p\) is \emph{\(r\)-decomposable} if multiplication on the left and on the right by invertible matrices over the field brings it to the form
\[
 \begin{pmatrix}A&0\\ B&C\end{pmatrix},
\]
where \(B\) is of size \(i\times j\) and \(i+j=r\), so that the zero block is of size \((n-i)\times(p-j)\). Their Theorem~1 \cite[p.~4]{FortinReutenauer2004} reads as follows, where \(k\) is their field (not our \(k\)), \(M\) their matrix and \(k\langle X\rangle\) the algebra of noncommutative polynomials:
\begin{quote}
Let \(M\) be a linear matrix of size \(n\times p\) over \(k\langle X\rangle\) and \(r<\min(n,p)\). Its rank in the free field (equivalently, its inner rank in \(k\langle X\rangle\)) is \(\le r\) if and only if \(M\) is \(r\)-decomposable.
\end{quote}
Here the free field is the universal skew field of fractions of the free associative algebra. The inner rank is the least \(h\) for which the matrix is a product of an \(n\times h\) matrix and an \(h\times p\) matrix over that algebra. We apply the theorem to the field \(\Q\), the variables \(u_1,\ldots,u_s\) and the pencil \(\Pi(u)\).

\begin{proposition}\label{prop:ncrank}
The rank of the pencil \(\Pi(u)\) over the free field on \(u_1,\ldots,u_s\) over \(\Q\) is \(d(M)\).
\end{proposition}

A zero block in the pencil, after rational changes of the two bases, is a subspace \(S\) of \(M\) all of whose coordinate images lie in one subspace of \(G\). For a zero block of size \((g-i)\times(t-j)\), one has \(t-\dim_\Q S=j\) and \(e(S)\le i\). For fixed \(S\), the smallest possible target space is \(I(S)\), of dimension \(e(S)\).

\begin{proof}
Let \(r<\min(g,t)\). We show that \(\Pi(u)\) is \(r\)-decomposable exactly when \(d(M)\le r\). Since \(U\,\Pi(u)\,V=\sum_\ell u_\ell\,U\Pi_\ell V\) for rational matrices \(U\) and \(V\), the pencil is \(r\)-decomposable exactly when there are invertible rational matrices \(U\), \(V\) and integers \(i,j\ge0\) with \(i+j=r\) such that every \(U\Pi_\ell V\) has a zero block in its first \(g-i\) rows and last \(t-j\) columns. In terms of the spaces this says: there are a subspace \(S\) of \(M\) of dimension \(t-j\), spanned by the last \(t-j\) columns of \(V\), and a subspace \(G_0\) of \(G\) of dimension \(i\), on which the first \(g-i\) coordinates after \(U\) vanish, with \(\pi_\ell(S)\subset G_0\) for every \(\ell\).

If such \(S\) and \(G_0\) exist, then \(I(S)\subset G_0\), so \(t-\dim_\Q S+e(S)\le j+i=r\) and \(d(M)\le r\). Conversely, let \(S\le M\) with \(t-\dim_\Q S+e(S)\le r\), and put \(j=t-\dim_\Q S\) and \(i=r-j\). Then \(e(S)\le i<g\), so there is a subspace \(G_0\) of \(G\) of dimension \(i\) that contains \(I(S)\), and \(S\) and \(G_0\) are as required.

By the theorem quoted above, for every \(r<\min(g,t)\) the rank of \(\Pi(u)\) over the free field is at most \(r\) exactly when \(d(M)\le r\). Both numbers are at most \(\min(g,t)\), the first because \(\Pi(u)\) has \(g\) rows and \(t\) columns and the second by \eqref{eq:dbounds}. Hence they are equal: if one of them is smaller than \(\min(g,t)\), the equivalence applied to it and then to the other gives two inequalities, and otherwise both equal \(\min(g,t)\). If \(t=0\) then \(g=0\), the pencil is the empty matrix of rank zero, and \(d(M)=0\).
\end{proof}

\begin{lemma}\label{lem:spec}
Let \(m\ge1\) and let \(U_1,\ldots,U_s\) be \(m\times m\) matrices with rational entries. Then the rational matrix \(\sum_\ell\Pi_\ell\otimes U_\ell\), with \(gm\) rows and \(tm\) columns, has rank at most \(m\,d(M)\). In particular \(\rank(u_1\Pi_1+\cdots+u_s\Pi_s)\le d(M)\) for all rational numbers \(u_1,\ldots,u_s\).
\end{lemma}

\begin{proof}
The matrix is that of the linear map \(\Phi=\sum_\ell\pi_\ell\otimes U_\ell\) from \(M\otimes\Q^m\) to \(G\otimes\Q^m\). For a subspace \(S\) of \(M\), the image of \(S\otimes\Q^m\) lies in \(I(S)\otimes\Q^m\), of dimension \(m\,e(S)\), and \(S\otimes\Q^m\) has codimension \(m(t-\dim_\Q S)\) in \(M\otimes\Q^m\). So the rank of \(\Phi\) is at most \(m\bigl(t-\dim_\Q S+e(S)\bigr)\) for every \(S\).
\end{proof}

The number \(d(M)\) can also be found without the free field. Call \(\dim_\Q S-e(S)\) the \emph{defect} of \(S\), so that \(d(M)\) is \(t\) minus the largest defect. For subspaces \(S,S'\) of \(M\) we have \(I(S+S')=I(S)+I(S')\) and \(I(S\cap S')\subset I(S)\cap I(S')\), hence \(e(S+S')+e(S\cap S')\le e(S)+e(S')\): the defect of \(S+S'\) plus that of \(S\cap S'\) is at least the sum of the defects of \(S\) and \(S'\). So the sum of two subspaces of largest defect has largest defect, and there is a unique largest subspace of largest defect. The same holds for the \(\overline{\Q}\)-subspaces of \(\overline{\Q}^{\,t}\) and the matrices \(\Pi_\ell\). There the largest subspace of largest defect is mapped to itself by every automorphism of \(\overline{\Q}\), because the \(\Pi_\ell\) are rational; its reduced row echelon basis is then fixed by every automorphism, hence rational. (The fixed field of the automorphisms of \(\overline{\Q}\) is \(\Q\) \cite[Chapter~VI, Theorem~1.2, p.~262]{LangAlgebra}, and a rational subspace has the same defect over \(\overline{\Q}\), because ranks of rational matrices do not change when the field is extended.) The largest defect is therefore the same over \(\overline{\Q}\) as over \(\Q\). Over \(\overline{\Q}\) the existence of a subspace of given dimension whose images span at most a given dimension is the solvability of a system of polynomial equations: on at least one of the finitely many Grassmannian charts there must be a point at which all the minors of the appropriate size vanish. For the matrices in the first six examples of Section~\ref{sec:examples} we give the value of \(d(C)\) by short direct arguments.

\section{A rectangle from a differential relation}\label{sec:generic}

In this section \(s\ge1\), \(M\) is a \(\Q\)-subspace of \((k/\Q)^s\) of finite dimension \(t\) with \(d=d(M)\ge1\), the vectors \(\gamma_j=(\gamma_{j1},\ldots,\gamma_{js})\in k^s\), \(1\le j\le t\), have classes modulo \(\Q^s\) that form a basis of \(M\), and \(c=(c_1,\ldots,c_s)\in k^s\) is not zero. Let \(b\) be an integer with
\begin{equation}\label{eq:cutoff}
 b\ \ge\ \max_{\rho_0\in\{0,\ldots,d-1\}}\bigl\{s(t-\rho_0)\rho_0+(d-\rho_0)(d-\rho_0+1)\bigr\},
\end{equation}
and let \(x_1,\ldots,x_b\) be \(\Q\)-linearly independent logarithms of positive rational numbers. Put
\[
 U_{j\ell i}=\exp(\gamma_{j\ell}\,x_i)\quad(1\le j\le t,\ 1\le\ell\le s,\ 1\le i\le b),\qquad F=k\bigl(x_i,\,U_{j\ell i}\bigr),
\]
and let \(\tau=(\tau_{\ell i})\), \(1\le\ell\le s\), \(1\le i\le b\), be \(sb\) indeterminates, algebraically independent over \(F\). For fields \(K\subset E\) of characteristic zero we write \(\Omega_{E/K}\) for the \(E\)-vector space of K\"ahler differentials of \(E\) over \(K\), so that \(\Omega_F=\Omega_{F/k}\), and we use \(d\), \(d\log\), the exterior derivative and closed forms as in Section~\ref{sec:plane}. In \(F(\tau)\) and in \(\Omega_{F(\tau)/k(\tau)}\) put
\[
 z_\tau=\sum_{\ell,i}c_\ell\,\tau_{\ell i}\,x_i,\qquad\omega_j=\sum_{\ell,i}\tau_{\ell i}\,d\log U_{j\ell i}\quad(1\le j\le t).
\]
The forms \(\omega_j\) are closed, because \(d\tau_{\ell i}=0\) in \(\Omega_{F(\tau)/k(\tau)}\).

\begin{proposition}\label{prop:rank}
The \(F(\tau)\)-span of \(dz_\tau,\omega_1,\ldots,\omega_t\) in \(\Omega_{F(\tau)/k(\tau)}\) has dimension at least \(1+d\).
\end{proposition}

Substitute rational numbers \(v_{\ell i}\) for the coefficients \(\tau_{\ell i}\), and put \(w_\ell=\sum_i v_{\ell i}x_i\) and \(V_j=\exp(\sum_\ell\gamma_{j\ell}w_\ell)\). Then \(dz_\tau\) specializes to \(d(\sum_\ell c_\ell w_\ell)\). Choose a positive integer \(N\) with \(Nv_{\ell i}\in\Z\) for every \(\ell,i\). The identity \(V_j^N=\prod_{\ell,i}U_{j\ell i}^{Nv_{\ell i}}\in F\) shows that \(V_j\) is algebraic over \(F\). Applying \(d\log\) and dividing by \(N\) identifies the specialized \(\omega_j\) with \(d\log V_j\) in \(\Omega_{F(V_1,\ldots,V_t)/k}\). Proposition~\ref{prop:rank} concerns the indeterminate coefficients. The exponential enters its argument through the homomorphism law and the transcendence bounds of Section~\ref{sec:inputs}.

The proof is by contradiction. If the dimension were at most \(d\), the \(t\) closed forms \(\omega_j\) would satisfy many linear relations modulo \(dz_\tau\). Lemma~\ref{lem:descent} enlarges the base to a field \(H\). Each transcendence degree added lowers the dimension of the span by one, and the resulting relation space has a basis with coefficients in \(H\). Lemma~\ref{lem:detection} turns relations with such coefficients between logarithmic differentials into linear conditions with integer coefficients on exponent vectors. From these conditions we extract \(q\) algebraic numbers \(\delta_m\) and at least \(q(q+1)\) logarithms \(y_i\) such that all the \(e^{\delta_my_i}\) are algebraic over \(H\), and \(q\) is so large that Proposition~\ref{prop:rectangle} is contradicted.

\begin{lemma}\label{lem:relative}
Let \(K\subset E\) be fields of characteristic zero.
\begin{enumerate}
\item[(a)] For \(f_1,\ldots,f_m\in E\), the dimension of the \(E\)-span of \(df_1,\ldots,df_m\) in \(\Omega_{E/K}\) is \(\trdeg_KK(f_1,\ldots,f_m)\). In particular \(df=0\) exactly when \(f\) is algebraic over \(K\).
\item[(b)] If \(E'\) is a field containing \(E\), the natural map \(\Omega_{E/K}\otimes_EE'\to\Omega_{E'/K}\) is injective, and it is bijective when \(E'\) is algebraic over \(E\).
\item[(c)] If \(K'\) is a field with \(K\subset K'\subset E\), the natural map \(\Omega_{E/K}\to\Omega_{E/K'}\) is surjective, and its kernel is the \(E\)-span of the \(dh\) with \(h\in K'\). It is bijective when \(K'\) is algebraic over \(K\).
\item[(d)] If \(\tau\) is a family of indeterminates, algebraically independent over \(E\), the natural map \(\Omega_{E/K}\otimes_EE(\tau)\to\Omega_{E(\tau)/K(\tau)}\) is bijective.
\end{enumerate}
In (b), (c) and (d), the natural maps on forms coming from \(\Omega_{E/K}\) commute with exterior differentiation. In particular, the image of a closed form from \(\Omega_{E/K}\) is closed.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:rank} uses only that the characteristic is zero. With \(K\) in place of \(k\), \(E\) in place of \(F\) (the purely transcendental field of that proof then being generated over \(K\) by a transcendence basis of \(E\)), and ``algebraic over \(K\)'' in place of ``in \(k\)'', it gives (a) and the injectivity in (b). As in that proof, if \((g_i)\) is a transcendence basis of \(E\) over \(K\), then the \(dg_i\) form a basis of \(\Omega_{E/K}\). If \(E'\) is algebraic over \(E\), then \((g_i)\) is also a transcendence basis of \(E'\) over \(K\), which gives the bijectivity in (b) \cite[Theorem~25.3, p.~195]{MatsumuraCRT}. The surjection and kernel in (c) are the first fundamental exact sequence for \(K\subset K'\subset E\) \cite[Theorem~25.1, p.~193]{MatsumuraCRT}. Directly, the map is surjective because \(\Omega_{E/K'}\) is spanned by the \(df\) with \(f\in E\). Choose a transcendence basis \((h_i)\) of \(K'\) over \(K\) and a transcendence basis \((g_j)\) of \(E\) over \(K'\). Together they form a transcendence basis of \(E\) over \(K\). So the \(dh_i\) and the \(dg_j\) form a basis of \(\Omega_{E/K}\), the \(dh_i\) map to zero, and the \(dg_j\) map to a basis of \(\Omega_{E/K'}\). The kernel is therefore the span of the \(dh_i\), which by (a) contains \(dh\) for every \(h\in K'\). For (d), a transcendence basis \((g_i)\) of \(E\) over \(K\) is a transcendence basis of \(E(\tau)\) over \(K(\tau)\), because \(\tau\) is algebraically independent over \(E\); so the \(dg_i\) form a basis of both spaces. For \(f,g\in E\), the exterior derivative of the image of \(f\,dg\) is the image of \(df\wedge dg\). Every form in \(\Omega_{E/K}\) is a finite sum of forms of this kind.
\end{proof}

\begin{lemma}\label{lem:coefficients}
Let \(K\) be a subfield of \(F\). If \(\sum_{\ell,i}c_\ell\,\tau_{\ell i}\,dx_i=0\) in \(\Omega_{F/K}\otimes_FF(\tau)\), then \(dx_i=0\) in \(\Omega_{F/K}\) for every \(i\).
\end{lemma}

\begin{proof}
Put \(a_i=\sum_\ell c_\ell\tau_{\ell i}\in F(\tau)\). Each \(a_i\) is a nonzero linear form in the indeterminates \(\tau_{1i},\ldots,\tau_{si}\), because \(c\ne0\), and different \(i\) involve disjoint sets of indeterminates. So \(a_1,\ldots,a_b\) are linearly independent over \(F\). Write \(dx_i=\sum_mf_{im}\epsilon_m\) in a basis \((\epsilon_m)\) of \(\Omega_{F/K}\), with \(f_{im}\in F\). The hypothesis says that \(\sum_ia_if_{im}=0\) for every \(m\), hence \(f_{im}=0\) for all \(i\) and \(m\).
\end{proof}

\begin{lemma}[Descent of coefficients]\label{lem:descent}
Let \(K\subset E\) be fields of characteristic zero, and let \(\omega_1,\ldots,\omega_t\in\Omega_{E/K}\) be closed forms whose \(E\)-span has dimension \(u\). Then there are an integer \(\kappa\) with \(0\le\kappa\le u\) and a field \(H\) with \(K\subset H\subset E\) and \(\trdeg_KH=\kappa\) such that
\begin{enumerate}
\item[(i)] the images of \(\omega_1,\ldots,\omega_t\) in \(\Omega_{E/H}\) span a space of dimension \(u-\kappa\);
\item[(ii)] there are \(t-u+\kappa\) linearly independent vectors \((a_1,\ldots,a_t)\in H^t\) with \(\sum_ja_j\omega_j=0\) in \(\Omega_{E/H}\).
\end{enumerate}
\end{lemma}

Write the forms in terms of a maximal independent sublist. Because the forms are closed, the differentials of the coefficients lie in the span of the forms. Adjoining the coefficients to the base field therefore lowers the dimension of the span by exactly the transcendence degree that is added, and the process stops when the coefficients are algebraic over the base.

\begin{proof}
Let \(K'\) be a field with \(K\subset K'\subset E\), and let \(u'\) be the dimension of the span of the images of the \(\omega_j\) in \(\Omega_{E/K'}\). Choose \(u'\) of the \(\omega_j\) whose images \(\xi_1,\ldots,\xi_{u'}\) are linearly independent, and write the image of each \(\omega_j\) as \(\sum_if_{ji}\xi_i\) with \(f_{ji}\in E\). All these images are closed, so the exterior derivative gives \(\sum_idf_{ji}\wedge\xi_i=0\) for every \(j\). Complete \(\xi_1,\ldots,\xi_{u'}\) to a basis of \(\Omega_{E/K'}\) by forms \(\eta_m\). The products \(\eta_m\wedge\xi_i\) are linearly independent in \(\Lambda^2\Omega_{E/K'}\), and independent of the products \(\xi_{i'}\wedge\xi_i\). In \(\sum_idf_{ji}\wedge\xi_i\) the coefficient of \(\eta_m\wedge\xi_i\) is the coefficient of \(\eta_m\) in \(df_{ji}\). So every \(df_{ji}\) lies in the span of \(\xi_1,\ldots,\xi_{u'}\).

Let \(K''=K'(f_{ji}:j,i)\), and let \(\kappa'\) be the dimension of the span of the \(df_{ji}\) in \(\Omega_{E/K'}\). By Lemma~\ref{lem:relative}(a), \(\kappa'=\trdeg_{K'}K''\). Every element of \(K''\) is a rational function of the \(f_{ji}\) over \(K'\), so by Lemma~\ref{lem:relative}(c) the space \(\Omega_{E/K''}\) is the quotient of \(\Omega_{E/K'}\) by the span of the \(df_{ji}\). This span lies in the span of the \(\xi_i\), which is the span of the images of the \(\omega_j\). So the images of the \(\omega_j\) in \(\Omega_{E/K''}\) span a space of dimension \(u'-\kappa'\).

Start with \(K'=K\) and \(u'=u\). As long as \(\kappa'>0\), replace \(K'\) by \(K''\); the dimension \(u'\) drops by \(\kappa'\) each time, so this happens at most \(u\) times. When \(\kappa'=0\), put \(H=K''\). Then \(H\) is algebraic over \(K'\), so \(\Omega_{E/H}=\Omega_{E/K'}\) by Lemma~\ref{lem:relative}(c). Let \(\kappa\) be the sum of the numbers \(\kappa'\) met on the way. Then \(\trdeg_KH=\kappa\) and \(u'=u-\kappa\), which is (i). For each of the \(t-u'\) indices \(j\) outside the chosen sublist, the relation \(\omega_j-\sum_if_{ji}\xi_i=0\) holds in \(\Omega_{E/H}\) and has coefficients in \(H\). These \(t-u'\) relations are linearly independent, which is (ii).
\end{proof}

\begin{lemma}[Integral detection]\label{lem:detection}
Let \(\mathcal L\) be an algebraically closed field of characteristic zero, let \(\mathcal J\) be a finitely generated field extension of \(\mathcal L\), and let \(u_1,\ldots,u_A\) be nonzero elements of \(\mathcal J\). There are finitely many vectors \(m_\nu=(m_{\nu1},\ldots,m_{\nu A})\in\Z^A\) such that
\begin{enumerate}
\item[(i)] if \(\lambda_1,\ldots,\lambda_A\in\mathcal L\) and \(\sum_\alpha\lambda_\alpha\,d\log u_\alpha=0\) in \(\Omega_{\mathcal J/\mathcal L}\), then \(\sum_\alpha m_{\nu\alpha}\lambda_\alpha=0\) for every \(\nu\);
\item[(ii)] for \(e=(e_1,\ldots,e_A)\in\Z^A\), the product \(\prod_\alpha u_\alpha^{e_\alpha}\) lies in \(\mathcal L\) exactly when \(\sum_\alpha m_{\nu\alpha}e_\alpha=0\) for every \(\nu\).
\end{enumerate}
\end{lemma}

For a product \(\theta\) of powers of the \(u_\alpha\) that is not in \(\mathcal L\), choose \(\eta\) so that \((\theta,\eta)\) is a transcendence basis of \(\mathcal J/\mathcal L\). Let \(m_\alpha\) be the order at \(\theta=0\) of the norm of \(u_\alpha\) to \(\mathcal L(\eta)(\theta)\). These integers form a vector that pairs to a positive number with the exponent vector of \(\theta\) and to zero with the exponent vector of every product that lies in \(\mathcal L\). A relation with coefficients in \(\mathcal L\) between the \(d\log u_\alpha\) gives a relation between the logarithmic derivatives of the norms, and the residue at \(\theta=0\) of the logarithmic derivative of a function is its order.

\begin{proof}
Let \(e\in\Z^A\) be such that \(\theta=\prod_\alpha u_\alpha^{e_\alpha}\) is not in \(\mathcal L\). Then \(\theta\) is transcendental over \(\mathcal L\), because \(\mathcal L\) is algebraically closed. Choose \(\eta=(\eta_1,\ldots,\eta_{n-1})\) in \(\mathcal J\) such that \(\theta,\eta_1,\ldots,\eta_{n-1}\) is a transcendence basis of \(\mathcal J\) over \(\mathcal L\), and put \(K_0=\mathcal L(\eta)(\theta)\), the field of rational functions in \(\theta\) over \(\mathcal L(\eta)\). The extension \(\mathcal J/K_0\) is finite; let \(D_\theta\) be its degree and \(N\colon\mathcal J^\times\to K_0^\times\) its norm. For a nonzero \(f\in K_0\) let \(\ord_\theta f\in\Z\) be the order of \(f\) at \(\theta=0\). Define the vector \(m^\theta\in\Z^A\) by \(m^\theta_\alpha=\ord_\theta N(u_\alpha)\).

Since \(N\) is multiplicative and \(N(\theta)=\theta^{D_\theta}\), we have \(\sum_\alpha m^\theta_\alpha e_\alpha=\ord_\theta N(\theta)=D_\theta>0\). If \(e'\in\Z^A\) and \(\prod_\alpha u_\alpha^{e'_\alpha}=c\) lies in \(\mathcal L\), then \(\sum_\alpha m^\theta_\alpha e'_\alpha=\ord_\theta(c^{D_\theta})=0\).

Let \(\lambda_\alpha\in\mathcal L\) with \(\sum_\alpha\lambda_\alpha\,d\log u_\alpha=0\) in \(\Omega_{\mathcal J/\mathcal L}\). The derivation \(\partial=\partial/\partial\theta\) of \(K_0\) over \(\mathcal L(\eta)\) extends uniquely to a derivation of the finite extension \(\mathcal J\), which vanishes on \(\mathcal L\). By the universal property of \(\Omega_{\mathcal J/\mathcal L}\) there is a \(\mathcal J\)-linear form on this space that sends \(df\) to \(\partial f\) for every \(f\in\mathcal J\). Applied to the relation it gives \(\sum_\alpha\lambda_\alpha\,\partial u_\alpha/u_\alpha=0\). Take the trace from \(\mathcal J\) to \(K_0\). The \(\lambda_\alpha\) lie in \(K_0\), and the trace of \(\partial u/u\) is \(\partial(Nu)/Nu\), by the argument in the proof of Proposition~\ref{prop:plane}: the derivation commutes with the embeddings of \(\mathcal J\) over \(K_0\), and the norm and the trace are the product and the sum of the images under the \(D_\theta\) embeddings of \(\mathcal J\) over \(K_0\) \cite[Chapter~VI, \S5, p.~285]{LangAlgebra}. So
\[
 \sum_\alpha\lambda_\alpha\,\frac{\partial\,N(u_\alpha)}{N(u_\alpha)}=0\quad\mbox{in }\mathcal L(\eta)(\theta).
\]
For a nonzero \(f\in K_0\) write \(f=\theta^af_0\) with \(a=\ord_\theta f\) and \(f_0\) regular and nonzero at \(\theta=0\). Then \(\partial f/f=a/\theta+\partial f_0/f_0\), and the second term is regular at \(\theta=0\). So the coefficient of \(\theta^{-1}\) in the expansion of \(\partial f/f\) at \(\theta=0\) is \(\ord_\theta f\). Taking this coefficient, which is linear over \(\mathcal L(\eta)\), in the displayed relation gives \(\sum_\alpha\lambda_\alpha m^\theta_\alpha=0\).

The vectors \(m^\theta\), for all \(\theta\) and all choices of \(\eta\), span a subspace of \(\Q^A\). Let the \(m_\nu\) be finitely many of them that span this subspace. This single finite list serves for every \(\mathcal L\)-linear relation in (i) and every integer exponent vector \(e\in\Z^A\) in (ii). Each \(m_\nu\) satisfies (i). If \(\prod_\alpha u_\alpha^{e_\alpha}\) lies in \(\mathcal L\), every \(m^\theta\) is orthogonal to \(e\). If \(\theta=\prod_\alpha u_\alpha^{e_\alpha}\) does not lie in \(\mathcal L\), then \(m^\theta\) is not orthogonal to \(e\); as \(m^\theta\) is a rational combination of the \(m_\nu\), some \(m_\nu\) is not orthogonal to \(e\). This is (ii).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:rank}]
Suppose that the span of \(dz_\tau,\omega_1,\ldots,\omega_t\) has dimension at most \(d\). By Lemma~\ref{lem:relative}(d), \(\Omega_{F(\tau)/k(\tau)}=\Omega_F\otimes_FF(\tau)\), and there \(dz_\tau=\sum_{\ell,i}c_\ell\tau_{\ell i}\,dx_i\). The logarithm \(x_1\) is not zero, so it is transcendental (Theorem~\ref{thm:HL}) and \(dx_1\ne0\) in \(\Omega_F\). By Lemma~\ref{lem:coefficients} with \(K=k\), \(dz_\tau\ne0\). Put \(H_0=k(\tau)(z_\tau)\subset F(\tau)\). Then \(\trdeg_{k(\tau)}H_0=1\), and by Lemma~\ref{lem:relative}(c) the space \(\Omega_{F(\tau)/H_0}\) is the quotient of \(\Omega_{F(\tau)/k(\tau)}\) by the line spanned by \(dz_\tau\). So the images of the closed forms \(\omega_j\) in \(\Omega_{F(\tau)/H_0}\) span a space of dimension \(u\le d-1\).

Apply Lemma~\ref{lem:descent} to \(H_0\subset F(\tau)\) and these images. It gives a field \(H\) with \(H_0\subset H\subset F(\tau)\), the integer \(\kappa=\trdeg_{H_0}H\), and \(t-\rho\) linearly independent vectors \(a\in H^t\) with \(\sum_ja_j\omega_j=0\) in \(\Omega_{F(\tau)/H}\), where
\[
 \rho=u-\kappa\le d-1-\kappa.
\]
Let \(\overline H\) be the algebraic closure of \(H\) in an algebraic closure of \(F(\tau)\), and let \(\mathcal J\) be the field generated by \(F(\tau)\) and \(\overline H\). Since \(k(\tau)\subset H_0\subset\overline H\), adjoining the finite list \(x_i,U_{j\ell i}\) to \(\overline H\) gives \(\mathcal J\). Then \(\mathcal J\) is finitely generated over \(\overline H\), and \(\trdeg_{k(\tau)}\overline H=1+\kappa\). Since \(\mathcal J\) is algebraic over \(F(\tau)\) and \(\overline H\) is algebraic over \(H\), Lemma~\ref{lem:relative}(b) and~(c) give \(\Omega_{\mathcal J/\overline H}=\Omega_{F(\tau)/H}\otimes_{F(\tau)}\mathcal J\). So the relations \(\sum_ja_j\omega_j=0\) hold in \(\Omega_{\mathcal J/\overline H}\).

Apply Lemma~\ref{lem:detection} to \(\mathcal L=\overline H\), the field \(\mathcal J\) and the \(tsb\) elements \(U_{j\ell i}\). Write each of the vectors it gives as an integer matrix \(N_\nu\) with \(t\) rows, indexed by \(j\), and \(sb\) columns, indexed by the pairs \((\ell,i)\). For each of the vectors \(a\) above,
\[
 \sum_ja_j\omega_j=\sum_{j,\ell,i}a_j\tau_{\ell i}\,d\log U_{j\ell i}=0\quad\mbox{in }\Omega_{\mathcal J/\overline H},
\]
and the coefficients \(a_j\tau_{\ell i}\) lie in \(\overline H\). By (i) of the lemma, \(\sum_{j,\ell,i}(N_\nu)_{j,(\ell,i)}\,a_j\tau_{\ell i}=0\) for every \(\nu\); that is, the row \(a\) is orthogonal to the column \(N_\nu\tau\in\overline H^{\,t}\). Let \(\Phi(\tau)\) be the matrix with \(t\) rows whose columns are the \(N_\nu\tau\). It is annihilated on the left by \(t-\rho\) independent rows, so its rank is at most \(\rho\). The entries of \(\Phi(\tau)\) are linear forms in the \(\tau_{\ell i}\) with integer coefficients, and the \(\tau_{\ell i}\) are algebraically independent over \(\Q\). Let \(v=(v_{\ell i})\) be \(sb\) further indeterminates and let \(\rho_0\) be the rank of \(\Phi(v)\) over \(\Q(v)\). A minor of \(\Phi(v)\) is a polynomial with integer coefficients, and it is zero exactly when its value at \(\tau\) is zero. Hence
\[
 \rho_0\le\rho\le d-1-\kappa.
\]
This is where it matters that the vectors of Lemma~\ref{lem:detection} have integer entries, although they were constructed over \(\overline H\).

Choose \(v^0\in\Q^{sb}\) at which some minor of \(\Phi(v)\) of size \(\rho_0\) is not zero, and put \(h=t-\rho_0\). There are rows \(g_1(v),\ldots,g_h(v)\in\Q(v)^t\) with \(g_j(v)\Phi(v)=0\) that are defined at \(v^0\) and whose values \(g_j(v^0)\) are linearly independent.

Indeed, let the minor use the rows in a set \(I_0\). Over \(\Q(v)\) every row of \(\Phi(v)\) with index \(j\notin I_0\) is a combination of the rows in \(I_0\), with coefficients given by Cramer's rule, whose denominator is the minor. If the coefficients of that combination are \(a_{ji}(v)\), \(i\in I_0\), then the row \(g_j(v)=e_j^{\mathrm T}-\sum_{i\in I_0}a_{ji}(v)e_i^{\mathrm T}\), where the \(e_i^{\mathrm T}\) are unit rows of length \(t\), is a row in the left kernel that is defined at \(v^0\). The \(h\) rows obtained have the unit pattern in the coordinates outside \(I_0\), so their values at \(v^0\) are independent. If \(\rho_0=0\) these are the unit rows. Multiplying each \(g_j\) by a positive integer, we may assume that \(g_j(v^0)\in\Z^t\).

Let \(e_{\ell i}\) be the unit column vector with index \((\ell,i)\). Differentiating \(g_j(v)N_\nu v=0\) with respect to \(v_{\ell i}\) and putting \(v=v^0\) gives, for all \(j\), \(\nu\), \(\ell\) and \(i\),
\begin{equation}\label{eq:frozen}
 g_j(v^0)\,N_\nu\,e_{\ell i}=-\,\frac{\partial g_j}{\partial v_{\ell i}}(v^0)\,N_\nu\,v^0.
\end{equation}

Fix \(j\le h\) and \(\ell\le s\), and for each \(\nu\) let \(r^{j\ell}_\nu\in\Q^b\) be the row whose \(i\)th entry is the left side of \eqref{eq:frozen}. By \eqref{eq:frozen}, \(r^{j\ell}_\nu\) is the image of the column \(N_\nu v^0\) under one linear map \(\Q^t\to\Q^b\), which does not depend on \(\nu\). The columns \(N_\nu v^0\) are the columns of \(\Phi(v^0)\) and span a space of dimension \(\rho_0\). So for fixed \(j\) and \(\ell\) the rows \(r^{j\ell}_\nu\) span a space of dimension at most \(\rho_0\), and all the rows \(r^{j\ell}_\nu\) together span a space of dimension at most \(sh\rho_0\). Let
\[
 \mathcal W=\bigl\{y\in\Q^b:\ r^{j\ell}_\nu\cdot y=0\ \mbox{for all }j\le h,\ \ell\le s\mbox{ and all }\nu\bigr\},\qquad n=\dim_\Q\mathcal W\ge b-s(t-\rho_0)\rho_0.
\]
The same space \(\mathcal W\) is used for all the coordinates \(\ell\); the term \(s(t-\rho_0)\rho_0\) in \eqref{eq:cutoff} pays for this.

Let \(\sigma_j=\sum_{j'}g_j(v^0)_{j'}\gamma_{j'}\in k^s\) for \(1\le j\le h\). Their classes span a subspace \(S\) of \(M\) of dimension \(h\), because the \(g_j(v^0)\) are independent and the classes of the \(\gamma_{j'}\) form a basis of \(M\). By the definition \eqref{eq:dC} of \(d=d(M)\), \(t-h+e(S)\ge d\), that is
\[
 e(S)\ge q,\qquad\mbox{where}\quad q=d-\rho_0\ge1+\kappa.
\]

The space \(I(S)\) is spanned by the classes modulo \(\Q\) of the coordinates \(\sigma_{j\ell}\). Choose \(q\) pairs \((j_m,\ell_m)\), \(1\le m\le q\), such that the classes of \(\delta_m=\sigma_{j_m\ell_m}\) are linearly independent; then \(1,\delta_1,\ldots,\delta_q\) are linearly independent over \(\Q\). Choose a basis \(y^{(1)},\ldots,y^{(n)}\) of \(\mathcal W\) in \(\Z^b\) and put \(y_i=\sum_{i'}y^{(i)}_{i'}x_{i'}\). The \(y_i\) are \(\Q\)-linearly independent logarithms of positive rational numbers. For all \(m\) and \(i\),
\[
 e^{\delta_my_i}=\prod_{j',i'}U_{j'\ell_mi'}^{\,g_{j_m}(v^0)_{j'}\,y^{(i)}_{i'}},
\]
a product of integer powers of the \(U_{j\ell i}\). The vector \(N_\nu\) pairs with its exponent vector to
\[
 \sum_{i'}\bigl(g_{j_m}(v^0)\,N_\nu\,e_{\ell_mi'}\bigr)\,y^{(i)}_{i'}=r^{j_m\ell_m}_\nu\cdot y^{(i)}=0,
\]
because \(y^{(i)}\in\mathcal W\). By (ii) of Lemma~\ref{lem:detection}, \(e^{\delta_my_i}\) lies in \(\overline H\); it also lies in \(F\). Since \(0\le\rho_0<d\), the choice \eqref{eq:cutoff} of \(b\) gives \(n\ge(d-\rho_0)(d-\rho_0+1)=q(q+1)\).

Let \(P=k(e^{\delta_my_i}:m\le q,\ i\le n)\subset F\cap\overline H\). Proposition~\ref{prop:rectangle} gives \(\trdeg_kP\ge q\). The \(\tau_{\ell i}\) are algebraically independent over \(F\), so \(\trdeg_{k(\tau)}P(\tau)=\trdeg_kP\), and \(P(\tau)\subset\overline H\). Hence
\[
 q\ \le\ \trdeg_kP=\trdeg_{k(\tau)}P(\tau)\ \le\ \trdeg_{k(\tau)}\overline H=1+\kappa\ \le\ q.
\]
Equality throughout gives \(q=1+\kappa\), with the first bound of Proposition~\ref{prop:rectangle} applied here to \(P\) and the second applied below to \(P(y_1,\ldots,y_n)\).

So \(\trdeg_kP=q\), and \(\overline H\) is algebraic over \(P(\tau)\). In particular \(z_\tau\in H_0\) is algebraic over \(P(\tau)\), so \(dz_\tau=0\) in \(\Omega_{F(\tau)/P(\tau)}\), which is \(\Omega_{F/P}\otimes_FF(\tau)\) by Lemma~\ref{lem:relative}(d). There \(dz_\tau=\sum_{\ell,i}c_\ell\tau_{\ell i}\,dx_i\), because the \(c_\ell\) lie in \(k\subset P\). By Lemma~\ref{lem:coefficients} with \(K=P\), every \(dx_i\) is zero in \(\Omega_{F/P}\), so every \(x_i\), and hence every \(y_i\), is algebraic over \(P\). Then \(\trdeg_kP(y_1,\ldots,y_n)=q\), whereas Proposition~\ref{prop:rectangle} gives at least \(q+1\). This contradiction proves the proposition.
\end{proof}

The hard part of the proof is the passage from relations whose coefficients lie in the unknown field \(\overline H\) to the rational space \(\mathcal W\) and the rational combinations \(\sigma_j\): this is what produces actual powers \(e^{\delta_my_i}\) to which Proposition~\ref{prop:rectangle} applies. Its first bound is used to compare \(q\) with the transcendence degree of \(\overline H\), and its second to reach the contradiction. The cutoff in \eqref{eq:cutoff} depends only on \(s,t,d\) and works for every list of \(b\) independent logarithms of positive rational numbers.

\section{Counting tuples at which an additive matrix function is singular}\label{sec:counting}

In this section we count the zeros of a determinant at tuples of integers. The letter \(K\) denotes positive constants, not the same at each occurrence, that depend only on the parameters named with them. The exponent of \(L(X)\) in the result depends only on the size \(R\) of the matrices.

\subsection{The statement}\label{ssec:statement}
Let \(s\ge1\) and \(R\ge2\) be integers, let \(X\ge3\) be real, and put
\[
 T=2^{\max(R,3)}\lceil X\rceil.
\]
Let \(F\) be a field of characteristic zero, and for each prime \(p\le T\) and each \(\ell\) with \(1\le\ell\le s\) let \(A_\ell(p)\in\Mat_R(F)\). For a positive rational number \(x\) all of whose prime factors are at most \(T\) put \(A_\ell(x)=\sum_p\ord_p(x)A_\ell(p)\), so that \(A_\ell(xy)=A_\ell(x)+A_\ell(y)\). The \emph{matrix at a tuple} \(\tn=(n_1,\ldots,n_s)\) of positive integers \(n_\ell\le T\) is
\[
 A(\tn)=A_1(n_1)+\cdots+A_s(n_s),
\]
and the tuple is \emph{singular} if \(\det A(\tn)=0\). For an integer \(b\ge1\) we consider the following condition.

\begin{quote}
\emph{Finite condition.} For any \(b+1\) distinct primes \(p_0,\ldots,p_b\le T\), the subspace
\[
 \sum_{\ell=1}^s\Span_F\bigl\{A_\ell(p_i)-A_\ell(p_0):1\le i\le b\bigr\}
\]
of \(\Mat_R(F)\) contains an invertible matrix.
\end{quote}

The \(s\) spaces in the sum may differ from one another, but the primes are the same for all \(\ell\). Nothing is required of the common prime factors of the integers \(n_1,\ldots,n_s\) of a tuple. The \(\ell\)th space is the span of all \(A_\ell(p)-A_\ell(p')\) with \(p,p'\) among \(p_0,\ldots,p_b\), so the condition does not depend on which of the primes is called \(p_0\).

\begin{lemma}[Counting lemma]\label{lem:counting}
Let \(s\ge1\), \(R\ge2\) and \(b\ge1\) be integers and put \(B=(R-1)R^2\). There is a constant \(K=K(s,R,b)\) such that, for all \(X\), \(F\) and \(A_\ell(p)\) as above that satisfy the finite condition, the number of singular tuples \(\tn\) with \(1\le n_\ell\le X\) for all \(\ell\) is at most
\[
 K\,X^s\,\frac{L(X)^B}{\log(2X)}.
\]
If \(s=1\), the factor \(L(X)^B\) may be replaced by \(L(X)^{B-1}\).
\end{lemma}

The constant does not depend on \(X\), on the field or on the matrices. The exponents \(B\) and \(B-1\) are upper bounds given by the proof. For \(s=1\) and \(R=2\) the lemma gives \(L(X)^3\), and Proposition~\ref{prop:count} gives \(L(X)\) under its hypothesis on grids.

For a fixed real additive vector of one integer, the linear hypothesis of Lebowitz-Lockard's theorem is equivalent to \(\sum_{p:\,g(p)\ne0}1/p=\infty\) for each nontrivial real linear combination \(g\) of its entries \cite[Lemma~1.5, p.~494]{LebowitzLockard2019}. Elliott records a stronger scalar criterion uniform in the centre \cite[Theorem~7.3, p.~265]{Elliott1979}. Lebowitz-Lockard \cite[pp.~499--502]{LebowitzLockard2019} fixes the rough part of the integer, compares polynomial translates and uses Hal\'asz's estimate for a single level of an additive function \cite[p.~143]{Halasz1975}. Conditioning on the other integer coordinates in a box would require uniformity over the polynomials on the resulting fibres. Our finite condition asks for an invertible matrix in a span of prime differences. The field and the prime matrices may vary with \(X\). We bound exact determinant zeros by varying primes within finite blocks and counting the prime divisibility exclusions.

Subsection~\ref{ssec:passage} constructs the matrices to which the lemma is applied in the proof of Theorem~\ref{thm:C}. Subsections~\ref{ssec:blocks} to~\ref{ssec:few} divide the primes into blocks, factor the integers accordingly and count the integers with few retained primes; they use neither the finite condition nor the integer \(b\), and Section~\ref{sec:count} uses them as well. Subsections~\ref{ssec:encoding} to~\ref{ssec:orbits} prove the lemma. Subsection~\ref{ssec:inputs} treats the independence of the inputs, and Subsection~\ref{ssec:exclusions} gives a refinement.

\subsection{From differentials to matrices}\label{ssec:passage}
\begin{lemma}\label{lem:rows}
Let \(C\) be an \(r\times s\) matrix of algebraic numbers with rows \(c_1,\ldots,c_r\), let \(M\) be the span of the classes of the rows in \((k/\Q)^s\), and let \(\gamma_1,\ldots,\gamma_t\in k^s\) be rational combinations of the rows whose classes form a basis of \(M\). Let \(w_1,\ldots,w_s\) be logarithms of positive rational numbers. Then the fields
\[
 k\Bigl(\exp\bigl(\textstyle\sum_\ell c_{a\ell}w_\ell\bigr):1\le a\le r\Bigr)\qquad\mbox{and}\qquad k\Bigl(\exp\bigl(\textstyle\sum_\ell\gamma_{j\ell}w_\ell\bigr):1\le j\le t\Bigr)
\]
have the same algebraic closure in \(\C\).
\end{lemma}

\begin{proof}
Write \(E_a=\exp(\sum_\ell c_{a\ell}w_\ell)\) and \(E'_j=\exp(\sum_\ell\gamma_{j\ell}w_\ell)\). If \(\gamma_j=\sum_aq_{ja}c_a\) with rational \(q_{ja}\) and \(N\) is a positive integer with all \(Nq_{ja}\in\Z\), then \((E'_j)^N=\prod_aE_a^{Nq_{ja}}\). Conversely, each row is \(c_a=\sum_jq'_{aj}\gamma_j+\varrho_a\) with rational \(q'_{aj}\) and \(\varrho_a\in\Q^s\), because the classes of the \(\gamma_j\) span \(M\). For a positive integer \(N\) with all \(Nq'_{aj}\) and all \(N\varrho_{a\ell}\) in \(\Z\) we get \(E_a^N=\prod_j(E'_j)^{Nq'_{aj}}\cdot\prod_\ell(e^{w_\ell})^{N\varrho_{a\ell}}\), and the last product is a rational number.
\end{proof}

\begin{proposition}\label{prop:passage}
Let \(C\) be an \(r\times s\) matrix of algebraic numbers whose rows are linearly independent over \(\Q\), with \(d=d(C)\ge1\), let \(t=\dim_\Q M\), and let \(1\le a\le r\). Put \(R=1+d\), let \(b\) satisfy \eqref{eq:cutoff}, let \(X\ge3\), and let \(T\) be as in Subsection~\ref{ssec:statement}. Then there are a field \(F\) of characteristic zero and matrices \(A_\ell(p)\in\Mat_R(F)\), for the primes \(p\le T\) and \(1\le\ell\le s\), such that
\begin{enumerate}
\item[(i)] the finite condition holds for this \(b\);
\item[(ii)] for every tuple \(\tn\) of positive integers \(n_\ell\le T\), with \(z_1,\ldots,z_r\) as in the introduction,
\[
 \det A(\tn)\ne0\quad\mbox{exactly when}\quad\trdeg_kk\bigl(z_a,e^{z_1},\ldots,e^{z_r}\bigr)\ge1+d.
\]
\end{enumerate}
In particular, at every tuple that is not singular, assertion~(b) of Theorem~\ref{thm:C} holds for the row \(a\), and assertion~(c) holds.
\end{proposition}

The differential of \(z_a\) and the logarithmic differentials of the exponentials are additive in the prime factorisations of the \(n_\ell\). Proposition~\ref{prop:rank}, applied to the \(b\) logarithms \(\log(p_i/p_0)\), gives a rational combination of the differences of these differentials that has rank at least \(R\). Two linear maps, chosen generically, cut the differentials down to \(R\times R\) matrices whose determinants are nonzero at every chosen witness.

\begin{proof}
Let \(\gamma_1,\ldots,\gamma_t\) be as in Lemma~\ref{lem:rows}, and let \(c=c_a\) be the row \(a\) of \(C\), which is not zero. Let
\[
 F=k\bigl(\log p,\ p^{\gamma_{j\ell}}:\ p\le T\mbox{ prime},\ 1\le j\le t,\ 1\le\ell\le s\bigr),
\]
where \(p^\gamma=\exp(\gamma\log p)\). For a prime \(p\le T\) and \(1\le\ell\le s\) let
\[
 \alpha_\ell(p)=\bigl(c_\ell\,d(\log p),\ d\log p^{\gamma_{1\ell}},\ \ldots,\ d\log p^{\gamma_{t\ell}}\bigr)\in\Omega_F^{\,1+t},
\]
and extend \(\alpha_\ell\) additively to the positive rational numbers with prime factors at most \(T\), and to tuples by \(\alpha(\tn)=\sum_\ell\alpha_\ell(n_\ell)\), as for the matrices \(A_\ell\). The \emph{rank} of an element of \(\Omega_F^{\,1+t}\) is the dimension of the \(F\)-span of its \(1+t\) entries.

Since \(d\) is additive and \(d\log\) of a product is the sum of the \(d\log\) of the factors,
\[
 \alpha(\tn)=\bigl(dz_a,\ d\log E'_1,\ \ldots,\ d\log E'_t\bigr),\qquad E'_j=\exp\bigl(\textstyle\sum_\ell\gamma_{j\ell}\log n_\ell\bigr)\in F,
\]
where \(z_a=\sum_\ell c_{a\ell}\log n_\ell\). By Lemma~\ref{lem:rank}(a) the rank of \(\alpha(\tn)\) is \(\trdeg_kk(z_a,E'_1,\ldots,E'_t)\), and by Lemma~\ref{lem:rows} this is \(\trdeg_kk(z_a,e^{z_1},\ldots,e^{z_r})\).

Let \(p_0,\ldots,p_b\le T\) be distinct primes and put \(x_i=\log(p_i/p_0)\) for \(1\le i\le b\). By unique factorisation the \(x_i\) are linearly independent over \(\Q\). The elements \(U_{j\ell i}=\exp(\gamma_{j\ell}x_i)=p_i^{\gamma_{j\ell}}/p_0^{\gamma_{j\ell}}\) lie in \(F\). Let \(\tau=(\tau_{\ell i})\), \(1\le\ell\le s\), \(1\le i\le b\), be \(sb\) indeterminates over \(F\); they are algebraically independent over \(F\), and hence over its subfield \(F'=k(x_i,U_{j\ell i})\). Apply Proposition~\ref{prop:rank} to the field \(F'\) with these \(\tau\): the span of \(dz_\tau,\omega_1,\ldots,\omega_t\) has dimension at least \(R\) in \(\Omega_{F'(\tau)/k(\tau)}\), hence also in \(\Omega_{F(\tau)/k(\tau)}=\Omega_F\otimes_FF(\tau)\), by Lemma~\ref{lem:relative}(b) and~(d). In a basis of \(\Omega_F\), the coordinates of these \(1+t\) forms are polynomials of degree one in \(\tau\) with coefficients in \(F\), and some minor of size \(R\) of the matrix of coordinates is a nonzero polynomial in \(\tau\). A nonzero polynomial over a field of characteristic zero has a nonzero value at some point with rational coordinates \cite[Ch.~IV, \S1, Corollary~1.6, p.~176]{LangAlgebra}. So there are rational numbers \(v_{\ell i}\) such that the forms keep a span of dimension at least \(R\) when \(v_{\ell i}\) is put for \(\tau_{\ell i}\). After this substitution \(dz_\tau\) becomes \(\sum_{\ell,i}v_{\ell i}c_\ell\,\bigl(d(\log p_i)-d(\log p_0)\bigr)\) and \(\omega_j\) becomes \(\sum_{\ell,i}v_{\ell i}(d\log p_i^{\gamma_{j\ell}}-d\log p_0^{\gamma_{j\ell}})\). Hence
\begin{equation}\label{eq:witness}
 \sum_{\ell=1}^s\sum_{i=1}^bv_{\ell i}\bigl(\alpha_\ell(p_i)-\alpha_\ell(p_0)\bigr)\quad\mbox{has rank at least }R.
\end{equation}
We fix one such element, the \emph{witness}, for each set of \(b+1\) primes up to \(T\).

Let \(\lambda\) be an \(R\times(1+t)\) matrix over \(F\) and let \(\mu=(\mu_1,\ldots,\mu_R)\) be \(F\)-linear forms on \(\Omega_F\). For \(\alpha=(\alpha_0,\ldots,\alpha_t)\in\Omega_F^{\,1+t}\) let \(\lambda\alpha\mu\in\Mat_R(F)\) be the matrix with entries \(\sum_j\lambda_{ij}\,\mu_{i'}(\alpha_j)\). It is additive in \(\alpha\). If \(\alpha\) has rank less than \(R\), then \(\det(\lambda\alpha\mu)=0\) for all \(\lambda\) and \(\mu\). If \(\alpha\) has rank at least \(R\), then \(\det(\lambda\alpha\mu)\) is a nonzero polynomial in the coordinates of \(\lambda\) and \(\mu\): it equals \(1\) when \(\lambda\) selects \(R\) independent entries of \(\alpha\) and the \(\mu_{i'}\) are dual to them. There are finitely many witnesses and finitely many tuples \(\tn\) with all \(n_\ell\le T\). The field \(F\) is infinite, so we can choose \(\lambda\) and \(\mu\) such that \(\det(\lambda\alpha\mu)\ne0\) for every witness \(\alpha\) and for every \(\alpha=\alpha(\tn)\) of rank at least \(R\) with all \(n_\ell\le T\).

Put \(A_\ell(p)=\lambda\,\alpha_\ell(p)\,\mu\). Then \(A(\tn)=\lambda\,\alpha(\tn)\,\mu\), and \(\det A(\tn)\ne0\) exactly when \(\alpha(\tn)\) has rank at least \(R\). With the second paragraph of the proof this is (ii). For distinct primes \(p_0,\ldots,p_b\le T\), the image under \(\alpha\mapsto\lambda\alpha\mu\) of the witness \eqref{eq:witness} is \(\sum_{\ell,i}v_{\ell i}(A_\ell(p_i)-A_\ell(p_0))\). It is invertible and lies in the space of the finite condition, which is (i). Finally, if \(\trdeg_kk(z_a,e^{z_1},\ldots,e^{z_r})\ge1+d\), then (b) holds for the row \(a\), and removing the one element \(z_a\) leaves \(\trdeg_kk(e^{z_1},\ldots,e^{z_r})\ge d\), which is (c).
\end{proof}

\subsection{Blocks of primes in general position}\label{ssec:blocks}
The setting is that of Subsection~\ref{ssec:statement}; the finite condition is not assumed. Put
\[
 D=s\binom{R^2+R}{R},
\]
which is \(s\) times the number of monomials of degree at most \(R\) in \(R^2\) variables. For a prime \(p\le T\) let \(\mv(p)\in F^D\) be the vector formed by the values of all these monomials at the entries of \(A_\ell(p)\), for \(\ell=1,\ldots,s\). Among its coordinates is the constant \(1\), so \(\mv(p)\ne0\). For every \(\ell\) and every polynomial \(Q\) of degree at most \(R\) in \(R^2\) variables over \(F\), the value \(Q(A_\ell(p))\) is a linear form in \(\mv(p)\) that does not depend on \(p\). Fix an integer \(m_0\ge1\) with \(3^{s+4}m_0>D\), and put
\[
 M_j=m_0\,(j+2)^{s+4}\qquad(j\ge1),
\]
so that \(M_j>D\) for every \(j\).

\begin{lemma}\label{lem:extract}
Let \(g\ge1\) and \(M>g\) be integers. A finite family of at least \(M^{g(g+1)/2}\) nonzero vectors of a vector space, spanning a subspace of dimension at most \(g\), contains \(M\) members that are in \emph{general position}: if \(g'\) is the dimension of their span, any \(g'\) of them are linearly independent. Equal vectors with different indices count as different members.
\end{lemma}

\begin{proof}
We use induction on \(g\). For \(g=1\) any \(M\) members will do, because each is nonzero. Let \(g>1\). If the family spans a space of dimension less than \(g\), the case \(g-1\) applies, since \(M^{g(g+1)/2}\ge M^{(g-1)g/2}\). Otherwise choose \(g\) members that form a basis of the span, and add members one at a time as long as the chosen members remain such that any \(g\) of them are linearly independent. If \(M\) members are reached, we are done. If not, fewer than \(M\) members are chosen and no further member can be added. Then every member of the family lies in a hyperplane spanned by \(g-1\) of the chosen members, and there are fewer than \(M^{g-1}\) such hyperplanes. One of them contains at least \(M^{g(g+1)/2-(g-1)}\ge M^{(g-1)g/2}\) members, and the case \(g-1\) applies to these.
\end{proof}

For \(j\ge1\) consider the primes \(p\le T\) with \(2^j\le p<2^{j+1}\); every prime \(p\le T\) is one of these for exactly one \(j\). As long as at least \(M_j^{D(D+1)/2}\) of them are left, Lemma~\ref{lem:extract} with \(g=D\) and \(M=M_j\) gives \(M_j\) of them whose vectors \(\mv(p)\) are in general position; take these out as one \emph{block} of \emph{index} \(j\), and repeat. The primes left at the end are \emph{unused}. We fix one such division for every \(j\). The blocks are pairwise disjoint sets of primes, a block of index \(j\) has \(M_j\) elements, and there are at most \(2^j\) blocks and fewer than \(M_j^{D(D+1)/2}\) unused primes of index \(j\). For a block \(\mathcal C\) and \(1\le\ell\le s\) put
\[
 V_{\mathcal C,\ell}=\Span_F\bigl\{A_\ell(p)-A_\ell(p'):p,p'\in\mathcal C\bigr\}\subset\Mat_R(F).
\]

\begin{lemma}\label{lem:blockzeros}
Let \(\mathcal C\) be a block, let \(1\le\ell\le s\), and let \(Q\) be a polynomial of degree at most \(R\) in \(R^2\) variables over \(F\). Then \(Q(A_\ell(p))=0\) for all \(p\in\mathcal C\) or for at most \(D-1\) primes \(p\in\mathcal C\).
\end{lemma}

\begin{proof}
Let \(g'\le D\) be the dimension of the span of the \(\mv(p)\), \(p\in\mathcal C\). The value \(Q(A_\ell(p))\) is a linear form in \(\mv(p)\). If the form is not zero on the span, its kernel there is a hyperplane, which contains at most \(g'-1\) of the vectors \(\mv(p)\) because any \(g'\) of them are independent.
\end{proof}

\subsection{The removed factor and the retained primes}\label{ssec:removed}
Let \(n\le T\) be a positive integer. Let \(f^2\) be the largest square that divides \(n\), so that \(n/f^2\) is squarefree. A prime factor \(p\) of \(n/f^2\) is \emph{retained} by \(n\) if \(p\) lies in a block and is the only prime factor of \(n/f^2\) in that block; the block is then \emph{occupied} by \(n\). The \emph{removed factor} \(h(n)\) is \(n\) divided by the product of its retained primes. Thus \(h(n)\) is the product of \(f^2\), of the unused primes that divide \(n/f^2\), and of all the prime factors of \(n/f^2\) in the blocks that contain at least two of them. A \emph{position} is a pair \((\mathcal C,\ell)\) of a block and an index \(1\le\ell\le s\); its index is that of \(\mathcal C\). A tuple \(\tn\) \emph{occupies} the position \((\mathcal C,\ell)\) if \(n_\ell\) occupies \(\mathcal C\). The same block may be occupied by several of the \(n_\ell\), with different retained primes.

\begin{lemma}\label{lem:removed}
Let \(\mathcal H\) be the set of the integers \(h(n)\), \(1\le n\le T\). There is a constant \(K=K(s,R,m_0)\) such that
\[
 \sum_{h\in\mathcal H}h^{-3/4}\le K,\qquad\sum_{h\in\mathcal H}\frac{1+\log h}{h}\le K,\qquad\#\{n\le T:h(n)>T^{1/4}\}\le K\,T^{15/16}.
\]
\end{lemma}

\begin{proof}
Every \(h\in\mathcal H\) is a product \(f^2h'h''\), where \(h'\) is a squarefree product of unused primes and \(h''\) is a squarefree product of primes from blocks in which every block that contributes a prime contributes at least two. Summing over \(f\), \(h'\) and \(h''\) independently gives an upper bound, also when \(f\) shares primes with \(h'h''\):
\[
 \sum_{h\in\mathcal H}h^{-3/4}\le\Bigl(\sum_{f\ge1}f^{-3/2}\Bigr)\prod_{p\ \mathrm{unused}}\bigl(1+p^{-3/4}\bigr)\prod_{\mathcal C}\Bigl(1+\sum_{\substack{\mathcal A\subset\mathcal C\\ \#\mathcal A\ge2}}\ \prod_{p\in\mathcal A}p^{-3/4}\Bigr).
\]
The first factor converges. The logarithm of the second is at most \(\sum_{j\ge1}M_j^{D(D+1)/2}\,2^{-3j/4}\), which converges because \(M_j\) is a polynomial in \(j\). For a block of index \(j\) put \(u_j=M_j2^{-3j/4}\). The inner sum of the third factor is at most \(\sum_{a\ge2}\binom{M_j}{a}2^{-3ja/4}\le\sum_{a\ge2}u_j^a/a!\le u_j^2e^{u_j}\). There are at most \(2^j\) blocks of index \(j\), so the logarithm of the third factor is at most \(\sum_{j\ge1}2^ju_j^2e^{u_j}=\sum_{j\ge1}M_j^2\,2^{-j/2}e^{u_j}\), which converges. This proves the first bound.

The second bound follows from the first because \(1+\log h\le4h^{1/4}\). For the third, the integers \(n\le T\) with \(h(n)=h\) are multiples of \(h\), so there are at most \(T/h\) of them, and \(\sum_{h\in\mathcal H,\,h>T^{1/4}}T/h\le T^{15/16}\sum_{h\in\mathcal H}h^{-3/4}\).
\end{proof}

\subsection{Elementary estimates for primes, and a sieve bound}\label{ssec:sieve}
\begin{lemma}\label{lem:primes}
There is an absolute constant \(K\) such that for every real \(y\ge2\), with \(p\) running through primes and \(a\) through positive integers,
\begin{enumerate}
\item[(i)] \(\sum_{p\le y}\log p\le Ky\) and \(\sum_{p^a\le y}\log p\le Ky\);
\item[(ii)] \(\sum_{p\le y}(\log p)/(p-1)\le K\log(2y)\);
\item[(iii)] \(K^{-1}\log(2y)\le\prod_{p\le y}(1-1/p)^{-1}\le K\log(2y)\);
\item[(iv)] \(\bigl|\sum_{p\le y}1/p-\log\log(2y)\bigr|\le K\).
\end{enumerate}
\end{lemma}

\begin{proof}
Write \(\vartheta(y)=\sum_{p\le y}\log p\). The binomial coefficient \(\binom{2m}{m}\) is at most \(4^m\) and is divisible by every prime in \((m,2m]\), so \(\vartheta(2m)-\vartheta(m)\le m\log4\); summing over \(m=1,2,4,\ldots\) gives \(\vartheta(y)\le(4\log2)\,y\). The sum over prime powers is \(\sum_{a\ge1}\vartheta(y^{1/a})\), in which the terms with \(a\ge2\) number at most \(\log y/\log2\) and are each at most \(\vartheta(\sqrt y)\); this gives (i). By partial summation, \(\sum_{p\le y}(\log p)/p=\vartheta(y)/y+\int_2^y\vartheta(u)u^{-2}\,du\le K\log(2y)\), and \(1/(p-1)\le2/p\); this gives (ii). For the lower bound in (iii), expand the product: it is the sum of \(1/n\) over the integers \(n\) all of whose prime factors are at most \(y\), which is at least \(\sum_{n\le y}1/n\ge\log y\ge\frac12\log(2y)\). For the upper bound put \(\sigma=1+1/\log y\). Then
\[
 \sum_{p\le y}\Bigl(\frac1p-\frac1{p^\sigma}\Bigr)\le(\sigma-1)\sum_{p\le y}\frac{\log p}{p}\le K,
\]
and \(\sum_pp^{-\sigma}\) is at most the logarithm of \(\prod_p(1-p^{-\sigma})^{-1}=\sum_{n\ge1}n^{-\sigma}\le1+1/(\sigma-1)=1+\log y\). So \(\sum_{p\le y}1/p\le\log(1+\log y)+K\). The logarithm of the product in (iii) differs from \(\sum_{p\le y}1/p\) by at most \(\sum_pp^{-2}\). This gives the upper bound in (iii), and (iii) gives (iv).
\end{proof}

\begin{lemma}\label{lem:sieve}
There is an absolute constant \(K\) such that, for every set \(\mathcal S\) of primes and every real \(Z\ge2\), the number of positive integers \(n\le Z\) that are divisible by no prime of \(\mathcal S\) is at most
\[
 K\,Z\exp\Bigl(-\sum_{p\in\mathcal S,\ p\le Z}\frac1p\Bigr).
\]
\end{lemma}

\begin{proof}
Let \(\mathcal N\) be the set of these integers. Since \(\log n=\sum_{p^a\mid n}\log p\),
\[
 \sum_{n\in\mathcal N}\log n=\sum_{n\in\mathcal N}\ \sum_{p^a\mid n}\log p\ \le\sum_{n'\in\mathcal N}\ \sum_{p^a\le Z/n'}\log p\ \le KZ\sum_{n'\in\mathcal N}\frac1{n'},
\]
where we wrote \(n=p^an'\), noted that \(n'\) divides \(n\) and so belongs to \(\mathcal N\), and used Lemma~\ref{lem:primes}(i). The integers in \(\mathcal N\) have all their prime factors among the primes \(p\le Z\) outside \(\mathcal S\), so by Lemma~\ref{lem:primes}(iii)
\[
 \sum_{n'\in\mathcal N}\frac1{n'}\le\prod_{p\le Z,\ p\notin\mathcal S}\Bigl(1-\frac1p\Bigr)^{-1}\le K\log(2Z)\prod_{p\le Z,\ p\in\mathcal S}\Bigl(1-\frac1p\Bigr)\le K\log(2Z)\exp\Bigl(-\sum_{p\in\mathcal S,\ p\le Z}\frac1p\Bigr).
\]
The integers \(n\in\mathcal N\) with \(n>\sqrt Z\) have \(\log n\ge\frac12\log Z\), so their number is at most \(2/\log Z\) times the sum of \(\log n\). There are at most \(\sqrt Z\) others, and \(\sqrt Z\le KZ/\log(2Z)\le KZ\exp(-\sum_{p\le Z}1/p)\) by Lemma~\ref{lem:primes}(iv).
\end{proof}

\subsection{Integers with few occupied blocks}\label{ssec:few}

For fixed \(b_0\ge1\), Hardy and Ramanujan \cite[Lemmas~A and~B, (2.21) and~(3.11)]{HardyRamanujan1917} give an upper bound of order \(T L(T)^{b_0-1}/\log(2T)\) for the number of integers up to \(T\) with exactly \(b_0\) distinct prime divisors, first for squarefree integers and then allowing repeated factors. In (2.12) they credit Landau with the fixed-\(\nu\) asymptotic for the number of squarefree products of exactly \(\nu\) primes up to \(T\). The restriction below counts only occupied blocks above index \(j\). An integer satisfying it can have further prime divisors in the removed factor and in the lower blocks. Erd\H{o}s \cite[Theorem~3, p.~252, and pp.~258--259]{Erdos1964Representations} obtained the same order \(T\log\log T/\log T\) for the size threshold forcing at least three representations of an integer as a product of two members of a set in \([1,T]\). His argument uses complete boxes of prime products. His hypergraph bound \cite[Theorem~1, p.~185, and Corollary, p.~188]{Erdos1964Graphs} gives density \(O(m^{-1/9})\) on a grid-free product of three blocks of minimum size \(m\). Proposition~\ref{prop:grid} shows that the exceptional integers contain no grid \(\{cpqu:p\in P_1,\ q\in P_2,\ u\in P_3\}\) with \(c\) a positive integer and \(P_1,P_2,P_3\) pairwise disjoint sets of primes of sizes \(3,3,2\), and Proposition~\ref{prop:count} uses this exclusion and the determinant to bound the fraction of zeros on each selected orbit. For any set \(A\) of positive integers with this exclusion, a sum weighted by \(\log n\) gives \(\#(A\cap[1,X])\ll X L(X)/\log(2X)\) with an absolute implied constant and no determinant hypothesis, using Erd\H{o}s's hypergraph bound on the three largest primes of the squarefree factor \(s\) in \(n=b^2s\) and counting the cases with fewer primes separately.
\begin{lemma}\label{lem:few}
Let \(j\ge0\) and \(b_0\ge1\) be integers. There is a constant \(K=K(s,R,m_0,b_0)\) such that the number of positive integers \(n\le T\) that occupy at most \(b_0\) blocks of index greater than \(j\) is at most
\[
 K\,T\,\frac{(j+2)^2\,L(T)^{b_0-1}}{\log(2T)}.
\]
\end{lemma}

\begin{proof}
Let \(n\) be such an integer, with removed factor \(h\). Let \(m\) be the product of the retained primes of \(n\) of index at most \(j\); all its prime factors are less than \(2^{j+1}\). By Lemma~\ref{lem:primes}(iii) the sum of \(1/m\) over all positive integers \(m\) with all prime factors less than \(2^{j+1}\) is at most \(K(j+2)\). For the same \(m\),
\[
 \sum_m\frac{\log m}{m}=\sum_m\frac1m\sum_{p^a\mid m}\log p\le\Bigl(\sum_{p<2^{j+1}}\frac{\log p}{p-1}\Bigr)\Bigl(\sum_m\frac1m\Bigr)\le K(j+2)^2
\]
by Lemma~\ref{lem:primes}(ii). For \(j=0\) the only \(m\) is \(1\).

We bound the sum of \(\log n\) over the integers \(n\) in question. Suppose first that \(n\) retains a prime of index greater than \(j\). Let \(p\) be the largest one and \(a\) the product of the others, of which there are at most \(b_0-1\). Then \(n=hmap\) and \(\log n\le\log h+\log m+b_0\log p\). For fixed \(h\), \(m\) and \(a\), the prime \(p\) is at most \(T/(hma)\), and by Lemma~\ref{lem:primes}(i)
\[
 \sum_{p\le T/(hma)}\bigl(\log h+\log m+b_0\log p\bigr)\le K\,b_0\,(1+\log h+\log m)\,\frac{T}{hma}.
\]
The sum of \(1/a\) over the products \(a\) of at most \(b_0-1\) primes up to \(T\) is at most \(\sum_{i<b_0}(\sum_{p\le T}1/p)^i\le K\,L(T)^{b_0-1}\), by Lemma~\ref{lem:primes}(iv). The sums over \(m\) are bounded above, and the sums over \(h\in\mathcal H\) by Lemma~\ref{lem:removed}. Together the sum of \(\log n\) over these \(n\) is at most \(K\,T\,(j+2)^2L(T)^{b_0-1}\).

If \(n\) retains no prime of index greater than \(j\), then \(n=hm\), and the sum of \(\log n\) over these \(n\) is at most \(T\sum_{h,m}(\log h+\log m)/(hm)\le K\,T\,(j+2)^2\). Finally, at most \(\sqrt T\) of the integers in question are at most \(\sqrt T\), and the others have \(\log n\ge\frac12\log T\), so their number is at most \(2/\log T\) times the sum of \(\log n\).
\end{proof}

\subsection{Successes and their encoding}\label{ssec:encoding}
For a subspace \(W\) of \(\Mat_R(F)\), a polynomial function \(P\) on \(W\) and \(v\in W\), let \(\partial_vP\) be the derivative of \(P\) in the direction \(v\): its value at \(Y\) is the coefficient of \(\varepsilon\) in \(P(Y+\varepsilon v)\). It is linear in \(v\), and if \(P\) is homogeneous of degree \(m\ge1\) then \(\partial_vP\) is zero or homogeneous of degree \(m-1\). The determinant is homogeneous of degree \(R\). So for \(v_1,\ldots,v_R\in\Mat_R(F)\) the function \(\partial_{v_1}\cdots\partial_{v_R}\det\) is a constant; it is the coefficient of \(\varepsilon_1\cdots\varepsilon_R\) in \(\det(Y+\varepsilon_1v_1+\cdots+\varepsilon_Rv_R)\) for any \(Y\), and it is linear in each \(v_a\). A set of \(R\) distinct positions \((\mathcal C_1,\ell_1),\ldots,(\mathcal C_R,\ell_R)\) is a \emph{success} if
\[
 \partial_{v_1}\cdots\partial_{v_R}\det\ne0\qquad\mbox{for some }v_a\in V_{\mathcal C_a,\ell_a}\ (1\le a\le R).
\]
Whether a set of positions is a success depends on the positions only, not on a tuple that occupies them.

\begin{lemma}\label{lem:mixed}
Let \((\mathcal C_1,\ell_1),\ldots,(\mathcal C_R,\ell_R)\) be a success and let \(Y\in\Mat_R(F)\). Then \(\det\bigl(Y+\sum_aA_{\ell_a}(q_a)\bigr)\ne0\) for some \((q_1,\ldots,q_R)\in\mathcal C_1\times\cdots\times\mathcal C_R\).
\end{lemma}

\begin{proof}
Each \(V_{\mathcal C_a,\ell_a}\) is spanned by differences, and the constant is linear in each \(v_a\). So there are \(p_a,p'_a\in\mathcal C_a\) such that \(\partial_{v_1}\cdots\partial_{v_R}\det\ne0\) for \(v_a=A_{\ell_a}(p_a)-A_{\ell_a}(p'_a)\). Put \(Y'=Y+\sum_aA_{\ell_a}(p'_a)\) and \(G(\varepsilon)=\det(Y'+\sum_a\varepsilon_av_a)\), a polynomial of degree at most \(R\) in \(\varepsilon_1,\ldots,\varepsilon_R\). In the signed sum \(\sum_{\varepsilon\in\{0,1\}^R}(-1)^{R-\varepsilon_1-\cdots-\varepsilon_R}G(\varepsilon)\), a monomial \(\prod_a\varepsilon_a^{m_a}\) contributes \(1\) if every \(m_a\ge1\) and \(0\) otherwise. As the degree is at most \(R\), only the monomial \(\varepsilon_1\cdots\varepsilon_R\) contributes, and the signed sum is the constant \(\partial_{v_1}\cdots\partial_{v_R}\det\). So \(G(\varepsilon)\ne0\) for some \(\varepsilon\in\{0,1\}^R\), and \(G(\varepsilon)=\det(Y+\sum_aA_{\ell_a}(q_a))\) with \(q_a=p_a\) if \(\varepsilon_a=1\) and \(q_a=p'_a\) if \(\varepsilon_a=0\).
\end{proof}

A \emph{record} is a finite sequence of at most \(B=(R-1)R^2\) distinct positions, divided into at most \(R^2\) consecutive \emph{stages}, each of at most \(R-1\) positions; a stage may be empty. To a record we attach subspaces \(\Mat_R(F)=W_0\supset W_1\supset\cdots\), one for each stage, by the following rule. Let \(W_{i-1}\) be given, and let \((\mathcal C_1,\ell_1),\ldots,(\mathcal C_\mu,\ell_\mu)\) be the \(i\)th stage. Consider the sequences \((v_1,\ldots,v_\mu)\) in which each \(v_a\) is a difference \(A_{\ell_a}(p)-A_{\ell_a}(p')\) with \(p,p'\in\mathcal C_a\) and lies in \(W_{i-1}\), in an order fixed once and for all. Let \((v_1,\ldots,v_\mu)\) be the first of them for which the polynomial function
\[
 Q_i=\partial_{v_1}\cdots\partial_{v_\mu}\bigl(\det|_{W_{i-1}}\bigr)
\]
on \(W_{i-1}\) is not zero, and put \(W_i=\{w\in W_{i-1}:\partial_wQ_i=0\}\). A record is \emph{admissible} if the rule can be carried out at every stage. The \emph{space of the record} is the last \(W_i\). It is determined by the record alone, given the matrices and the blocks; no element of \(F\) has to be chosen.

\begin{lemma}\label{lem:encoding}
Let \(\mathcal P\) be a finite set of positions that contains no success. Then there is an admissible record, formed of positions of \(\mathcal P\), whose space \(W\) has the following two properties: the determinant vanishes identically on \(W\), and \(V_{\mathcal C,\ell}\subset W\) for every position \((\mathcal C,\ell)\) of \(\mathcal P\) that is not in the record.
\end{lemma}

As long as the determinant is not zero on the current space, choose a list of remaining positions of greatest length whose directions give a nonzero derivative. The list may be empty. Its length is less than \(R\) because there is no success. Recording those positions and passing to the directions that annihilate this derivative lowers the dimension of the space, and it still contains the direction spaces of all the unrecorded positions.

\begin{proof}
We build the stages one after another, keeping the property that \(V_{\mathcal C,\ell}\subset W_{i-1}\) for every position of \(\mathcal P\) not yet in the record; it holds for \(W_0\). Let \(P=\det|_{W_{i-1}}\). If \(P=0\), stop. Otherwise let \(\mu\ge0\) be the largest integer for which there are \(\mu\) distinct positions of \(\mathcal P\), not yet in the record, and directions \(v_a\) in their spaces with \(\partial_{v_1}\cdots\partial_{v_\mu}P\ne0\); for \(\mu=0\) this is \(P\ne0\). Then \(\mu\le R-1\): for \(v_a\in W_{i-1}\) the function \(\partial_{v_1}\cdots\partial_{v_R}P\) is the constant \(\partial_{v_1}\cdots\partial_{v_R}\det\), which is zero because \(\mathcal P\) contains no success. Take these \(\mu\) positions, in any order, as the \(i\)th stage. Their spaces are spanned by differences that lie in \(W_{i-1}\), and the derivative is linear in each \(v_a\), so the rule finds differences with \(Q_i\ne0\). For a position \((\mathcal C,\ell)\) of \(\mathcal P\) that is still not in the record and \(w\in V_{\mathcal C,\ell}\) we have \(\partial_wQ_i=0\), by the maximality of \(\mu\). So \(V_{\mathcal C,\ell}\subset W_i\).

The space \(W_i\) is a proper subspace of \(W_{i-1}\). Indeed \(Q_i\) is homogeneous of degree \(R-\mu\ge1\), so \((R-\mu)\,Q_i(Y)=(\partial_YQ_i)(Y)\) for \(Y\in W_{i-1}\); if \(\partial_wQ_i\) were zero for all \(w\in W_{i-1}\), then \(Q_i\) would be zero, the characteristic being zero. The dimension therefore drops at each stage, so there are at most \(R^2\) stages and at most \((R-1)R^2=B\) positions in all, and the construction stops with \(\det|_W=0\).
\end{proof}

The number of ways to divide a sequence of at most \(B\) positions into stages is bounded in terms of \(R\). When a tuple occupies the positions of a record, each position \((\mathcal C,\ell)\) of the record may be given by the index \(\ell\) and the prime retained by \(n_\ell\) in \(\mathcal C\), since the prime determines its block.

For an integer \(\eta\) with \(1\le\eta\le s\), we say that the blocks have \emph{\(\eta\) exclusions} if for every block \(\mathcal C\) and every subspace \(W\) of \(\Mat_R(F)\) on which the determinant vanishes identically, there are at least \(\eta\) indices \(\ell\) with \(V_{\mathcal C,\ell}\not\subset W\).

\begin{lemma}\label{lem:forbidden}
If the finite condition holds for an integer \(b\) with \(b+1\le M_1\), then the blocks have one exclusion.
\end{lemma}

\begin{proof}
A block \(\mathcal C\) has at least \(b+1\) elements \(p_0,\ldots,p_b\). The space of the finite condition for these primes contains an invertible matrix and lies in \(\sum_\ell V_{\mathcal C,\ell}\). If every \(V_{\mathcal C,\ell}\) lay in a subspace \(W\) on which the determinant vanishes, \(W\) would contain an invertible matrix.
\end{proof}

The index \(\ell\) with \(V_{\mathcal C,\ell}\not\subset W\) may change from one block to the next. In the proof of Lemma~\ref{lem:counting}, this is the only use of the finite condition. It is essential that the condition concerns one set of primes for all the indices \(\ell\), also when the pencil of Section~\ref{sec:ncrank} has a larger rank over the free field than over the rational functions.

\subsection{Tuples with no success above a given index}\label{ssec:nosuccess}
\begin{lemma}\label{lem:nosuccess}
Let \(1\le\eta\le s\) and suppose that the blocks have \(\eta\) exclusions. For an integer \(j\ge0\) let \(\mathcal N_j\) be the number of tuples \(\tn\) with \(1\le n_\ell\le T\) for all \(\ell\) such that the positions of index greater than \(j\) occupied by \(\tn\) contain no success. Then, with a constant \(K=K(s,R,m_0)\),
\[
 \mathcal N_j\le K\,T^s\,\frac{(j+2)^\eta\,L(T)^B}{\log(2T)^\eta}.
\]
\end{lemma}

For a tuple counted by \(\mathcal N_j\), encode the occupied positions in the range of blocks tested below. The record specifies at most \(B\) positions with their retained primes and determines a singular space \(W\). After division by its removed factor and its recorded primes, the \(\ell\)th entry avoids every tested block \(\mathcal C\) with \(V_{\mathcal C,\ell}\not\subset W\). Each tested block is forbidden to at least \(\eta\) of these quotients, and the sieve bound of Lemma~\ref{lem:sieve} turns this into the factor \((j+2)^\eta/\log(2T)^\eta\). The sum over the records gives \(L(T)^B\).

\begin{proof}
The bound is trivial for bounded \(T\), so let \(T\) be large. By Lemma~\ref{lem:removed}, at most \(sK\,T^{s-1/16}\) tuples have \(h(n_\ell)>T^{1/4}\) for some \(\ell\); we leave them aside. Put \(Y=T^{1/(4(B+1))}\), and call a block of index \(j'\) \emph{tested} if \(j'>j\) and \(2^{j'+1}\le Y\), so that all its primes are less than \(Y\). Let \(\tn\) be a tuple counted by \(\mathcal N_j\), and let \(\mathcal P\) be the set of the positions occupied by \(\tn\) whose block is tested. It contains no success. Lemma~\ref{lem:encoding} gives an admissible record formed of positions of \(\mathcal P\), with space \(W\). We give each position \((\mathcal C,\ell)\) of the record by \(\ell\) and by the prime retained by \(n_\ell\) in \(\mathcal C\).

Let \(\varpi_\ell\) be the product of the retained primes recorded in coordinate \(\ell\). They are distinct retained primes of \(n_\ell\), so \(h(n_\ell)\,\varpi_\ell\) divides \(n_\ell\), and \(\varpi_\ell\le Y^B\le T^{1/4}\). Let \(\mathcal S_\ell\) be the union of the tested blocks \(\mathcal C\) with \(V_{\mathcal C,\ell}\not\subset W\). The sets \(\mathcal S_\ell\) depend only on the record. The integer \(n_\ell/(h(n_\ell)\varpi_\ell)\) has no prime factor in \(\mathcal S_\ell\): its prime factors are retained primes of \(n_\ell\) that are not in the record, and if such a prime lay in a tested block \(\mathcal C\), the position \((\mathcal C,\ell)\) would belong to \(\mathcal P\) and not to the record, so that \(V_{\mathcal C,\ell}\subset W\).

Fix a record supplied by Lemma~\ref{lem:encoding} for a tested sublist, with its retained primes, so that its final space is singular. Fix \(h_\ell\in\mathcal H\) with \(h_\ell\le T^{1/4}\). The tuples \(\tn\) that give this record and have \(h(n_\ell)=h_\ell\) number at most the product over \(\ell\) of the number of positive integers up to \(Z_\ell=T/(h_\ell\varpi_\ell)\) with no prime factor in \(\mathcal S_\ell\). Here \(Z_\ell\ge T^{1/2}\ge Y\), so every prime of \(\mathcal S_\ell\) is less than \(Z_\ell\), and Lemma~\ref{lem:sieve} bounds the product by
\[
 K\,\frac{T^s}{\prod_\ell h_\ell\varpi_\ell}\exp\Bigl(-\sum_{\ell=1}^s\ \sum_{p\in\mathcal S_\ell}\frac1p\Bigr)\le K\,\frac{T^s}{\prod_\ell h_\ell\varpi_\ell}\exp\Bigl(-\eta\sum_{p\ \mathrm{tested}}\frac1p\Bigr),
\]
because the blocks have \(\eta\) exclusions and \(\det|_W=0\): every prime of a tested block lies in at least \(\eta\) of the sets \(\mathcal S_\ell\).

The primes of the tested blocks are the primes \(p\) with \(2^{j+1}\le p<2^J\) that are not unused, where \(J\) is the largest integer with \(2^J\le Y\). The sum of \(1/p\) over all unused primes is at most \(\sum_{j'}M_{j'}^{D(D+1)/2}2^{-j'}\le K\). By Lemma~\ref{lem:primes}(iv),
\[
 \sum_{p\ \mathrm{tested}}\frac1p\ \ge\ \log\log(2Y)-\log(j+2)-K.
\]
If there is no tested block, the right side is at most \(0\) after an increase of \(K\), and the inequality still holds. Since \(\log(2Y)\ge\log(2T)/(4(B+1))\), the number of tuples for a given record and given \(h_\ell\) is at most
\[
 K\,\frac{T^s}{\prod_\ell h_\ell\varpi_\ell}\,\frac{(j+2)^\eta}{\log(2T)^\eta}.
\]

The sum of \(1/\prod_\ell h_\ell\) over the \(h_\ell\in\mathcal H\) is at most \(K\) by Lemma~\ref{lem:removed}. A record with its primes is a sequence of at most \(B\) primes up to \(T\), together with an index \(\ell\) for each prime and a division into stages; the same prime may occur with two different indices. For each sequence of primes there are boundedly many choices of the indices and of the stages, and the sum of \(1/\prod_\ell\varpi_\ell\) over the sequences of at most \(B\) primes is at most \(\sum_{i\le B}(\sum_{p\le T}1/p)^i\le K\,L(T)^B\). The tuples set aside for a large removed factor satisfy the same bound, since \(T^{-1/16}\log(2T)^s\) is bounded in terms of \(s\) and \(\eta\le s\). In this argument the sieve bound is applied to sets \(\mathcal S_\ell\) that the record has fixed. A bound for one fixed set of primes could not be applied if the space \(W\) were allowed to depend on the tuple in any other way.
\end{proof}

\begin{lemma}\label{lem:oneB}
Let \(s=1\) and suppose that the blocks have one exclusion. If the positions of index greater than \(j\) occupied by an integer \(n\le T\) contain no success, then \(n\) occupies at most \(B\) blocks of index greater than \(j\). Consequently \(\mathcal N_j\le K\,T\,(j+2)^2L(T)^{B-1}/\log(2T)\) with \(K=K(R,m_0)\).
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:encoding} to the set of all positions of index greater than \(j\) occupied by \(n\), and let \(W\) be the space of the record. A position \((\mathcal C,1)\) of this set that is not in the record would have \(V_{\mathcal C,1}\subset W\), which is excluded because \(\det|_W=0\) and the blocks have one exclusion. So all these positions are in the record, and there are at most \(B\) of them. The bound for \(\mathcal N_j\) is Lemma~\ref{lem:few} with \(b_0=B\).
\end{proof}

\subsection{Orbits, and the proof of the counting lemma}\label{ssec:orbits}
\begin{lemma}\label{lem:product}
Let \((\mathcal C_1,\ell_1),\ldots,(\mathcal C_m,\ell_m)\) be positions and let \(Y\in\Mat_R(F)\). If the function
\[
 G(q_1,\ldots,q_m)=\det\Bigl(Y+\sum_{a=1}^mA_{\ell_a}(q_a)\Bigr)
\]
on \(\mathcal C_1\times\cdots\times\mathcal C_m\) is not identically zero, then the proportion of its zeros is at most \(\sum_{a=1}^m(D-1)/\#\mathcal C_a\).
\end{lemma}

\begin{proof}
For \(m=1\) this is Lemma~\ref{lem:blockzeros}, because \(G(q_1)\) is a polynomial of degree at most \(R\) in the entries of \(A_{\ell_1}(q_1)\). Let \(m>1\) and let \((q^0_1,\ldots,q^0_m)\) be a point with \(G\ne0\). The function \(q_1\mapsto G(q_1,q^0_2,\ldots,q^0_m)\) is not identically zero, so it has at most \(D-1\) zeros. For every other \(q_1\in\mathcal C_1\), the function \(G(q_1,\cdot)\) of the remaining variables is not identically zero, and by induction the proportion of its zeros is at most \(\sum_{a\ge2}(D-1)/\#\mathcal C_a\).
\end{proof}

\begin{lemma}\label{lem:orbit}
Let \(\tn\) be a tuple with \(1\le n_\ell\le X\), let \((\mathcal C_1,\ell_1),\ldots,(\mathcal C_m,\ell_m)\) be distinct positions occupied by \(\tn\), with \(m\le\max(R,3)\), and let \(p_a\) be the prime retained by \(n_{\ell_a}\) in \(\mathcal C_a\). For \(q=(q_1,\ldots,q_m)\in\mathcal C_1\times\cdots\times\mathcal C_m\) let \(\tn^q\) be the tuple obtained from \(\tn\) by replacing \(p_a\) by \(q_a\) in \(n_{\ell_a}\), for every \(a\). Then
\begin{enumerate}
\item[(i)] every entry of \(\tn^q\) is at most \(T\);
\item[(ii)] \(\tn^q\) has the same removed factors and occupies the same positions as \(\tn\), and its retained primes are those of \(\tn\) with \(p_a\) replaced by \(q_a\);
\item[(iii)] \(A(\tn^q)=Y+\sum_aA_{\ell_a}(q_a)\) with \(Y=A(\tn)-\sum_aA_{\ell_a}(p_a)\).
\end{enumerate}
\end{lemma}

\begin{proof}
A block of index \(j\) lies in \([2^j,2^{j+1})\), so \(q_a/p_a<2\), and the factor multiplying each entry is at most \(2^m\le2^{\max(R,3)}\); this gives (i). For (ii) it suffices to replace one prime \(p\), retained by \(n=n_\ell\) in a block \(\mathcal C\), by a prime \(q\ne p\) of \(\mathcal C\). Let \(f^2\) be the largest square dividing \(n\). The prime \(q\) does not divide \(n/f^2\), because \(p\) is its only prime factor in \(\mathcal C\). So \((n/f^2)\,q/p\) is squarefree, \(f^2\) is the largest square dividing \(nq/p\), also when \(q\) divides \(f\), and the prime factors of the squarefree part are those of \(n/f^2\) with \(p\) replaced by \(q\). The block \(\mathcal C\) still contains exactly one of them, and nothing changes in the other blocks or among the unused primes. Assertion (iii) holds because the \(A_\ell\) are additive.
\end{proof}

The set of the tuples \(\tn^q\) is the \emph{orbit} of \(\tn\) at the positions \((\mathcal C_a,\ell_a)\). By (ii), the retained prime at \((\mathcal C_a,\ell_a)\) in \(\tn^q\) is \(q_a\). Thus the map from the product of blocks to the orbit is a bijection. Varying the primes at the same positions from any tuple in this orbit gives the same orbit.

\begin{proposition}\label{prop:eta}
Let \(1\le\eta\le s\) and suppose that the blocks have \(\eta\) exclusions. Then the number of singular tuples \(\tn\) with \(1\le n_\ell\le X\) for all \(\ell\) is at most
\[
 K\,X^s\,\frac{L(X)^B}{\log(2X)^\eta},
\]
with \(K=K(s,R,m_0)\). If \(s=1\), the factor \(L(X)^B\) may be replaced by \(L(X)^{B-1}\).
\end{proposition}

\begin{proof}
Let \(\tn\) be a singular tuple with all \(n_\ell\le X\). If the positions occupied by \(\tn\) contain no success, \(\tn\) is counted by \(\mathcal N_0\). Otherwise, for each success among the occupied positions take the least index of its \(R\) positions, and let \(j\ge1\) be the largest value of this least index; we call it the \emph{level} of \(\tn\). Among the successes that attain it, choose the first in an order of the sets of positions fixed once and for all, and consider the orbit of \(\tn\) at its \(R\) positions. By Lemma~\ref{lem:orbit}, the tuples of the orbit have entries at most \(T\) and occupy the same positions as \(\tn\). So they have the same successes, the same level and the same chosen success, and two orbits obtained in this way are equal or disjoint. No success among the occupied positions has all its positions of index greater than \(j\), so every tuple of the orbit is counted by \(\mathcal N_j\).

By Lemma~\ref{lem:orbit}(iii) and Lemma~\ref{lem:mixed}, the determinant is not identically zero on the orbit. The \(R\) blocks have index at least \(j\), hence at least \(M_j\) elements, and Lemma~\ref{lem:product} shows that at most the proportion \(R(D-1)/M_j\) of the orbit is singular. The orbits of level \(j\) are disjoint subsets of the set counted by \(\mathcal N_j\). Hence the number of singular tuples with entries up to \(X\) is at most
\[
 \mathcal N_0+\sum_{j\ge1}\frac{R(D-1)}{M_j}\,\mathcal N_j\ \le\ K\,T^s\,\frac{L(T)^B}{\log(2T)^\eta}\Bigl(2^\eta+\sum_{j\ge1}\frac{(j+2)^\eta}{M_j}\Bigr)
\]
by Lemma~\ref{lem:nosuccess}. The series converges because \(M_j\ge(j+2)^{s+4}\) and \(\eta\le s\). Since \(T\le2^{\max(R,3)}(X+1)\), this is the bound of the proposition.

If \(s=1\), then \(\eta=1\), and Lemma~\ref{lem:oneB} gives \(\mathcal N_j\le K\,T(j+2)^2L(T)^{B-1}/\log(2T)\) for every \(j\ge0\). The same computation, with the convergent series \(\sum_j(j+2)^2/M_j\), gives the bound with \(L(X)^{B-1}\).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:counting}]
Take \(m_0=b+D+2\) in Subsection~\ref{ssec:blocks}. Then \(M_1\ge b+1\), and by Lemma~\ref{lem:forbidden} the blocks have one exclusion. Proposition~\ref{prop:eta} with \(\eta=1\) is the lemma; its constant depends only on \(s\), \(R\) and \(b\).
\end{proof}

The denominator \(\log(2X)\) has two sources. For \(s\ge2\) it is the harmonic mass of the forbidden primes in Lemma~\ref{lem:nosuccess}. For \(s=1\) it is the largest retained prime in Lemma~\ref{lem:few}, which is summed over all primes in its range and not divided among blocks.

\subsection{The independence of the inputs, and the case \texorpdfstring{\(d=0\)}{d=0}}\label{ssec:inputs}
\begin{lemma}\label{lem:inputs}
Let \(C\) be an \(r\times s\) matrix of algebraic numbers whose rows are linearly independent over \(\Q\), and let \(X\ge3\).
\begin{enumerate}
\item[(i)] At most \((s-1)\,X^{s-1}(1+\lfloor\log_2X\rfloor)^{s-1}\) tuples \(\tn\) of integers with \(2\le n_\ell\le X\) are multiplicatively dependent.
\item[(ii)] At every multiplicatively independent tuple, assertion~(a) of Theorem~\ref{thm:C} holds.
\item[(iii)] If \(d(C)=0\), every entry of \(C\) is rational, and at every multiplicatively independent tuple assertions~(b) and~(c) hold.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If \(\tn\) is multiplicatively dependent, there is a first \(i\) such that \(\log n_i\) is a rational combination of \(\log n_1,\ldots,\log n_{i-1}\), and \(i\ge2\) because \(n_1\ge2\). The vectors of the exponents of the primes in \(n_1,\ldots,n_{i-1}\) span a rational space of dimension \(i-1\) that contains the vector of \(n_i\). Some \(i-1\) primes give coordinates whose projection is injective on this space, so \(n_i\) is determined by its exponents at these primes, and each exponent is between \(0\) and \(\lfloor\log_2X\rfloor\). So for given \(n_1,\ldots,n_{i-1}\) there are at most \((1+\lfloor\log_2X\rfloor)^{i-1}\) possible \(n_i\). Summing over \(i\) gives (i).

(ii) At a multiplicatively independent tuple the \(\log n_\ell\) are linearly independent over \(\Q\), hence over \(k\) by Theorem~\ref{thm:Baker}. A rational relation \(\sum_aq_az_a=0\) then gives \(\sum_aq_ac_{a\ell}=0\) for every \(\ell\), so all \(q_a\) are zero.

(iii) If \(d(C)=0\), there is \(S\le M\) with \(t-\dim_\Q S+e(S)=0\). Then \(S=M\) and \(e(M)=0\), so every \(\pi_\ell\) vanishes on \(M\), \(M=0\), and every entry of \(C\) is rational. Then every \(e^{z_a}\) is algebraic, and (c) is empty. By (ii), each \(z_a\) is a nonzero logarithm of an algebraic number, so it is transcendental by Theorem~\ref{thm:HL}, which is (b). No determinant is counted in this case.
\end{proof}

For \(s\ge2\), Pappalardi, Sha, Shparlinski and Stewart \cite[preprint, Theorem~1.1, (1.7), p.~4]{PappalardiEtAl2018} give \(O_s(X^{s-1})\) for the number of multiplicatively dependent ordered \(s\)-tuples of nonzero rational integers of height at most \(X\). Restricting to \([2,X]^s\) gives proportion \(O_s(1/X)\). For \(s=1\) this box contains no dependent tuple.

\subsection{Several exclusions}\label{ssec:exclusions}
\begin{proposition}\label{prop:exclusions}
In the setting of Lemma~\ref{lem:counting}, let \(\eta\) be an integer with \(1\le\eta\le s\), and suppose that for every set \(J\) of \(s-\eta+1\) indices \(\ell\) and any \(b+1\) distinct primes \(p_0,\ldots,p_b\le T\) the space \(\sum_{\ell\in J}\Span_F\{A_\ell(p_i)-A_\ell(p_0):1\le i\le b\}\) contains an invertible matrix. Then the number of singular tuples \(\tn\) with \(1\le n_\ell\le X\) for all \(\ell\) is at most
\begin{equation}\label{eq:exclusions}
 K\,X^s\,\frac{L(X)^B}{\log(2X)^\eta},\qquad K=K(s,R,b).
\end{equation}
\end{proposition}

\begin{proof}
Take \(m_0=b+D+2\). Let \(W\) be a subspace on which the determinant vanishes and \(\mathcal C\) a block. If \(V_{\mathcal C,\ell}\subset W\) for more than \(s-\eta\) indices \(\ell\), then \(W\) contains \(\sum_{\ell\in J}V_{\mathcal C,\ell}\) for a set \(J\) of \(s-\eta+1\) indices, and with it an invertible matrix, as in the proof of Lemma~\ref{lem:forbidden}. So the blocks have \(\eta\) exclusions, and Proposition~\ref{prop:eta} applies.
\end{proof}

For a set \(J\) of columns let \(C_J\) be the matrix formed by the columns of \(C\) in \(J\), let \(M_J\subset(k/\Q)^J\) be the span of the classes of its rows, which need not be independent, and put \(d(C_J)=d(M_J)\).

\begin{proposition}\label{prop:exclusionsC}
Let \(C\), \(d=d(C)\ge1\) and \(a\) be as in Proposition~\ref{prop:passage}, and let \(\eta\) be an integer with \(1\le\eta\le s\). Suppose that for every set \(J\) of \(s-\eta+1\) columns, \(d(C_J)\ge d\) and the row \(a\) of \(C_J\) is not zero. Then, for every \(X\ge3\), the number of tuples \(\tn\) with \(1\le n_\ell\le X\) at which \(\trdeg_kk(z_a,e^{z_1},\ldots,e^{z_r})<1+d\) is at most \(K\,X^s\,L(X)^B/\log(2X)^\eta\), where \(B=d(d+1)^2\) and \(K\) depends only on \(r\) and \(s\).
\end{proposition}

\begin{proof}
Take \(b\) to be the maximum of the right sides of \eqref{eq:cutoff} for the triples \((\#J,\allowbreak\dim_\Q M_J,\allowbreak d(C_J))\) and for \((s,t,d)\); these numbers are bounded in terms of \(r\) and \(s\). In the proof of Proposition~\ref{prop:passage}, fix a set \(J\) and distinct primes \(p_0,\ldots,p_b\). Choose integer combinations \(\gamma'_{j'}=\sum_jq_{j'j}\gamma_j\) such that the classes of their restrictions to \(J\) form a basis of \(M_J\). Proposition~\ref{prop:rank}, for \(M_J\), these restrictions, the restriction of \(c\) to \(J\) and the same logarithms \(x_i=\log(p_i/p_0)\), gives a span of dimension at least \(1+d(C_J)\ge R\). Its forms are obtained from \(dz_\tau\) and from the combinations \(\sum_jq_{j'j}\omega_j\) by putting \(\tau_{\ell i}=0\) for \(\ell\notin J\); the elements \(\exp(\gamma'_{j'\ell}x_i)\) are products of integer powers of the \(U_{j\ell i}\). So there are rational numbers \(v_{\ell i}\), \(\ell\in J\), such that \(\sum_{\ell\in J}\sum_iv_{\ell i}(\alpha_\ell(p_i)-\alpha_\ell(p_0))\) has rank at least \(R\). Add one such witness for each \(J\) and each set of primes to the witnesses of that proof, and choose \(\lambda\) and \(\mu\) for all of them. The resulting matrices satisfy the hypothesis of Proposition~\ref{prop:exclusions}, and (ii) of Proposition~\ref{prop:passage} gives the conclusion.
\end{proof}

For example, if all the columns of \(C\) are equal, then \(d(C_J)=d(C)\) for every nonempty \(J\), and \(\eta=s\) is allowed. Proposition~\ref{prop:exclusionsC} does not assert that \(\eta\) is the best exponent of \(\log(2X)\) for a given matrix.

\section{Proofs of Theorems B and C}\label{sec:proofs}

Theorem~\ref{thm:C} follows from Proposition~\ref{prop:passage}, Lemma~\ref{lem:counting} and Lemma~\ref{lem:inputs}, and in one case from Theorem~\ref{thm:A}. Theorem~\ref{thm:B} is a case of Theorem~\ref{thm:C}.

\begin{proof}[Proof of Theorem~\ref{thm:C}]
The space \(M\) is spanned by the classes of the \(r\) rows, so \(t\le r\), and \(d\le t\) by \eqref{eq:dbounds}. For the cases \(d\ge1\), choose \(b\) to be the largest right side of \eqref{eq:cutoff} with \(t,d\) replaced by integers \(t',d'\) satisfying \(1\le d'\le t'\le r\). This choice depends only on \(r,s\) and meets the cutoff for every such \(C\). Since \(R=1+d\le r+1\), the constants of Lemma~\ref{lem:counting} used below are bounded in terms of \(r,s\). Note also that \(\lfloor X\rfloor-1\ge X/3\) for \(X\ge3\).

By Lemma~\ref{lem:inputs}, assertion~(a) holds outside a set of at most \((s-1)X^{s-1}(1+\lfloor\log_2X\rfloor)^{s-1}\) tuples, and if \(d=0\) the same is true of (b) and (c). This proves the theorem when \(d=0\).

Let \(d\ge1\), and put \(R=1+d\), so that \(B=d(d+1)^2=(R-1)R^2\). For each row \(a\), Proposition~\ref{prop:passage} gives matrices \(A_\ell(p)\) that satisfy the finite condition for \(b\), and at every tuple that is not singular for them, (b) holds for the row \(a\) and (c) holds. By Lemma~\ref{lem:counting} the singular tuples with entries up to \(X\) number at most \(K_{r,s}\,X^sL(X)^B/\log(2X)\), for each of the \(r\) rows. Together with the bound for the multiplicatively dependent tuples, which is at most \(K_sX^s/\log(2X)\), this gives the first case of the theorem. If \(s=1\), no integer \(n\ge2\) is multiplicatively dependent, and Lemma~\ref{lem:counting} has \(L(X)^{B-1}\); this gives the second case, for \(d\ge2\). The field \(F\) and the matrices depend on \(X\); the constants of Lemma~\ref{lem:counting} do not.

Let \(s=1\) and \(d=1\). Then \(t=1\): the classes of the entries \(c_1,\ldots,c_r\) of the column \(C\) span a line in \(k/\Q\). Let \(\beta\in k\) represent a generator of this line; it is irrational, and \(c_a=q_a\beta+\varrho_a\) with rational \(q_a\) and \(\varrho_a\), where some \(q_a\) is not zero. Let \(n\ge2\). Each \(c_a\) is a nonzero algebraic number, so \(k(z_a)=k(\log n)\). If \(N\) is a positive integer with all \(Nq_a\) and \(N\varrho_a\) in \(\Z\), then \((e^{z_a})^N=(n^\beta)^{Nq_a}n^{N\varrho_a}\). So the fields \(k(e^{z_1},\ldots,e^{z_r})\) and \(k(n^\beta)\) have the same algebraic closure. Hence (c) holds for every \(n\) by Theorem~\ref{thm:GS}, (a) holds for every \(n\) by Lemma~\ref{lem:inputs}, and (b) fails exactly when \(n\) is exceptional for \(\beta\). Theorem~\ref{thm:A} gives the third case.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Let \(C\) be the column with entries \(1,\gamma_1,\ldots,\gamma_{r-1}\). Its rows, which are numbers, are linearly independent over \(\Q\), and the classes of \(\gamma_1,\ldots,\gamma_{r-1}\) are linearly independent in \(k/\Q\). So \(t=r-1\), and \(d=t\ge2\) because \(s=1\). Here \(z_1=\log n\) and \(e^{z_1}=n\), and the other exponentials are \(n^{\gamma_1},\ldots,n^{\gamma_{r-1}}\). Assertion~(b) for \(a=1\) says that \(k(\log n,n^{\gamma_1},\ldots,n^{\gamma_{r-1}})\) has transcendence degree at least \(r\), that is, that these \(r\) numbers are algebraically independent. The second case of Theorem~\ref{thm:C} bounds the number of \(n\le X\) for which this fails by \(K_r\,(\lfloor X\rfloor-1)\,L(X)^{B-1}/\log(2X)\).
\end{proof}

\section{Limits of the rank bounds used in the proof}\label{sec:models}

A \emph{realization} consists of a field \(\mathcal F\) of characteristic zero that contains \(k\), an element \(x_p\in\mathcal F\) for each prime \(p\), called a \emph{label}, and a homomorphism \(E\) from the additive group \(\sum_pk\,x_p\subset\mathcal F\) to the multiplicative group of \(\mathcal F\), with the following properties.
\begin{enumerate}
\item[(R1)] \(E(x_p)=p\) for every prime \(p\), and \(1\) and the labels are linearly independent over \(k\).
\item[(R2)] For every nonzero \(w\) in the \(\Q\)-span of the labels and every algebraic irrational number \(\gamma\), both \(w\) and \(E(\gamma w)\) are transcendental over \(k\).
\item[(R3)] Let \(q\ge1\) and \(n\ge q(q+1)\), let \(y_1,\ldots,y_n\) be \(\Q\)-linearly independent elements of the \(\Q\)-span of the labels, and let \(\delta_1,\ldots,\delta_q\in k\) be such that \(1,\delta_1,\ldots,\delta_q\) are linearly independent over \(\Q\). Then the two inequalities \eqref{eq:rectangle} hold with \(E(\delta_jy_i)\) in place of \(e^{\delta_jy_i}\).
\end{enumerate}
For a positive integer \(n\) put \(x(n)=\sum_p\ord_p(n)\,x_p\), so that \(E(x(n))=n\). For a matrix \(C\) as in Theorem~\ref{thm:C} and a tuple \(\tn\), the \emph{inputs} of the realization are \(z_a=\sum_\ell c_{a\ell}\,x(n_\ell)\), \(1\le a\le r\).

With \(\mathcal F=\C\) and \(x_p=\log p\), the restriction of the complex exponential to \(\sum_pk\,x_p\) gives a realization. The identity \(e^{\log p}=p\) gives the normalization in (R1). Unique factorisation and Theorem~\ref{thm:Baker} give its linear independence assertion. Theorems~\ref{thm:HL} and~\ref{thm:GS} give (R2), and Proposition~\ref{prop:rectangle} gives (R3). For two independent rational combinations of the prime labels, the case \(q=1\), \(n=2\) of (R3) gives the four-number bound of Theorem~\ref{thm:W}.

\begin{proposition}\label{prop:model}
For every matrix \(C\) as in Theorem~\ref{thm:C} there is a realization in which, at every tuple \(\tn\) of positive integers,
\begin{align*}
 \trdeg_kk\bigl(z_1,\ldots,z_r,E(z_1),\ldots,E(z_r)\bigr)&\le1+d(C),\\
 \trdeg_kk\bigl(E(z_1),\ldots,E(z_r)\bigr)&\le d(C).
\end{align*}
In this realization, for every nonzero \(w\) in the \(\Q\)-span of the labels and all \(\delta_1,\ldots,\delta_q\in k\) with \(1,\delta_1,\ldots,\delta_q\) linearly independent over \(\Q\), the \(q+1\) elements \(w,E(\delta_1w),\ldots,E(\delta_qw)\) are algebraically independent.
\end{proposition}

Proposition~\ref{prop:model} gives a realization in which the degrees in assertions~(b) and~(c) of Theorem~\ref{thm:C} are at most \(1+d(C)\) and \(d(C)\), respectively, at every tuple. When \(d(C)<r-1\), even the joint degree of all the inputs and their images is smaller than \(r\) at every tuple of this realization.

For the converse, fix a realization, suppose \(d=d(C)>0\), and fix an input row. Given \(b+1\) distinct primes with \(b\) as in \eqref{eq:cutoff}, use \(x_i=x_{p_i}-x_{p_0}\) in the argument of Proposition~\ref{prop:rank} and put \(U_{j\ell i}=E(\gamma_{j\ell}x_i)\). The \(x_i\) are rationally independent by (R1), and (R2) gives \(dx_1\ne0\) over \(k\). The homomorphism law gives the integer monomial formula for \(E(\delta_m y_i)\) in that argument. The \(y_i\) are independent rational combinations of the labels, so (R3) supplies both rectangle inequalities. The differential argument therefore gives the same generic rank bound \(1+d\).

For fixed \(X\), work over the field generated over \(k\) by the labels and their required values through the cutoff \(T\) of Subsection~\ref{ssec:statement}. Lemma~\ref{lem:relative}(b) preserves the rank on passing to this common field. For each of the finitely many prime sets, a rational specialization keeps a minor of order \(1+d\) nonzero. The input differential and the logarithmic differentials of the basis outputs are additive in the prime valuations. As in Proposition~\ref{prop:passage}, one pair of linear maps keeps the compressed determinant nonzero at every chosen specialization, giving the finite condition of Lemma~\ref{lem:counting}. At a nonsingular tuple the selected input and the basis outputs thus have degree at least \(1+d\). Clearing denominators as in Lemma~\ref{lem:rows} transfers this bound to the original outputs, since \(E(qx(n))\) is algebraic for every \(q\in\Q\) by (R1). Lemma~\ref{lem:counting} gives an exceptional proportion tending to zero, also when \(s=d=1\). Taking the union over the finitely many rows gives the simultaneous bounds. If \(d\ge r-1\), the joint degree is therefore at least \(1+d\ge r\) at almost every tuple.

At a multiplicatively independent tuple the prime valuation vectors are linearly independent over \(k\). Hence (R1) and rational independence of the rows give rational independence of the inputs. Such tuples have density one by Lemma~\ref{lem:inputs}(i). If \(d=0\) and \(d\ge r-1\), then \(r=1\). The coefficients are rational, and at a multiplicatively independent tuple the single input is a nonzero rational combination of the labels, hence transcendental by (R2). Consequently \(d(C)\ge r-1\) is exactly the condition under which every realization satisfies Schanuel's inequality at almost every tuple. The upper bounds of Proposition~\ref{prop:model} concern the realization constructed there.

The labels are powers of one indeterminate, so all the inputs lie in a field of transcendence degree one. Choose \(S\) attaining the minimum in \eqref{eq:dC} and a basis of \(k/\Q\) adapted to \(I(S)\). For each basis representative \(\lambda\) there is one further parameter \(u_\lambda\), and \(E(\lambda x_p)\) is a function of that parameter alone. The output combinations belonging to a basis of \(S\) are then algebraic over the field generated over \(k\) by the \(e(S)\) parameters for \(I(S)\).

\begin{proof}
Choose a subspace \(S\) of \(M\) with \(t-\dim_\Q S+e(S)=d(C)\), and put \(h=\dim_\Q S\). Choose a set \(\Lambda\subset k\) whose classes form a basis of \(k/\Q\) and such that the classes of a subset \(\Lambda_S\) of \(e(S)\) elements form a basis of \(I(S)\). Then \(1\) and the elements of \(\Lambda\) form a basis of \(k\) over \(\Q\). Let \(\Theta\) and \(u_\lambda\), \(\lambda\in\Lambda\), be complex numbers that are algebraically independent over \(k\), let \(p_1,p_2,\ldots\) be the primes, and let \(a_1,a_2,\ldots\) be distinct rational numbers. Take \(\mathcal F=\C\) and
\[
 x_{p_j}=\Theta^{3^j},\qquad E(x_{p_j})=p_j,\qquad E(\lambda\,x_{p_j})=u_\lambda-a_j\quad(\lambda\in\Lambda).
\]

The elements \(\mu\,x_{p_j}\), with \(\mu\) equal to \(1\) or in \(\Lambda\) and \(j\ge1\), are linearly independent over \(\Q\), because the powers \(\Theta^{3^j}\) are linearly independent over \(k\). They form a basis of the \(\Q\)-vector space \(\sum_pk\,x_p\). For each of them fix a complex logarithm of the value assigned to it, real for \(\mu=1\); the values are not zero. Define \(E\) at a rational combination of the basis elements as the exponential of the same combination of these logarithms. This is a homomorphism with the displayed values. Only this homomorphism is used, not the exponential function at other complex numbers. Since \(1,\Theta^3,\Theta^9,\ldots\) are linearly independent over \(k\), (R1) holds.

Let \(w=\sum_jv_jx_{p_j}\) be a nonzero rational combination of the labels, and let \(N\) be a positive integer with all \(Nv_j\in\Z\). For \(\lambda\in\Lambda\),
\[
 E(\lambda w)^N=\prod_j(u_\lambda-a_j)^{Nv_j}
\]
is a rational function of \(u_\lambda\) that is not constant, because the \(a_j\) are distinct and some \(v_j\) is not zero. So \(E(\lambda w)\) is algebraic over \(k(u_\lambda)\) and transcendental over \(k\), and the elements \(E(\lambda w)\), \(\lambda\in\Lambda\), are algebraically independent over \(k\).

Let \(\delta\in k\), and write \(\delta=\varrho+\sum_\lambda q_\lambda\lambda\) with rational \(\varrho\) and \(q_\lambda\). Let \(N\) be a positive integer with all \(Nq_\lambda\in\Z\). Since \(E\) is a homomorphism, \(E(\delta w)^N=E(N\varrho\,w)\prod_\lambda E(\lambda w)^{Nq_\lambda}\), and \(E(N\varrho\,w)=\prod_jp_j^{N\varrho v_j}\) is an algebraic number. If \(1,\delta_1,\ldots,\delta_q\) are linearly independent over \(\Q\), the vectors \((q_\lambda)_\lambda\) that belong to \(\delta_1,\ldots,\delta_q\) are linearly independent. Products of integer powers of algebraically independent elements with linearly independent exponent vectors are algebraically independent, because monomials with distinct exponent vectors are linearly independent \cite[Ch.~VIII, \S1, p.~355]{LangAlgebra}. So \(E(\delta_1w),\ldots,E(\delta_qw)\) are algebraically independent over \(k\). They are algebraic over \(k(u_\lambda:\lambda\in\Lambda)\), and \(w\) is a polynomial in \(\Theta\) that is not constant. This proves the last assertion of the proposition.

The last assertion gives (R2), by taking \(q=1\), and it gives (R3): the elements \(E(\delta_jy_1)\) alone have transcendence degree \(q\), and \(q+1\) together with \(y_1\).

It remains to bound the transcendence degrees at a tuple \(\tn\). Choose \(\gamma_1,\ldots,\gamma_t\) as in Lemma~\ref{lem:rows} such that the classes of \(\gamma_1,\ldots,\gamma_h\) form a basis of \(S\). The proof of that lemma uses only that the exponential turns sums into products and takes algebraic values at the rational multiples of the \(\log n_\ell\). Both hold for \(E\) and the \(x(n_\ell)\), so the field generated by the \(E(z_a)\) has the same algebraic closure as the field generated by the \(E(\sum_\ell\gamma_{j\ell}x(n_\ell))\), \(1\le j\le t\). For \(j\le h\) every coordinate \(\gamma_{j\ell}\) has its class in \(I(S)\), so it is a rational combination of \(1\) and of the elements of \(\Lambda_S\). For \(\lambda\in\Lambda_S\), \(E(\lambda\,x(n_\ell))=\prod_i(u_\lambda-a_i)^{\ord_{p_i}(n_\ell)}\) lies in \(k(u_\lambda)\). So for \(j\le h\) the element \(E(\sum_\ell\gamma_{j\ell}x(n_\ell))\) is algebraic over \(k(u_\lambda:\lambda\in\Lambda_S)\), a field of transcendence degree \(e(S)\). The other \(t-h\) elements add at most \(t-h\) \cite[Ch.~VIII, \S1, Theorem~1.1, p.~356]{LangAlgebra}. Hence the \(E(z_a)\) generate a field of transcendence degree at most \(e(S)+t-h=d(C)\). Every input \(z_a\) lies in \(k(\Theta)\), which adds at most one.
\end{proof}

\begin{remark}\label{rem:conjugation}
The realization of Proposition~\ref{prop:model} can be chosen so that, in addition, the labels are real and \(E(\overline\delta\,w)\) is the complex conjugate of \(E(\delta w)\) for all \(\delta\in k\) and all \(w\) in the \(\Q\)-span of the labels, as for the complex exponential and the logarithms of the primes. Complex conjugation acts on \(k/\Q\). Take \(\Theta\) real. Choose a basis of \(I(S)\cap\overline{I(S)}\) formed of classes that conjugation fixes or sends to their negatives, complete it to a basis of \(I(S)\), adjoin the conjugates of the added classes, and complete the result to a basis of \(k/\Q\) formed of classes of these two kinds and of pairs exchanged by conjugation. A class fixed by conjugation has a real representative, a class sent to its negative has a purely imaginary one, and for an exchanged pair take conjugate representatives. For a real \(\lambda\) take \(u_\lambda\) real with \(u_\lambda>2\), and take the \(a_j\) distinct with \(0<a_j<1\). For a purely imaginary \(\lambda\) take \(u_\lambda\) real and \(E(\lambda\,x_{p_j})=(u_\lambda-a_j-i)/(u_\lambda-a_j+i)\), of absolute value one. For each exchanged pair choose one representative \(\lambda\) and put \(u_\lambda=b_\lambda+i c_\lambda\), \(u_{\overline\lambda}=b_\lambda-i c_\lambda\), with \(b_\lambda,c_\lambda\) real. Choose \(\Theta\), the real parameters for the fixed and negated classes, and these two real parameters for each exchanged pair jointly algebraically independent over \(k\). The change from \((b_\lambda,c_\lambda)\) to \((u_\lambda,u_{\overline\lambda})\) is invertible over \(k\), so the required algebraic independence holds. Use real logarithms for positive real values, purely imaginary logarithms for the unit-modulus values assigned to purely imaginary representatives, and conjugate logarithms on exchanged pairs. The elements of \(\Lambda_S\) still carry \(e(S)\) parameters, the rational functions that occur have distinct zeros or poles for distinct \(j\), and the proof above applies. For \(\delta=i\) this gives \(|E(i\,w)|=1\).
\end{remark}

\begin{proposition}\label{prop:twoclass}
Let \(\beta\) be an algebraic irrational number, and let the set of primes be divided into two nonempty classes \(\mathcal A\) and \(\mathcal B\). There is a realization, with labels that are positive real numbers, with the following properties.
\begin{enumerate}
\item[(i)] Any two \(\Q\)-linearly independent elements of the \(\Q\)-span of the labels are algebraically independent over \(k\).
\item[(ii)] \(x(pp')=(p+p')\,E(\beta\,x(pp'))\) for all \(p\in\mathcal A\) and \(p'\in\mathcal B\).
\item[(iii)] For an integer \(n\ge2\), the elements \(x(n)\) and \(E(\beta\,x(n))\) are algebraically dependent exactly when \(n=p^a\) or \(n=(pp')^a\) for some \(p\in\mathcal A\), \(p'\in\mathcal B\) and integer \(a\ge1\); no power of a prime of \(\mathcal B\) has this property.
\end{enumerate}
\end{proposition}

\begin{proof}
Let \(G\) and \(\vartheta\) be positive real numbers that are algebraically independent over \(k\), with \(\vartheta<1\), and put \(L=k(G,\vartheta)\). In this proof \(p\) denotes a prime of \(\mathcal A\), \(p'\) a prime of \(\mathcal B\), and \(\ell\) an arbitrary prime. Put
\[
 x_p=\frac{G}{p-\vartheta},\qquad Y_p=\frac{G}{p-\vartheta},\qquad x_{p'}=\frac{G}{p'+\vartheta},\qquad Y_{p'}=\frac{1}{p'+\vartheta}.
\]
These are positive real numbers. Since \(\vartheta\) is transcendental over \(k\), the field \(k(\vartheta)\) is the field of rational functions in \(\vartheta\), and orders of zeros and poles at points of \(k\) and at infinity are those of rational functions.

A rational combination \(w=\sum_\ell v_\ell x_\ell\) of the labels, the sum being over finitely many primes \(\ell\), is \(w=G\,R(\vartheta)\) with
\[
 R(\vartheta)=\sum_{p}\frac{v_p}{p-\vartheta}+\sum_{p'}\frac{v_{p'}}{p'+\vartheta}.
\]
The points \(p\) and \(-p'\) are pairwise distinct, and \(R\) has at each of them at most a simple pole, with residue \(-v_p\) at \(p\) and \(v_{p'}\) at \(-p'\). So \(R\) determines the coefficients, and the same holds with coefficients in \(k\). If \(c_0+\sum_\ell c_\ell x_\ell=0\) with \(c_0,c_\ell\in k\), then \(c_0=0\) and the corresponding rational function is zero, because \(G\) is transcendental over \(k(\vartheta)\); hence every \(c_\ell\) is zero. So \(1\) and the labels are linearly independent over \(k\). Let \(w_1=G\,R_1(\vartheta)\) and \(w_2=G\,R_2(\vartheta)\) be \(\Q\)-linearly independent elements of the \(\Q\)-span of the labels. If \(R_1=cR_2\) with \(c\in k\), comparison of the residues at a pole of \(R_2\) shows that \(c\) is rational, and then the coefficients of \(w_1\) are \(c\) times those of \(w_2\), which is excluded. So \(w_1/w_2=R_1/R_2\) is a rational function of \(\vartheta\) that is not constant, \(\vartheta\) is algebraic over \(k(w_1/w_2)\), and \(G=w_1/R_1(\vartheta)\) is algebraic over \(k(w_1,w_2)\). Thus \(L\) is algebraic over \(k(w_1,w_2)\). Since \(L\) has transcendence degree two over \(k\), the elements \(w_1,w_2\) are algebraically independent. This is~(i), once the realization is defined.

Let \((v_\ell)\) be a family of rational numbers, indexed by the primes, with finitely many nonzero terms and not all zero, and let \(N\) be a positive integer with all \(Nv_\ell\in\Z\). Then
\begin{equation}\label{eq:Ymonomial}
 \prod_\ell Y_\ell^{Nv_\ell}=G^{N\sum_pv_p}\prod_p(p-\vartheta)^{-Nv_p}\prod_{p'}(p'+\vartheta)^{-Nv_{p'}}
\end{equation}
is an element of \(L\) that is not in \(k\): as a rational function of \(\vartheta\) over \(k(G)\) it has the order \(-Nv_\ell\ne0\) at \(\vartheta=p\) or \(\vartheta=-p'\) for a prime \(\ell\) with \(v_\ell\ne0\). Since \(k\) is algebraically closed in \(L\), it is transcendental over \(k\).

Let \(\Lambda\subset k\) be such that \(1\), \(\beta\) and the elements of \(\Lambda\) form a basis of \(k\) over \(\Q\), and let \(U_{\lambda,\ell}\), for \(\lambda\in\Lambda\) and the primes \(\ell\), be positive real numbers that are algebraically independent over \(L\). The elements \(\mu\,x_\ell\), with \(\mu\) equal to \(1\) or \(\beta\) or in \(\Lambda\) and \(\ell\) a prime, form a basis of the \(\Q\)-vector space \(\sum_\ell k\,x_\ell\), because the labels are linearly independent over \(k\). Take \(\mathcal F=\C\) and
\[
 E(x_\ell)=\ell,\qquad E(\beta\,x_\ell)=Y_\ell,\qquad E(\lambda\,x_\ell)=U_{\lambda,\ell}\quad(\lambda\in\Lambda),
\]
and extend \(E\) to a homomorphism by the real logarithms of these positive values, as in the proof of Proposition~\ref{prop:model}. Then (R1) holds.

Let \(w=\sum_\ell v_\ell x_\ell\ne0\) be in the \(\Q\)-span of the labels; it is transcendental over \(k\), being \(G\,R(\vartheta)\) with \(R\ne0\). Let \(\gamma\) be an algebraic irrational number, and write \(\gamma=\varrho_0+\varrho_1\beta+\sum_\lambda q_\lambda\lambda\) with rational coefficients. Let \(N\) be a positive integer such that all the exponents below are integers. Then
\begin{equation}\label{eq:Egamma}
 E(\gamma w)^N=\prod_\ell\ell^{N\varrho_0v_\ell}\cdot\prod_\ell Y_\ell^{N\varrho_1v_\ell}\cdot\prod_{\lambda,\ell}U_{\lambda,\ell}^{Nq_\lambda v_\ell}.
\end{equation}
The first factor is a positive rational number, and the second belongs to \(L^\times\). If some \(q_\lambda\) is not zero, the third factor is a product of integer powers of the \(U_{\lambda,\ell}\) with exponents not all zero, so \(E(\gamma w)\) is transcendental over \(L\). Otherwise \(\varrho_1\ne0\), the third factor is \(1\), and the second factor is transcendental over \(k\) by \eqref{eq:Ymonomial}. In both cases \(E(\gamma w)\) is transcendental over \(k\). This is (R2).

For (R3), let \(q\ge1\) and \(n\ge q(q+1)\), let \(y_1,\ldots,y_n\) be \(\Q\)-linearly independent elements of the \(\Q\)-span of the labels, and let \(\delta_1,\ldots,\delta_q\in k\) be such that \(1,\delta_1,\ldots,\delta_q\) are linearly independent over \(\Q\). Write \(\delta_j=\varrho_{j0}+\varrho_{j1}\beta+\sum_\lambda q_{j\lambda}\lambda\) with rational coefficients. The \(q\) vectors \((\varrho_{j1},(q_{j\lambda})_\lambda)\) are linearly independent over \(\Q\), so the vectors \((q_{j\lambda})_\lambda\) have rank \(q\) or \(q-1\); call it \(d'\). Replacing \(\delta_1,\ldots,\delta_q\) by another basis of their \(\Q\)-span replaces each \(E(\delta_jy_i)\) by an element whose positive integer power is a product of integer powers of the \(E(\delta_my_i)\), \(1\le m\le q\), and conversely; this does not change the algebraic closures of the two fields in \eqref{eq:rectangle}. So we may suppose that the vectors \((q_{j\lambda})_\lambda\) with \(j\le d'\) are linearly independent and, if \(d'=q-1\), that \(q_{q\lambda}=0\) for every \(\lambda\); then \(\delta_q=\varrho_{q0}+\varrho_{q1}\beta\) with \(\varrho_{q1}\ne0\). Write \(y_1=\sum_\ell v_\ell x_\ell\). Choose one positive integer \(N\) clearing the exponents in \eqref{eq:Egamma} for \(w=y_1\) and all \(\gamma=\delta_j\). For \(j\le d'\), \(E(\delta_jy_1)^N\) is a nonzero element of \(L\) times \(\prod_{\lambda,\ell}U_{\lambda,\ell}^{Nq_{j\lambda}v_\ell}\). The exponent vectors \((q_{j\lambda}v_\ell)_{\lambda,\ell}\), \(j\le d'\), are linearly independent, because \((v_\ell)\ne0\). Products of integer powers of algebraically independent elements with linearly independent exponent vectors are algebraically independent, as in the proof of Proposition~\ref{prop:model}. Hence \(E(\delta_1y_1),\ldots,E(\delta_{d'}y_1)\) are algebraically independent over the algebraic closure \(\overline L\) of \(L\). If \(d'=q\), this gives the first inequality of \eqref{eq:rectangle}. If \(d'=q-1\), the element \(E(\delta_qy_1)\) has \(N\)th power in \(L^\times\) by \eqref{eq:Egamma} and is transcendental over \(k\) by (R2), and together with the \(q-1\) elements that are algebraically independent over \(\overline L\) it gives transcendence degree at least \(q\). For the second inequality, \(n\ge2\); by~(i) the elements \(y_1,y_2\) are algebraically independent over \(k\) and \(L\) is algebraic over \(k(y_1,y_2)\), so \(y_1\), \(y_2\) and \(E(\delta_1y_1),\ldots,E(\delta_{d'}y_1)\) generate a field of transcendence degree \(2+d'\ge q+1\). So (R3) holds, and we have a realization.

For \(p\in\mathcal A\) and \(p'\in\mathcal B\),
\[
 x(pp')=x_p+x_{p'}=\frac{G\,(p+p')}{(p-\vartheta)(p'+\vartheta)}=(p+p')\,Y_pY_{p'}=(p+p')\,E(\beta\,x(pp')).
\]
This is~(ii).

Let \(n\ge2\) be an integer, write \(v_\ell=\ord_\ell(n)\), and put \(a=\sum_pv_p\), the sum being over the primes of \(\mathcal A\). With \(R\) as above for these \(v_\ell\), and
\[
 S(\vartheta)=\prod_p(p-\vartheta)^{-v_p}\prod_{p'}(p'+\vartheta)^{-v_{p'}},
\]
we have \(x(n)=G\,R(\vartheta)\) and \(E(\beta\,x(n))=G^a\,S(\vartheta)\). The field \(k(x(n),E(\beta\,x(n)))\) contains \(S/R^a=E(\beta\,x(n))/x(n)^a\), a rational function of \(\vartheta\). If it is not constant, then \(\vartheta\) is algebraic over that field, and so is \(G=x(n)/R(\vartheta)\); the field then has transcendence degree two, and the two elements are algebraically independent. This is the case when \(a=0\), because then \(S/R^a=S\) has a pole at \(-p'\) for a prime \(p'\) that divides \(n\). If \(a\ge1\) and \(S/R^a\) is a constant \(c\), then \(E(\beta\,x(n))=c\,x(n)^a\), and the two elements are algebraically dependent.

It remains to find the \(n\) with \(a\ge1\) for which \(S/R^a\) is constant. Let \(\ell\) be a prime that divides \(n\). At the corresponding point, \(p\) or \(-p'\), the function \(S\) has a pole of order \(v_\ell\) and \(R\) has a simple pole, so \(S/R^a\) has order \(a-v_\ell\) there. If \(S/R^a\) is constant, then \(v_\ell=a\) for every prime \(\ell\) that divides \(n\). Then \(a=\sum_pv_p\) shows that exactly one prime \(p\) of \(\mathcal A\) divides \(n\). Let \(p'_1,\ldots,p'_t\) be the primes of \(\mathcal B\) that divide \(n\), so that
\[
 R=\frac{a}{p-\vartheta}+\sum_{i=1}^t\frac{a}{p'_i+\vartheta},\qquad S=(p-\vartheta)^{-a}\prod_{i=1}^t(p'_i+\vartheta)^{-a}.
\]
If \(t\ge2\), then \(\vartheta R\) tends to \(a(t-1)\ne0\) and \(\vartheta^{a(t+1)}S\) tends to \((-1)^a\) as \(\vartheta\) tends to infinity, so \(S/R^a\) has a zero of order \(at\) at infinity and is not constant. If \(t=0\), then \(S/R^a=a^{-a}\). If \(t=1\), then \(R=a(p+p'_1)(p-\vartheta)^{-1}(p'_1+\vartheta)^{-1}\) and \(S/R^a=(a(p+p'_1))^{-a}\). So \(S/R^a\) is constant exactly for \(n=p^a\) and \(n=(pp')^a\). This is~(iii).
\end{proof}

\begin{corollary}\label{cor:order}
Let \(\beta\) be an algebraic irrational number. Let \(p_1<p_2<\cdots\) be the primes, and in Proposition~\ref{prop:twoclass} let \(\mathcal A\) consist of the primes \(p_j\) with \(j\) odd and \(\mathcal B\) of those with \(j\) even. There are absolute constants \(c>0\) and \(X_0\) such that, in that realization, for every \(X\ge X_0\) there are at least \(c\,X\,L(X)/\log(2X)\) integers \(2\le n\le X\) of the form \(n=pp'\), with \(p\in\mathcal A\) and \(p'\in\mathcal B\), for which \(x(n)\) and \(E(\beta\,x(n))\) are algebraically dependent.
\end{corollary}

\begin{proof}
Write \(\pi(y)\) for the number of primes up to \(y\). The binomial coefficient \(\binom{2m}{m}\) is at least \(4^m/(2m+1)\), and each prime power that divides it exactly is at most \(2m\), by the formula for the exponent of a prime in a factorial, so \(\pi(2m)\log(2m)\ge m\log4-\log(2m+1)\). Hence there are absolute constants \(c_1>0\) and \(y_1\) with \(\pi(y)\ge c_1\,y/\log y\) for \(y\ge y_1\). By Lemma~\ref{lem:primes}(i), \(\pi(y)\le\sqrt y+\sum_{\sqrt y<p\le y}\log p/\log\sqrt y\le K_1\,y/\log y\) for \(y\ge2\), with an absolute constant \(K_1\ge c_1\). Put \(K_0=4K_1/c_1\). For \(z\ge K_0^2\) we have \(\log(z/K_0)\ge\frac12\log z\), so \(\pi(z/K_0)\le2K_1z/(K_0\log z)=\frac12c_1z/\log z\), and therefore \(\pi(z)-\pi(z/K_0)\ge\frac12c_1z/\log z\) for \(z\ge z_0=\max(y_1,K_0^2)\).

Consecutive primes belong to different classes. So among the primes in an interval the numbers of those in \(\mathcal A\) and in \(\mathcal B\) differ by at most one, and the number of primes of \(\mathcal B\) in \((z/K_0,z]\) is at least \(\frac12(\pi(z)-\pi(z/K_0)-1)\), which is at least \(\frac18c_1z/\log z\) for \(z\ge z_1\), with an absolute \(z_1\ge z_0\). Also \(p_{2j-1}<p_{2j}\), so \(\sum_{p\in\mathcal A,\,p\le y}1/p\ge\sum_{p'\in\mathcal B,\,p'\le y}1/p'\), and by Lemma~\ref{lem:primes}(iv)
\[
 \sum_{p\in\mathcal A,\ p\le y}\frac1p\ \ge\ \frac12\sum_{\ell\le y}\frac1\ell\ \ge\ \frac12\log\log(2y)-\frac K2\qquad(y\ge2),
\]
where \(\ell\) runs through all the primes up to \(y\) and \(K\) is the constant of that lemma.

Let \(X\ge\max(z_1^{3/2},K_0^3)\). For a prime \(p\in\mathcal A\) with \(p\le X^{1/3}\) put \(z=X/p\ge X^{2/3}\ge z_1\). The primes \(p'\in\mathcal B\) with \(z/K_0<p'\le z\) satisfy \(pp'\le X\) and \(p'>X^{2/3}/K_0\ge X^{1/3}\ge p\), and their number is at least \(\frac18c_1(X/p)/\log X\). The integers \(pp'\) are among those counted, by Proposition~\ref{prop:twoclass}(ii), and different pairs \((p,p')\) give different integers, because \(p<p'\). Their number is therefore at least
\[
 \frac{c_1X}{8\log X}\sum_{p\in\mathcal A,\ p\le X^{1/3}}\frac1p\ \ge\ \frac{c_1X}{16\log(2X)}\bigl(\log\log(2X^{1/3})-K\bigr).
\]
Since \(2X^{1/3}\ge(3X)^{1/3}\), we have \(\log\log(2X^{1/3})\ge\log\log(3X)-\log3\), and the right side is at least \(c\,X\,L(X)/\log(2X)\) with \(c=c_1/32\) once \(\log\log(3X)\ge2K+5\).
\end{proof}

\begin{proposition}\label{prop:everyrealization}
Let \(\beta\) be an algebraic irrational number. In every realization, for every \(X\ge3\), the number of integers \(2\le n\le X\) for which \(x(n)\) and \(E(\beta\,x(n))\) are algebraically dependent is at most \(K\,X\,L(X)/\log(2X)\), where \(K\) is the absolute constant given by Proposition~\ref{prop:count}, as in the proof of Theorem~\ref{thm:A}.
\end{proposition}

\begin{proof}
For positive rational \(u\) put \(x(u)=\sum_p\ord_p(u)x_p\). Additivity of the valuations gives \(x(uv)=x(u)+x(v)\), and the homomorphism law and (R1) give \(E(x(u))=u\). Let \(a,b\) be independent rational combinations of the labels. For \(w=ha+jb\), with \(h,j\in\Q\), choose a positive integer \(N\) such that \(Nh,Nj\in\Z\). Then \(E(\beta w)^N=E(\beta a)^{Nh}E(\beta b)^{Nj}\), giving the differential identity of Lemma~\ref{lem:direction} after adjoining \(E(\beta w)\). In the proof of Proposition~\ref{prop:plane}, (R2) gives the four nonzero differentials supplied there by Theorems~\ref{thm:HL} and~\ref{thm:GS}. The second inequality of (R3), with \(q=1\), \(n=2\) and \(\delta_1=\beta\), gives the joint degree bound supplied by Theorem~\ref{thm:W}. Lemma~\ref{lem:rank} applies over \(k\), and the norm argument is an identity in the rational function field \(k(a)\). Thus the plane assertion holds for these label directions.

For multiplicatively independent positive rationals \(u,v\), their valuation vectors have rank two over \(k\), since they have a nonzero minor over \(\Q\). By (R1), \(1,x(u),x(v)\) are therefore linearly independent over \(k\). This is the inhomogeneous independence used from Theorem~\ref{thm:Baker} in Lemma~\ref{lem:stacked}. Exact and logarithmic differentials are closed over \(k\), so the same lemma applies. The prime switches, the choice of two linear forms and the determinant argument of Proposition~\ref{prop:grid} now give its grid assertion in the realization.

Put \(T=8\lceil X\rceil\) and \(F=k(x_p,E(\beta x_p):p\le T,\ p\mbox{ prime})\). As in the deduction of Theorem~\ref{thm:A}, choose two \(F\)-linear forms preserving every nonzero wedge \(d(x(n))\wedge d\log E(\beta x(n))\) for \(2\le n\le T\). This finite choice is possible over the infinite field \(F\). The two rows are additive under multiplication of the integer arguments, so the resulting matrix at \(n\) is singular exactly when \(x(n)\) and \(E(\beta x(n))\) are algebraically dependent. The grid assertion supplies the hypothesis of Proposition~\ref{prop:count}, which gives the same absolute constant \(K\) as in Theorem~\ref{thm:A}.
\end{proof}

Proposition~\ref{prop:everyrealization} and Corollary~\ref{cor:order} together give the order of the count of Theorem~\ref{thm:A} among realizations: \(K\,X\,L(X)/\log(2X)\) is an upper bound in every realization, and for every algebraic irrational \(\beta\) there is a realization in which the count is at least \(c\,X\,L(X)/\log(2X)\) for large \(X\). Neither statement gives an integer \(n\) for which \(\log n\) and \(n^\beta\) are algebraically dependent, and neither gives a lower bound for the count in Theorem~\ref{thm:A} itself. A bound of smaller order for the complex exponential would have to use a property of it that a realization need not have. Monotonicity on the real line is such a property: in the realization of Proposition~\ref{prop:twoclass} the labels of the primes of one class decrease as the prime increases, while their images \(E(x_p)=p\) increase.

For every \(s\ge1\), take \(C\) with rows \((1,0,\ldots,0)\) and \((\beta,0,\ldots,0)\). The field generated by the inputs and their images is \(k(x(n_1),E(\beta x(n_1)))\), since \(z_2=\beta z_1\) and \(E(z_1)=n_1\in k\). It has transcendence degree one for every first coordinate counted in Corollary~\ref{cor:order}. Each such coordinate gives \((\lfloor X\rfloor-1)^{s-1}\) tuples in the box \(2\le n_\ell\le X\). So in this realization, for this \(C\), the inequality of assertion~(b) of Theorem~\ref{thm:C}, with \(E\) in place of the exponential, fails for both rows at a proportion of the box that is at least \(c\,L(X)/\log(2X)\) for \(X\ge X_0\), with \(c\) and \(X_0\) as in Corollary~\ref{cor:order}.

This does not conflict with Proposition~\ref{prop:exclusionsC}: for the matrix just described its hypothesis fails when \(\eta\ge2\), because the columns after the first are zero.

\section{Seven examples}\label{sec:examples}

In each of the first six statements the integers range from \(2\) to \(X\), with \(X\ge3\), the algebraic numbers are fixed before \(X\), and \(K\) can be taken absolute throughout these six examples, since only finitely many sizes \(r,s\) occur and the bounds are uniform in \(C\). After each of these six examples we state what the theorems of Section~\ref{sec:inputs}, and the results quoted in the Introduction, give at every integer or at every multiplicatively independent tuple.

\begin{corollary}[A biquadratic field]\label{cor:biquadratic}
The number of integers \(2\le n\le X\) for which \(\log n\), \(n^{\sqrt2}\), \(n^{\sqrt3}\), \(n^{\sqrt6}\) are algebraically dependent is at most \(K\,X\,L(X)^{47}/\log(2X)\).
\end{corollary}

\begin{proof}
The numbers \(1,\sqrt2,\sqrt3,\sqrt6\) are linearly independent over \(\Q\): the field \(\Q(\sqrt2,\sqrt3)\) has automorphisms that change the signs of \(\sqrt2\) and of \(\sqrt3\) independently, and the four numbers are multiplied by four different systems of signs. For the column \(C\) with these four entries, \(M\) is spanned by the classes of \(\sqrt2,\sqrt3,\sqrt6\), and the pencil is \(u_1\) times the identity matrix of size three. So \(d=3\) and \(B=48\), and Theorem~\ref{thm:B} with \(r=4\) applies.
\end{proof}

For every \(n\ge2\), at least two of the three powers \(n^{\sqrt2},n^{\sqrt3},n^{\sqrt6}\) are algebraically independent. This follows from Corollaire~2 of \cite[p.~3]{DiazJNT1989}, quoted in the Introduction, for \(\theta=\sqrt2+\sqrt3\). Indeed \(\theta^{-1}=\sqrt3-\sqrt2\), so \(\Q(\theta)\) contains \(\sqrt2\) and \(\sqrt3\) and \(\theta\) has degree four; and \(\theta^2=5+2\sqrt6\), \(\theta^3=11\sqrt2+9\sqrt3\). The matrix that expresses the classes of \(\theta,\theta^2,\theta^3\) in the classes of \(\sqrt2,\sqrt3,\sqrt6\) has determinant \(4\). So, by Lemma~\ref{lem:rows} applied to the column with entries \(1,\theta,\theta^2,\theta^3\), the fields \(k(n^\theta,n^{\theta^2},n^{\theta^3})\) and \(k(n^{\sqrt2},n^{\sqrt3},n^{\sqrt6})\) have the same algebraic closure, and Diaz's corollary gives two algebraically independent numbers among \(n^\theta,n^{\theta^2},n^{\theta^3}\).

\begin{corollary}[Cosine and sine]\label{cor:trig}
For all integers \(2\le n\le X\) outside a set of at most \(K\,X\,L(X)/\log(2X)\) of them, with \(K\) absolute, the numbers \(\log n\) and \(\cos\log n\) are algebraically independent, the numbers \(\log n\) and \(\sin\log n\) are algebraically independent, and the polynomials \(P\in k[W,Y,Z]\) with \(P(\log n,\cos\log n,\sin\log n)=0\) are exactly the multiples of \(Y^2+Z^2-1\).
\end{corollary}

\begin{proof}
For the column with entries \(1\) and \(i\), the space \(M\) is spanned by the class of \(i\), the pencil is the \(1\times1\) matrix \((u_1)\), and \(d=1\). By Theorem~\ref{thm:A} with \(\beta=i\), outside a set of the stated size the numbers \(\log n\) and \(U=n^i\) are algebraically independent. Now \(\cos\log n=(U+U^{-1})/2\) and \(\sin\log n=(U-U^{-1})/(2i)\). Let \(V\) be an indeterminate. Sending \(V\) to \(Y+iZ\) and \(V^{-1}\) to \(Y-iZ\) identifies \(k[W,V,V^{-1}]\) with \(k[W,Y,Z]/(Y^2+Z^2-1)\). Algebraic independence of \(\log n\) and \(n^i\) makes evaluation at \(W=\log n,\ V=n^i\) injective on the Laurent polynomial ring. This gives the asserted ideal. Its intersection with each of \(k[W,Y]\) and \(k[W,Z]\) is zero, giving the two pair assertions.
\end{proof}

For every \(n\ge2\) the number \(n^i\) is transcendental by Theorem~\ref{thm:GS}, and so are \(\cos\log n\) and \(\sin\log n\), because \(n^i\) satisfies a quadratic equation over \(k(\cos\log n)\) and one over \(k(\sin\log n)\).

\begin{corollary}[A cubic exponent]\label{cor:cubic}
Let \(\beta\) be an algebraic number of degree three. The number of integers \(2\le n\le X\) for which \(\log n\), \(n^\beta\), \(n^{\beta^2}\) are algebraically dependent is at most \(K\,X\,L(X)^{17}/\log(2X)\), with \(K\) absolute.
\end{corollary}

\begin{proof}
The numbers \(1,\beta,\beta^2\) are linearly independent over \(\Q\). For the column with these entries the pencil is \(u_1\) times the identity matrix of size two, so \(d=2\) and \(B=18\), and Theorem~\ref{thm:B} with \(r=3\) applies.
\end{proof}

For every \(n\ge2\) the two powers \(n^\beta\) and \(n^{\beta^2}\) are algebraically independent, by the theorem of Gel'fond quoted in the Introduction \cite[consequence~1 of Theorem~I, p.~15]{Gelfond1949}. The corollary adds \(\log n\), for almost all \(n\).

\begin{corollary}[Two integers]\label{cor:two}
The number of pairs \((m,n)\) of integers with \(2\le m,n\le X\) for which
\[
 \log(mn),\qquad m^{\sqrt2},\qquad n^{\sqrt3},\qquad(m/n)^i
\]
are algebraically dependent is at most \(K\,X^2\,L(X)^{48}/\log(2X)\).
\end{corollary}

\begin{proof}
Let \(C\) be the matrix with the rows \((1,1)\), \((\sqrt2,0)\), \((0,\sqrt3)\), \((i,-i)\), so that \(z_1=\log(mn)\), \(z_2=\sqrt2\log m\), \(z_3=\sqrt3\log n\) and \(z_4=i\log(m/n)\). The numbers \(1,\sqrt2,\sqrt3,i\) are linearly independent over \(\Q\), and it follows that the rows are linearly independent over \(\Q\). The classes of the last three rows form a basis of \(M\), and the classes of \(\sqrt2,\sqrt3,i\) a basis of \(G\). In these bases the pencil is the diagonal matrix with entries \(u_1,u_2,u_1-u_2\). At \((u_1,u_2)=(1,2)\) its determinant is \(-2\), so \(d(C)\ge3\) by Lemma~\ref{lem:spec}, and \(d(C)\le t=3\) by \eqref{eq:dbounds}. Thus \(d=3=r-1\) and \(B=48\). Assertion~(b) of Theorem~\ref{thm:C} for \(a=1\) says that \(k(\log(mn),mn,m^{\sqrt2},n^{\sqrt3},(m/n)^i)\) has transcendence degree at least four, and the first case of that theorem gives the bound.
\end{proof}

For every multiplicatively independent pair \((m,n)\), no product of integer powers of \(m^{\sqrt2}\), \(n^{\sqrt3}\), \((m/n)^i\) is algebraic unless all the exponents are zero. This follows from Theorem~\ref{thm:Baker} by the following observation. Let \(x_1,\ldots,x_h\) be \(\Q\)-linearly independent logarithms of algebraic numbers and let \(c_1,\ldots,c_h\in k\) be such that \(\exp(\sum_jc_jx_j)\) is algebraic; then every \(c_j\) is rational. Indeed \(w=\sum_jc_jx_j\) is a logarithm of an algebraic number. By Theorem~\ref{thm:Baker} the numbers \(w,x_1,\ldots,x_h\) are not linearly independent over \(\Q\), so \(w=\sum_jq_jx_j\) with rational \(q_j\), and then \(c_j=q_j\) by the same theorem. Here an integer combination \(e_2z_2+e_3z_3+e_4z_4\) has the coefficients \(e_2\sqrt2+e_4i\) at \(\log m\) and \(e_3\sqrt3-e_4i\) at \(\log n\), which are rational only if \(e_2=e_3=e_4=0\).

\begin{corollary}[Three integers]\label{cor:three}
The number of triples \((n_1,n_2,n_3)\) of integers with \(2\le n_\ell\le X\) for which
\[
 \log(n_1n_2n_3),\qquad n_3^{\sqrt3}/n_2^{\sqrt5},\qquad n_1^{\sqrt5}/n_3^{\sqrt2},\qquad n_2^{\sqrt2}/n_1^{\sqrt3}
\]
are algebraically dependent is at most \(K\,X^3\,L(X)^{48}/\log(2X)\).
\end{corollary}

\begin{proof}
Let \(C\) be the matrix with the rows \((1,1,1)\), \((0,-\sqrt5,\sqrt3)\), \((\sqrt5,0,-\sqrt2)\), \((-\sqrt3,\sqrt2,0)\). The numbers \(1,\sqrt2,\sqrt3,\sqrt5\) are linearly independent over \(\Q\), again by independent changes of sign, and it follows that the rows are linearly independent over \(\Q\). The classes of the last three rows form a basis of \(M\), and the classes of \(\sqrt2,\sqrt3,\sqrt5\) a basis of \(G\). In these bases \(\Pi_\ell\) is the matrix of the map \(v\mapsto\epsilon_\ell\times v\) of \(\Q^3\), where \(\epsilon_\ell\) is the \(\ell\)th unit vector and \(\times\) is the vector product. So \(\Pi(u)\) is the matrix of \(v\mapsto u\times v\). For rational \(u\ne0\) it has rank two, its kernel being spanned by \(u\).

Let \(U_1\) be the identity matrix of size two, and
\[
 U_2=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad U_3=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
The matrix \(\sum_\ell\Pi_\ell\otimes U_\ell\) of size six has determinant \(\pm4\), so Lemma~\ref{lem:spec} with \(m=2\) gives \(6\le2\,d(C)\), and \(d(C)\le t=3\). One can also see \(d(C)=3\) from \eqref{eq:dC}: for a line \(S\) spanned by \(v\), the space \(I(S)\) is the plane orthogonal to \(v\); for a plane \(S\), it is the whole of \(G\). Thus \(d=3=r-1\) and \(B=48\), and assertion~(b) of Theorem~\ref{thm:C} for \(a=1\) gives the statement as in Corollary~\ref{cor:two}.
\end{proof}

In this example the rank of the pencil over the rational functions in commuting variables is two, and its rank over the free field is \(d(C)=3\) (Proposition~\ref{prop:ncrank}). Up to signs and the names of the variables, \(\Pi(u)\) is the homogeneous form of the example of Fortin and Reutenauer \cite[p.~2]{FortinReutenauer2004}: the matrix with rows \((0,x,y)\), \((-x,0,1)\), \((-y,-1,0)\), of which they say that it has commutative rank \(2\) and is invertible over the free field. For every multiplicatively independent triple, no product of integer powers of the three displayed powers is algebraic unless the exponents are zero; this follows from Theorem~\ref{thm:Baker} by the observation after Corollary~\ref{cor:two}.

\begin{corollary}[Two integers and one exponent]\label{cor:boundary}
Let \(\beta\) be an algebraic irrational number and let \(C\) be the matrix with the rows \((1,0)\), \((0,1)\), \((\beta,0)\), \((0,\beta)\). Then \(d(C)=1\).
\begin{enumerate}
\item[(i)] At every multiplicatively independent pair \((m,n)\), at least two of \(\log m,\log n,m^\beta,n^\beta\) are algebraically independent, and \(\log m,\log n,\beta\log m,\beta\log n\) are linearly independent over \(\Q\). At most \(X(1+\lfloor\log_2X\rfloor)\) pairs with \(2\le m,n\le X\) are multiplicatively dependent.
\item[(ii)] For all pairs with \(2\le m,n\le X\) outside a set of at most \(K\,X^2\,L(X)^4/\log(2X)\) of them, each of the fields \(k(\log m,m^\beta,n^\beta)\) and \(k(\log n,m^\beta,n^\beta)\) has transcendence degree at least two.
\end{enumerate}
\end{corollary}

\begin{proof}
The classes of \((\beta,0)\) and \((0,\beta)\) form a basis of \(M\), the class of \(\beta\) spans \(G\), and the pencil is the \(1\times2\) matrix \((u_1\ \ u_2)\). So \(d(C)\le1\) by \eqref{eq:dbounds} and \(d(C)\ge1\) by Lemma~\ref{lem:spec}. Assertion~(i) is Theorem~\ref{thm:W} with Lemma~\ref{lem:inputs}. Since \(e^{z_1}=m\) and \(e^{z_2}=n\), assertion~(b) of Theorem~\ref{thm:C} for \(a=1\) and \(a=2\) concerns the two fields in (ii), and \(B=4\).
\end{proof}

Assertion~(i) concerns the field of all four numbers and holds at every multiplicatively independent pair; assertion~(ii) keeps one logarithm and holds for almost all pairs. The joint transcendence-degree lower bound supplied by Theorem~\ref{thm:C} for this matrix is two. The axioms of a realization do not force a third algebraically independent element in the whole field: in the realization of Proposition~\ref{prop:model} for this \(C\), with \(S=M\) and \(\Lambda_S=\{\beta\}\), all the inputs lie in \(k(\Theta)\) and both \(E(\beta\,x(m))\) and \(E(\beta\,x(n))\) are algebraic over \(k(u_\beta)\), so the four inputs and their images under \(E\) have transcendence degree at most two at every pair. For the matrix with the rows \((1,0)\) and \((0,1)\) alone, \(d=0\). As recalled in the Introduction, one pair \((m,n)\) at which \(\log m,\log n,m^\beta,n^\beta\) are algebraically independent would give two algebraically independent logarithms of algebraic numbers.

The seventh example is of another kind: a finite list of integers in place of a count. It uses Proposition~\ref{prop:rank} and not the count of Section~\ref{sec:counting}.

\begin{corollary}[A list of \(56\) integers]\label{cor:list}
Let \(r\ge2\), let \(b=r(r-1)\), and let \(a_1,\ldots,a_b\ge2\) be multiplicatively independent integers. Let \(\gamma_1,\ldots,\gamma_{r-1}\) be algebraic numbers such that \(1,\gamma_1,\ldots,\gamma_{r-1}\) are linearly independent over \(\Q\). Then there are integers \(\nu_1,\ldots,\nu_b\ge0\) with \(\nu_1+\cdots+\nu_b=r\) such that, for \(n=a_1^{\nu_1}\cdots a_b^{\nu_b}\), the numbers \(\log n,n^{\gamma_1},\ldots,n^{\gamma_{r-1}}\) are algebraically independent. In particular, let \(\mathcal S\) be the set of the \(56\) integers \(p\), \(p^2p'\) and \(pp'p''\) with \(p,p',p''\) distinct primes up to \(13\); its largest element is \(13^2\cdot11=1859\). For all algebraic numbers \(\gamma_1,\gamma_2\) with \(1,\gamma_1,\gamma_2\) linearly independent over \(\Q\) there is \(n\in\mathcal S\) such that \(\log n\), \(n^{\gamma_1}\), \(n^{\gamma_2}\) are algebraically independent.
\end{corollary}

\begin{proof}
Apply Proposition~\ref{prop:rank} with \(s=1\), with \(M\) the span of the classes of \(\gamma_1,\ldots,\gamma_{r-1}\) in \(k/\Q\), so that \(t=r-1\), with \(c=(1)\), and with \(x_i=\log a_i\). For \(s=1\) the sole coordinate projection is the identity on \(M\), so \(e(S)=\dim_\Q S\) for every \(S\le M\) and \(d(M)=t\). Thus \(d=r-1\), and the maximum in \eqref{eq:cutoff} is that of \((d-\rho_0)(d+1)\), namely \(d(d+1)=r(r-1)=b\). We write \(\tau_i\) for \(\tau_{1i}\) and \(U_{ji}\) for \(U_{j1i}=a_i^{\gamma_j}\), so that \(F=k(x_i,U_{ji})\), \(z_\tau=\sum_i\tau_ix_i\) and \(\omega_j=\sum_i\tau_i\,d\log U_{ji}\). By the proposition the \(r\) forms \(dz_\tau,\omega_1,\ldots,\omega_{r-1}\) are linearly independent over \(F(\tau)\) in \(\Omega_{F(\tau)/k(\tau)}\).

By Lemma~\ref{lem:relative}(d), an \(F\)-basis of \(\Omega_F\) extends by scalars to a basis of \(\Omega_{F(\tau)/k(\tau)}\). In this basis, \(dz_\tau=\sum_i\tau_i\,dx_i\) and \(\omega_j=\sum_i\tau_i\,d\log U_{ji}\) have coordinates that are homogeneous linear forms in the \(\tau_i\) over \(F\). Since the \(r\) forms are independent over \(F(\tau)\), some minor of order \(r\) is a nonzero homogeneous polynomial \(P\in F[\tau_1,\ldots,\tau_b]\) of degree \(r\).

Let \(\Delta\) be the set of the \(\nu\in\Z^b\) with all \(\nu_i\ge0\) and \(\sum_i\nu_i=r\). We claim that \(P(\nu)\ne0\) for some \(\nu\in\Delta\). For \(\alpha\in\Delta\) put \(\sigma=\tau_1+\cdots+\tau_b\) and
\[
 h_\alpha(\tau)=\prod_{i=1}^b\ \prod_{j=0}^{\alpha_i-1}\Bigl(\tau_i-\frac jr\,\sigma\Bigr).
\]
This is a homogeneous polynomial of degree \(r\). At \(\nu\in\Delta\) we have \(\sigma=r\) and \(h_\alpha(\nu)=\prod_i\prod_{j<\alpha_i}(\nu_i-j)\), which is not zero for \(\nu=\alpha\) and is zero for every other \(\nu\in\Delta\), since such a \(\nu\) has \(\nu_i<\alpha_i\) for some \(i\). So the values on \(\Delta\) of the homogeneous polynomials of degree \(r\) are arbitrary. The number of elements of \(\Delta\) is the dimension of the space of these polynomials, so a homogeneous polynomial of degree \(r\) that vanishes on \(\Delta\) is zero. This proves the claim.

Let \(\nu\in\Delta\) with \(P(\nu)\ne0\) and \(n=\prod_ia_i^{\nu_i}\). Then \(\log n=\sum_i\nu_ix_i\) and \(n^{\gamma_j}=\prod_iU_{ji}^{\nu_i}\) belong to \(F\), and substituting \(\nu\) for \(\tau\) turns the coordinates of \(dz_\tau\) and \(\omega_j\) into those of \(d(\log n)\) and \(d\log(n^{\gamma_j})\) in \(\Omega_F\). Since \(P(\nu)\ne0\), these \(r\) differentials are linearly independent; so are \(d(\log n)\) and the \(d(n^{\gamma_j})=n^{\gamma_j}\,d\log(n^{\gamma_j})\), and by Lemma~\ref{lem:rank}(a) the numbers \(\log n,n^{\gamma_1},\ldots,n^{\gamma_{r-1}}\) are algebraically independent.

For \(r=3\) and \(a_1,\ldots,a_6=2,3,5,7,11,13\), the set \(\Delta\) gives the \(6\) cubes \(p^3\), the \(30\) integers \(p^2p'\) and the \(20\) integers \(pp'p''\). Since \(\log(p^3)=3\log p\) and \((p^3)^{\gamma_j}=(p^{\gamma_j})^3\), the three numbers at \(n=p^3\) are algebraically independent exactly when those at \(n=p\) are. Replacing each cube by its base gives \(\mathcal S\).
\end{proof}

The integer \(n\) of the corollary may depend on the exponents. For \(r=2\) and \(a_1,a_2=2,3\) the corollary gives one of \(4,6,9\), and hence one of \(2,3,6\), which is Corollary~\ref{cor:236}.

\section*{Use of AI}
\begin{quote}\small
GPT-6.2 Astra found the results and proofs of Theorems~A, B and~C. GPT-6 Pro contributed Proposition~\ref{prop:twoclass}, Corollary~\ref{cor:order} and Corollary~\ref{cor:list}. Claude Opus, GPT-6.2 Astra and GPT-6 Pro checked the proofs, and Claude Fable 5.2 wrote the text. I directed the work and take full responsibility.
\end{quote}

\makeatletter\def\@biblabel#1{#1.}\makeatother
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}